\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,microtype}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{booktabs,needspace,enumitem,array,placeins}
\usepackage{algorithm,algpseudocode}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{tcolorbox}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{open}{Open Question}
\renewenvironment{open}{\Needspace{6\baselineskip}\refstepcounter{open}\begin{tcolorbox}[colback=MidnightBlue!3,colframe=MidnightBlue!65,boxrule=.5pt,arc=1pt,left=6pt,right=6pt,top=5pt,bottom=5pt]\textbf{Open Question \theopen.}}{\end{tcolorbox}}
\crefname{open}{open question}{open questions}
\Crefname{open}{Open Question}{Open Questions}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}
\renewcommand{\le}{\leqslant}

\newcommand{\E}{\mathbb{E}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\alg}{\mathrm{ALG}}
\newcommand{\br}{\mathrm{bip}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\grid}{\mathcal D}

\newcommand{\cost}{\mathcal L}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\title{\textbf{An Optimal Algorithm for Fully Online Fractional Matching}}
\author{Nisarg Shah\\University of Toronto}
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}{\LARGE\bfseries\@title\par}\vspace{.6em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.3em}}
\makeatother
\hypersetup{pdftitle={An Optimal Algorithm for Fully Online Fractional Matching},pdfauthor={Nisarg Shah}}
\begin{document}
\maketitle
\begin{abstract}
In fully online matching, the vertices of a graph arrive and depart over time, and an algorithm must irrevocably decide how to match them, integrally or fractionally, while they are present. For fractional matching, the optimal competitive ratio was known to lie between $0.599$~\citep{HTWZ26} and $0.6132$~\citep{TZ24}, for both bipartite and general graphs.

We show that it is the same constant $\rho=0.60638917\ldots$ in both cases, and give a deterministic polynomial-time algorithm that attains it without knowing the number of vertices in advance. Our algorithm and a matching adversarial construction both come from linear programs that describe random walks of prices on finer and finer grids.

For randomized integral matching, we improve the best known competitive ratio from $0.569$~\citep{HTWZ20} to $0.58225$ for bipartite graphs and from $0.539$~\citep{DY26} to $0.55029$ for general graphs.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

A vertex is about to leave a matching market. All its neighbors have already arrived, and some are still present. Matching it to one of them secures a match now, but that neighbor may be the only option of a vertex that has yet to arrive. If matches can be fractional, the departing vertex can hedge by splitting its unit capacity among several neighbors. How large a fraction of the maximum matching can we guarantee this way?

In the classical online bipartite matching problem of \citet{KVV90}, one side of the graph is present from the start, and the vertices on the other side arrive one at a time and must be matched immediately. The optimal competitive ratio is $1-1/e\approx0.6321$, for both randomized integral matching and fractional matching~\citep{KVV90,Fei18}. In the \emph{fully online} model of \citet{HKTWWZ20}, motivated by applications such as ride-sharing, every vertex arrives online and stays until its own deadline. A variant in which the deadline of a vertex is revealed upon its arrival was studied earlier by \citet{BSZ06} for clearing markets. A vertex may be a potential partner of a departing neighbor today and may have to choose among its own neighbors tomorrow. This additional uncertainty makes the problem strictly harder. Even for fractional matching on bipartite graphs, the best previous upper bound on the competitive ratio is $0.6132$, due to \citet{TZ24}. The best previous algorithm for general graphs, due to \citet{HTWZ26}, is $0.599$-competitive. We close this gap and show that neither bound is optimal: we improve both the algorithm and the upper bound to $\rho=0.60638917\ldots$, which is therefore the optimal ratio.

\subsection{Our Results}

\paragraph{The optimal ratio.} In fully online fractional matching, an algorithm may increase the weight of an edge at any time when both endpoints are present, subject to a total weight of at most one at each vertex. It is $\gamma$-competitive if its total weight is at least $\gamma$ times the size of a maximum matching on every input. Our main result determines the optimal ratio.

\begin{theorem}\label{thm:main}
Let $\rho=0.60638917\ldots$ be the constant defined in \Cref{sec:lp}. Then, the following hold.
\begin{itemize}
\item There is a deterministic polynomial-time $\rho$-competitive algorithm for fully online fractional matching on general graphs that does not know the number of vertices in advance.
\item No online algorithm can achieve a competitive ratio strictly greater than $\rho$, even on bipartite graphs and even if it knows the number of vertices in advance.
\end{itemize}
Consequently, the optimal competitive ratio for fully online fractional matching is the same constant $\rho$ for both bipartite graphs and general graphs.
\end{theorem}

Thus, neither of the best previous bounds was tight, and the optimal ratio lies near the middle of the range $[0.599,0.6132]$ that they left open. \Cref{thm:main} improves the lower bound by more than $0.007$ and the upper bound by more than $0.006$, for both bipartite and general graphs. Both improvements come from the same linear programs.

We define $\rho$ through these programs. For each grid size $K$, we take the smallest optimal value $U_K$ of $O(K)$ linear programs, whose variables describe payments along a random walk of prices on the grid $\{0,1/K,\ldots,1\}$. \Cref{lem:sandwich} shows that $0\le U_K-\rho<102/K$ for all sufficiently large $K$ divisible by $50$. The upper bound $\rho\le U_K$ is an adversarial construction that uses only bipartite graphs, and the lower bound comes from a deterministic algorithm for general graphs.

For a fixed grid, this algorithm is $(\rho-O(1/K))$-competitive. To attain $\rho$ exactly, we need to refine the grid as more vertices arrive. However, a decision that is good for one grid need not be good for a finer one. We resolve this by making all decisions relative to a single optimal price profile $W_\star$ on $[0,1]$, of which the algorithm computes better and better rational approximations. The total loss over arbitrarily many decisions is smaller than a constant surplus that the algorithm earns when the first edge appears.

The running time in \Cref{thm:main} deserves a comment. The input is an unweighted graph that is revealed over time, and contains no numbers. We therefore measure the running time in terms of the number of vertices alone: whenever $k$ vertices have arrived, the total number of bit operations so far is polynomial in $k$. In particular, the algorithm attains the ratio $\rho$ itself and not $\rho-\varepsilon$, its running time does not depend on any precision parameter, and it does not need to know $\rho$.

\paragraph{Computing the constant.} By \Cref{lem:sandwich}, we can approximate $\rho$ to within $\varepsilon$ in time polynomial in $1/\varepsilon$ by solving linear programs. We give an exponentially faster algorithm, which exploits the structure of the optimal price profile.

\begin{theorem}\label{thm:compute}
For every $\varepsilon\in(0,1/2]$, a rational number in $[\rho-\varepsilon,\rho+\varepsilon]$ can be computed using $\operatorname{polylog}(1/\varepsilon)$ bit operations.
\end{theorem}

We assume that $\varepsilon$ is given as a power of two. Otherwise, we first round it down to one, and do not count the cost of reading and rounding it. The same algorithm evaluates $W_\star$ at a given rational point to within $\varepsilon$ in time polynomial in $\log(1/\varepsilon)$ and the bit length of the point (\Cref{lem:pointwise}). The algorithm of \Cref{thm:main} does not need this result, since it only uses values of $\varepsilon$ that are inverse polynomial in the number of vertices. For the digits of $\rho$ in \Cref{thm:main}, we do not run the algorithm of \Cref{thm:compute}. Instead, we give an explicit certificate, verified by interval arithmetic, for an interval of width $10^{-40}$ (\Cref{app:digits}).

\paragraph{Randomized integral matching.} In the integral version, every edge weight must be zero or one, and the algorithm may use randomness. Any randomized integral algorithm yields a deterministic fractional algorithm with the same competitive ratio by taking expectations, so $\rho$ is an upper bound in this setting too. In the other direction, a fractional algorithm may spread the capacity of a vertex over many edges, and it is not clear how to round such a solution online without a loss. We give improved algorithms that directly maintain a random integral matching.

\begin{theorem}\label{thm:integral}
For fully online integral matching, there is a $0.58225$-competitive randomized algorithm on bipartite graphs and a $0.55029046$-competitive randomized algorithm on general graphs.
\end{theorem}

The algorithm for general graphs is the simple FRanking algorithm, for which we give a tighter analysis. It assigns an independent uniform rank to each vertex and matches each unmatched vertex at its deadline to its available neighbor of minimum rank, if one exists. The algorithm for bipartite graphs refines the Balanced Ranking algorithm of \citet{HTWZ20} by using more detailed prices and discounting some of them. \Cref{tab:results} compares our bounds with the best previous ones.

\begin{table}[t]
\centering
\caption{Bounds on the optimal competitive ratio for fully online matching. Here, $\rho=0.60638917\ldots$ is the constant of \Cref{thm:main}.}\label{tab:results}
\begin{tabular}{@{}llccc@{}}
\toprule
& & Previous lower bound & Previous upper bound & Our bounds\\
\midrule
Fractional & Bipartite & $0.599$~\citep{HTWZ26} & $0.6132$~\citep{TZ24} & $\rho$ (optimal)\\
& General & $0.599$~\citep{HTWZ26} & $0.6132$~\citep{TZ24} & $\rho$ (optimal)\\
\addlinespace
Randomized integral & Bipartite & $0.569$~\citep{HTWZ20} & $0.6132$~\citep{TZ24} & $[0.58225,\rho]$\\
& General & $0.539$~\citep{DY26} & $0.6132$~\citep{TZ24} & $[0.55029,\rho]$\\
\bottomrule
\end{tabular}
\end{table}

We do not know whether the optimal ratios for bipartite integral matching, general integral matching, and fractional matching differ. The integral and fractional problems are not equivalent on small inputs, however. \Cref{thm:small} shows that on bipartite graphs with at most $N$ vertices, the optimal integral ratio is strictly smaller than the optimal fractional ratio for every $8\le N\le13$.

\subsection{Overview of the Techniques}\label{sec:techniques}

\paragraph{Prices that evolve as martingales.} Suppose that each vertex carries a nonnegative price that evolves as a martingale while the vertex is present, and that the prices of the endpoints of every edge sum to at least one while both are present. When an algorithm increases the weight of an edge, the expected final prices of its endpoints, conditioned on everything the algorithm knows, sum to at least one. Since each vertex has unit capacity, the expected total weight is at most the expected sum of the final prices, which equals the sum of the initial prices. To prove an upper bound on the competitive ratio, we therefore want a random graph with a large matching but a small total initial price.

\paragraph{From one vertex to a linear program.} The price of a single vertex performs a symmetric random walk on a grid. A walk with a low price can rise to a high price, fall to zero, or stop. The adversary would like to pair up walks whose prices sum to at least one whenever both are present, and to do so using few low initial prices. To see which high-price walks can serve as a partner of a given low-price walk, it suffices to record, each time the low-price walk reaches a new maximum, the minimum that it has seen so far. The linear program in \Cref{sec:lp} assigns a payment to each possible outcome of a walk, and requires that no stopping rule yields an expected payment above the initial price. We use one linear program for each cutoff between low and high prices.

\paragraph{From infeasibility to hard inputs.} If the linear program is infeasible at a target ratio $\Gamma$, linear programming duality yields a population of walks, together with a pairing of their outcomes, whose total initial price is less than $\Gamma$ times the number of pairs. The difficulty is that a pairing chosen after seeing both trajectories could reveal the future to the algorithm. In \Cref{sec:upper}, we couple the relevant segments of the two walks by reflection, and we reveal an edge only if the sum of the two prices will stay at least one on \emph{every} continuation that is consistent with the public history. The edges are then functions of the past alone, while the offline optimum can still select a compatible pairing using the completed trajectories.

\paragraph{From prices to an algorithm.} Given feasible solutions of the linear programs, a sign-change argument over the cutoffs yields a single price profile that controls walks started at every price, not only at low prices (\Cref{sec:profile}). The fixed-grid algorithm of \Cref{sec:fixed} uses this profile to define a potential. For any vector of current prices of the live vertices, imagine that each live vertex continues its own price walk, and that the outcomes of these walks are paired across edges as favorably as possible. The potential is the maximum, over all price vectors, of the scaled value of the best such pairing minus the value of the remaining capacities at these prices. The algorithm ensures that the weight assigned so far is at least the potential. The key property is that the value of the best pairing is a concave function of the prices. At a deadline, linear programming duality produces an allocation for each fixed price vector, and concavity and the minimax theorem combine these into a single allocation that works for all price vectors. At an arrival, the price profile guarantees that the expected loss from the new vertex is covered by its own price.

\paragraph{Implementing the algorithm.} The outcome of a walk can be summarized by a constant number of grid points, so the value of the best pairing is a linear program of polynomial size once we know which grid cell contains each price. There are exponentially many combinations of cells, but concavity allows us to extract a globally valid inequality from a single cell. This gives a separation oracle, and hence a polynomial-time algorithm.

\paragraph{Attaining the optimum.} To change the grid during the execution, we need to compare the potentials for two grids (\Cref{sec:optimal}). The potential depends on the slopes of the price profile, and two profiles that are uniformly close can have very different slopes. We shift all prices up slightly before we compare them, so that concavity bounds the slope of one profile by a difference quotient of the other. It follows that any profile on $[0,1]$ has a well-defined limiting potential, and that a uniform approximation of the profile is enough to make nearly optimal decisions.

It remains to find a profile on $[0,1]$ that certifies the ratio $\rho$ and that we can approximate. The solutions of the linear programs for different grids need not be close to each other, so we cannot simply use them. In \Cref{sec:optimal-profile}, we instead characterize the feasible profiles by inequalities for Brownian motion, in which a single number, the budget, bounds the cost at all starting prices. For a common budget, the pointwise maximum of two feasible profiles is feasible, so there is a largest feasible profile. In \Cref{sec:sampling}, we show that any two nearly feasible profiles have nearly the same budget, since averaging two profiles with different budgets would create enough slack to exceed $\rho$. Together, these two facts allow us to approximate the largest feasible profile to within $\varepsilon$, in time polynomial in $1/\varepsilon$, by maximizing its values separately in a linear program.

\paragraph{Computing the constant.} To compute $\rho$ in time polylogarithmic in $1/\varepsilon$, we need a much shorter description of the optimal profile than its values on a grid. In \Cref{sec:structure}, we show that this profile, and the largest feasible profiles for nearby budgets, consist of a bounded number of pieces, each of which solves a differential equation of bounded size. To verify a guess for these pieces, we fix a target ratio and ask how much budget a profile can earn beyond the budget that it is allowed to spend. This surplus is a concave function of the allowed budget. If it is negative, nonnegative, and negative at three nearby budgets, then it is negative at all budgets outside of the short interval that they span. We show that this confines $\rho$ to a short interval. In \Cref{sec:cert}, we show that three approximate profiles suffice for this certificate. In \Cref{sec:algorithm}, we search for the differential equations of these profiles by deciding a system of real polynomial inequalities. Since the number of unknowns is bounded, this takes time polylogarithmic in $1/\varepsilon$. We do not know the bound on the number of pieces, but we can try successively larger descriptions until a certificate exists.

\paragraph{Integral matching.} For bipartite graphs, the Balanced Ranking algorithm of \citet{HTWZ20} sets the price of a vertex based on its rank and on the probability that it is matched by the end of the current step. This probability does not reveal whether the vertex was matched only at low ranks or independently of its rank. We base the price on the entire distribution of the ranks at which the vertex has been matched, which also determines its expected gain from passive matches. At a deadline, we then discount the prices of the neighbors for which this expected gain will be smallest after the step, where the discounts sum to one. To see why this helps, note that the departing vertex and any of its neighbors together gain at least as much as the departing vertex and the neighbor with the smallest expected gain. The discounts allow us to write a lower bound on this quantity as a weighted average with one term for each discounted neighbor, and we can bound each term separately by comparing our choice with a different order of the neighbors. For general graphs, we build on the analysis of \citet{DY26}, which considers an edge $uv$ and averages over the rank of the first choice of $u$ separately for each rank of $u$. We observe that several of the remaining parameters, such as the threshold for $v$ to be matched early and the rank of the second choice of $u$, are the same for all of these ranks. This allows us to average over both ranks jointly before taking a worst case over these parameters. We also give a stronger bound for the case that a passive match is lost.

\subsection{Related Work}

\paragraph{Fully online matching.} \citet{BSZ06} studied online matching with arrivals and known expiration times as a model of market clearing. \citet{HKTWWZ20} introduced the fully online model and generalized the Ranking algorithm of \citet{KVV90} to it. \citet{HPTTWZ19} determined the exact competitive ratios of two classical algorithms: Ranking achieves $\Omega\approx0.5671$ on bipartite graphs, where $\Omega e^\Omega=1$, and Water-filling achieves $2-\sqrt2\approx0.5858$ for fractional matching. \citet{HTWZ20} improved both guarantees, to $0.569$ for randomized integral matching on bipartite graphs via Balanced Ranking, and to $0.592$ for fractional matching on general graphs via Eager Water-filling. For fractional matching, \citet{TZ24} claimed a ratio of $0.6$ on general graphs using history-based prices, and \citet{HTWZ26} proved a ratio of $0.599$.\footnote{The analysis of \citet{TZ24} interpolates between the grid points of a linear program. It uses the constraints at all corners of the grid cell of a point $(\theta_u,\tau_v)$ with $\theta_u+\tau_v\ge1$, but the program only imposes them at corners that satisfy the same inequality. For example, the corner $(0.50,0.49)$ of the cell of $(0.505,0.495)$ is not covered. The linear program of \citet{HTWZ26}, whose article includes parts of \citet{TZ24}, imposes the constraints at all of these corners. The upper bound of $0.6132$ is not affected.} For integral matching on general graphs, \citet{HKTWWZ20} proved a ratio of $0.5211$ for Ranking, and \citet{DY26} proved a ratio of $0.539$ for FRanking.

\paragraph{Upper bounds.} All known upper bounds hold for fractional matching on bipartite graphs, and hence for all the settings that we consider. \citet{HKTWWZ20} showed that no algorithm is $(1-1/e)$-competitive. \citet{EKLS21} improved the upper bound to $0.6297$, and \citet{TZ24} improved it to $0.6132$. Our proof uses the lower bound of \citet{HTWZ26} and the upper bound of \citet{TZ24} to restrict attention to ratios in $[0.599,0.614]$. Within this interval, the linear programs determine the optimum.

\section{Model}\label{sec:model}

\paragraph{Inputs.} An input is a finite graph together with a sequence of events. Each vertex has one arrival event and, later, one deadline event. When a vertex arrives, its edges to the vertices that have already arrived are revealed. When a deadline occurs, the algorithm learns whose deadline it is, and by this time all neighbors of that vertex must have arrived.\footnote{This is the convention of \citet{HTWZ26}. In some formulations, such as those of \citet{BSZ06} and \citet{EKLS21}, the algorithm may already use the deadlines of all vertices that have arrived. Our algorithms do not need this information, but our upper bound relies on it being hidden.} A vertex is \emph{live} from its arrival through its deadline, and has \emph{expired} afterwards. Several events may have the same time stamp, in which case we process them in the order given by the input. The input is fixed in advance and does not depend on the random choices of the algorithm. We write $N$ for the number of vertices. Unless we say otherwise, the algorithm does not know $N$.

\paragraph{Algorithms.} At any time, an algorithm may irrevocably increase the weight of an edge whose endpoints are both live. The weights are nonnegative, and the total weight of the edges incident to each vertex is at most one. This is the \emph{fractional} problem. In the \emph{integral} problem, every weight must be zero or one. We write $\alg$ for the total weight assigned by the algorithm and $\opt$ for the size of a maximum matching in the entire graph. An algorithm is \emph{$\gamma$-competitive} if $\E[\alg]\ge\gamma\cdot\opt$ on every input. The \emph{optimal competitive ratio} is the supremum of the values $\gamma$ for which a $\gamma$-competitive algorithm exists, with no restriction on its running time.

\paragraph{Randomization.} Given any randomized algorithm, consider the deterministic fractional algorithm that increases each edge weight by the expected increment, given the events so far. This algorithm is feasible and has the same expected total weight on every input. Hence, randomization does not help for the fractional problem, and any upper bound for the fractional problem applies to randomized integral algorithms.

\paragraph{Bipartite and general graphs.} The optimal fractional ratio is the same on bipartite and general graphs. This follows from our results, but there is also a direct reduction. Given a general graph, simulate a bipartite algorithm on its double cover: each vertex $v$ is replaced by two copies $v_L$ and $v_R$, which arrive consecutively and expire consecutively, and each edge $uv$ is replaced by the edges $u_Lv_R$ and $v_Lu_R$. Assign to $uv$ half the total weight of its two copies. The load of a vertex is the average load of its two copies, and every matching in the original graph lifts to a matching of twice the size. This preserves the competitive ratio.

\paragraph{Running time.} An event specifies either the edges of a new vertex to earlier vertices or the index of a departing vertex, where we number the vertices in the order of arrival. In particular, the input contains no numbers besides these indices. We say that a deterministic algorithm runs in \emph{polynomial time} if, whenever $k$ vertices have arrived, the total number of bit operations so far is polynomial in $k$. This includes computing and storing the rational edge weights.

\section{Optimal Fully Online Fractional Matching}\label{sec:fractional}

In this section, we prove \Cref{thm:main} in two stages. In the first stage, we define a sequence of linear programs (\Cref{sec:lp}), and show that their optimal values converge to the optimal ratio on both bipartite and general graphs, by an adversarial construction (\Cref{sec:upper}) and an algorithm for each fixed grid (\Cref{sec:profile,sec:fixed}). In the second stage, we construct a single algorithm that attains the limit (\Cref{sec:optimal,sec:optimal-profile,sec:sampling,sec:final}).

\subsection{Linear Programs for Price Walks}\label{sec:lp}

\paragraph{Grid and cutoffs.} Fix an integer $K$ that is a multiple of $50$, and let $\delta=1/K$ and $\grid=\{0,\delta,2\delta,\ldots,1\}$. Unless we say otherwise, all prices are points of $\grid$. A \emph{symmetric walk} moves from a price in $(0,1)$ to one of the two adjacent grid points with probability $1/2$ each. For each \emph{cutoff} $h\in\grid\cap[0.40,0.48]$, let $r=1-h$. We call prices at most $h$ \emph{low} and prices at least $r$ \emph{high}.

\paragraph{Low walks.} A \emph{low walk} is a symmetric walk that starts at a low price $b>0$ and runs until it stops voluntarily, reaches $0$, or reaches $r$. Its \emph{record list} contains pairs $(m,x)$. It starts with the pair $(b,b)$, and whenever the walk reaches a new strict maximum $x$, we append $(m,x)$, where $m$ is the running minimum at that time. A low walk may stop only when it reaches a new positive minimum, including at its start.

\paragraph{The program.} For a fixed cutoff $h$, the linear program maximizes $\Gamma\in[0,0.614]$. Its other variables are real numbers $W(i)$ for each high price $i$, and $k(i,y)$ for each high price $i<1$ and each $y\in\{0\}\cup\{h+\delta,\ldots,i\}$. The first group of constraints concerns high prices:
\begin{align}
 W(1)&\ge\Gamma,\qquad 2W(i)\ge W(i-\delta)+W(i+\delta) &&\text{for } r<i<1,\label{eq:lp-shape}\\
 (i+\delta-y)\,W(i)&\ge\delta\, k(i,y)+(i-y)\,W(i+\delta) &&\text{for each }(i,y),\label{eq:lp-barrier}\\
 k(i,0)&\ge0,\qquad k(i,0)\ge\Gamma-1+i &&\text{for } r\le i<1.\label{eq:lp-zero}
\end{align}
The second group concerns low walks. When a low walk ends, it receives a payment, as follows.
\begin{itemize}
\item If it stops at a new minimum $m$, it receives the \emph{stopping payment} $\Gamma-k(1-m,0)$.
\item If it reaches $r$, it receives $W(r)$.
\item If it reaches $0$, it receives its choice of $0$, the \emph{immediate payment} $\Gamma-1+M$, where $M$ is its maximum, or the \emph{record payment} $\Gamma-k(1-m,1-x)$ for any pair $(m,x)$ in its record list.
\end{itemize}
For every low price $b>0$ and every deterministic rule that decides when to stop and which payment to choose, based on the current minimum and the record list, we require that
\begin{equation}\label{eq:lp-budget}
 \E[\text{payment to a low walk from }b]\le b.
\end{equation}
Let $U_{K,h}$ be the optimal value of this program, and let $U_K=\min_h U_{K,h}$.

\paragraph{Interpretation.} We think of $W(i)$ as the value of a walk at a high price $i$, and of $k(i,y)$ as the value of a high walk that chooses a \emph{barrier} $y$ at price $i$ and ends there. A walk that starts at $i$ and runs until it reaches $y$ or $i+\delta$ ends at $y$ with probability $\delta/(i+\delta-y)$, so \eqref{eq:lp-barrier} states that choosing a barrier does not increase the value. The second inequality in \eqref{eq:lp-shape} states the same for a single step. In the hard inputs of \Cref{sec:upper}, a low walk receives a record payment by being matched to a high walk that ended at a barrier. A pair is worth $\Gamma$, so the low walk receives what remains after paying the high walk. Condition \eqref{eq:lp-budget} states that no strategy of a low walk is worth more than its initial price.

\paragraph{Finiteness.} The program is feasible, since we can set all variables to zero, and bounded, since $\Gamma\le0.614$. It is also finite, although a walk can take arbitrarily many steps. When a low walk is at a new minimum $m$ and continues, gambler's ruin gives
\begin{equation}\label{eq:ruin}
 \Pr[\text{the walk reaches }j\text{ before }m-\delta]=\frac{\delta}{j-m+\delta}\qquad\text{for } m\le j\le r.
\end{equation}
All pairs that are appended to the record list before the walk reaches $m-\delta$ have minimum $m$. Hence, we can treat the segment between two consecutive minima as a single random transition with rational probabilities, and there are finitely many deterministic rules. The following lemma gives a formulation of polynomial size.

\begin{lemma}\label{lem:compact}
For every $K$ and $h$, the program is equivalent to a linear program with $O(K^4)$ variables and constraints, whose coefficients are rational numbers with $O(\log K)$ bits.
\end{lemma}
\begin{proof}
For fixed $\Gamma$, $W$, and $k$, the record list matters only through the largest record payment that it offers. It therefore suffices to keep a single \emph{marked} pair, which may be replaced by each new pair when it is appended. Retaining the pair with the larger record payment is optimal for every continuation, and all other payments are independent of the mark.

Consider the states $(m,M,a,x,s)$, where $m$ and $M$ are the current minimum and maximum, $(a,x)$ is the marked pair, and $s$ indicates whether the walk has just reached a new minimum or a new maximum. The starting state is a new minimum with $m=M=a=x=b$. At a new minimum, the walk may stop. At a new maximum, it may replace the mark by $(m,M)$. If the walk is at $p\in\{m,M\}$ and continues, the next change of an extremum is a new maximum $M+\delta$ with probability $(p-m+\delta)/(M-m+2\delta)$, and a new minimum $m-\delta$ otherwise. For each state, introduce a variable for an upper bound on the expected payment from this state, and one linear constraint for each available action, with the prescribed payments at $0$ and $r$. Every transition increases $M-m$. By backward induction, the least feasible values of these variables are the optimal expected payments, and the rest of the history does not help, since it affects neither the transition probabilities nor the best available payment. Requiring that the variable for each starting state $b$ is at most $b$ is equivalent to \eqref{eq:lp-budget}.
\end{proof}

\paragraph{Relation to the optimal ratio.} Let $\rho_\br$ and $\rho_\gen$ be the optimal competitive ratios for fully online fractional matching on bipartite and general graphs, respectively. Since bipartite graphs are a special case, $\rho_\gen\le\rho_\br$. The next lemma is the core of the paper.

\begin{lemma}\label{lem:sandwich}
For every multiple $K$ of $50$ with $K\ge10^7$,
\begin{equation}\label{eq:sandwich}
 \frac{U_K}{(1+100/K)(1+1/K)}\le\rho_\gen\le\rho_\br\le U_K.
\end{equation}
\end{lemma}

Since $U_K\le1$ and $(1+100/K)(1+1/K)<1+102/K$ for $K\geq 10^7$, the interval in \eqref{eq:sandwich} has length less than $102/K$. Letting $K\to\infty$ gives $\rho_\gen=\rho_\br$, which we denote by $\rho$ from now on, and
\begin{equation}\label{eq:rate}
\rho=\lim_{k\to\infty}U_{50k},\qquad 0\le U_K-\rho<\frac{102}{K}.
\end{equation}

We prove the upper bound in \Cref{sec:upper}. The proof of the lower bound consists of \Cref{sec:profile}, which extracts a price profile from the linear programs, and \Cref{sec:fixed}, which turns the profile into an algorithm.

\subsection{The Upper Bound on Bipartite Graphs}\label{sec:upper}

In this subsection, we prove that $\rho_\br\le U_K$, i.e., that $\rho_\br\le U_{K,h}$ for every cutoff $h$. We first interpret a certificate of infeasibility of the linear program as a population of paired walks. We then state a lemma that turns such a population into a distribution over inputs (\Cref{lem:glue}), and prove it.

\subsubsection{From Infeasibility to a Population of Walks}\label{sec:dual}

Fix a cutoff $h$. If $U_{K,h}=0.614$, then $\rho_\br\le U_{K,h}$ by the upper bound of $0.6132$ due to \citet{TZ24}. Otherwise, fix a rational number $\Gamma$ with $U_{K,h}<\Gamma\le0.614$. The set of feasible values of $\Gamma$ is an interval that contains zero, so constraints \eqref{eq:lp-shape}--\eqref{eq:lp-budget} have no solution $(W,k)$ for this fixed $\Gamma$. Write each constraint in the form ``payment minus available amount is at most zero,'' after dividing \eqref{eq:lp-shape} and \eqref{eq:lp-barrier} by the coefficient of $W(i)$. By Farkas' lemma, there are nonnegative rational multipliers such that, in the weighted sum of the left-hand sides, all coefficients of $W$ and $k$ cancel and a strictly positive constant remains. We interpret the multipliers as masses of walks.
\begin{itemize}
\item \emph{Low walks.} A multiplier of \eqref{eq:lp-budget} starts that mass of low walks at $b$, following the corresponding rule, at a cost of $b$ per unit. Mass that reaches $r$ becomes high and enters the state $r$. Mass that stops at a new minimum $m$ requests a partner of type $(1-m,0)$. Mass that reaches $0$ and chooses the record payment for $(m,x)$ requests a partner of type $(1-m,1-x)$. Mass that chooses the immediate payment $\Gamma-1+M$ is paired, at the time when it visits $M$, with a new vertex of constant price $1-M$, which exists only for an instant. Mass that chooses the payment $0$ stays unpaired.
\item \emph{High walks.} A multiplier of \eqref{eq:lp-shape} or \eqref{eq:lp-barrier} for a high price $i$ processes that mass of high walks at $i$: it either takes one symmetric step, or chooses the barrier $y$ and runs until it reaches $y$ or $i+\delta$. Mass that reaches its barrier $y$ is a potential partner of type $(i,y)$. Mass that reaches $1$ is paired with a new vertex of constant price $0$. Mass that ends at $y=0$ may also stay unpaired or be paired with a new vertex of constant price $1-i$ at the time when the barrier is chosen, corresponding to the two constraints in \eqref{eq:lp-zero}.
\end{itemize}

The cancellation of $W(i)$ states that the high mass that enters $i$ equals the high mass that is processed at $i$. The cancellation of $k(i,y)$ states that the number of requested partners of type $(i,y)$ equals the number supplied.

\paragraph{Realizing the flow.} At a high price $i<1$ with a positive amount of flow, choose each action with probability proportional to its multiplier, independently at each visit. At a high price with no flow, choose the barrier $y=i$, which ends the walk immediately. We claim that the resulting random process realizes exactly the masses given by the multipliers. At every high price below $1$, the next decision leads with positive probability to termination or to a rise by one step. Hence, within $K+1$ decisions, the walk terminates with probability bounded below by a positive constant that depends on the multipliers. The transition matrix between high prices is therefore transient, so its flow equations have a unique solution, which must be the given one. This also shows that every walk has a finite expected duration.

\paragraph{The resulting bound.} Let $J$ be the total mass of pairs, and let $I$ be the total initial price of all walks and of all vertices of constant price. Each pair contributes $\Gamma$ to the constant in the weighted sum, and the initial prices contribute $-I$, so the remaining constant is $\Gamma J-I>0$. All pairs are of the forms allowed in \Cref{lem:glue} below, which yields $\rho_\br\le I/J<\Gamma$. Since $\Gamma$ was an arbitrary rational number in $(U_{K,h},0.614]$, we obtain $\rho_\br\le U_{K,h}$.

\subsubsection{The Gluing Lemma}\label{sec:glue}

In the rest of this subsection, we multiply all prices by $K$, so that walks move on the integer \emph{indices} $0,\ldots,K$, and the price of index $j$ is $j/K$. The parameters $h$ and $r=K-h$ are also indices, with $r>K/2$.

\paragraph{Walk programs.} We consider the following \emph{programs} for a walk. A low walk starts at an index $b\le h$ and takes symmetric unit steps until it reaches $0$ or $r$. It may stop when it first reaches a new minimum, including at its start, based on the record list. When it reaches $r$, it becomes high. When a high walk makes a decision at an index $i<K$, it either takes a symmetric unit step, provided that both adjacent indices are high, or chooses a barrier $y\in\{0\}\cup\{h+1,\ldots,i\}$ and walks until it reaches $y$ or $i+1$. It ends at $y$ and makes a new decision at $i+1$. A walk that reaches $K$ ends. All random choices at a decision are made upon arrival at the index, before the next step. In addition, there are \emph{instantaneous vertices}, which have a constant price and exist only for one instant.

\paragraph{Pairs.} The realized trajectories are paired offline, so that each trajectory is used with at most its available mass. We allow three kinds of pairs.
\begin{itemize}
\item \emph{Immediate pairs.} A walk that visits an index $M$ is paired, at a designated visit, with an instantaneous vertex of index $K-M$.
\item \emph{Record pairs.} A high walk $u$ that chose a positive barrier $y$ at index $i$ and ended at $y$ is paired with a low walk $v$ that ended at $0$ and whose record list contains $(m,x)=(K-i,K-y)$.
\item \emph{Stopping pairs.} A high walk $u$ that chose the barrier $0$ at index $i$ and ended at $0$ is paired with a low walk $v$ that stopped at the new minimum $m=K-i$.
\end{itemize}
For record pairs, we pool the walks on each side by the type $(i,y)$. A low walk selects a pair from its record list based only on the list, possibly randomizing. A high walk belongs to the pool based only on its chosen barrier and the endpoint that it reaches. In particular, neither selection depends on the details of the walk between consecutive events of this kind.

\begin{lemma}[Gluing price walks]\label{lem:glue}
Consider finite masses of programs whose walks have finite expected duration, and a pairing as above with total mass $J>0$ of pairs. If the total initial price of all walks and instantaneous vertices is $I$, then $\rho_\br\le I/J$.
\end{lemma}

\subsubsection{Proof of \texorpdfstring{\Cref{lem:glue}}{the Gluing Lemma}}\label{sec:realize}

The proof has four steps. We couple the two walks of each pair so that their prices sum to at least one while both are present, define the edges so that they do not reveal the future, show that the resulting bipartite graph contains the desired matching, and bound the expected weight of any online algorithm.

\paragraph{Step 1a: Reflecting the walks.} Consider a record pair of type $(i,y)$ with $y<i$. Conditioned on reaching $y$ before $i+1$, the high walk from its decision at $i$ is mapped by the reflection $j\mapsto K-j$ to a symmetric walk from $m=K-i$ conditioned on reaching $x=K-y$ before $m-1$. We claim that this is exactly the law of the segment of the low walk between its first visit to $m$ and its first visit to $x$, given that the low walk belongs to the pool. Fix the part of the low walk before its first visit to $m$ and the part after its first visit to $x$. The segment in between must reach $x$ before $m-1$. The pairs appended to the record list during this segment have minimum $m$, and their maxima are the consecutive indices from the previous maximum through $x$. No new minimum occurs inside the segment. Hence, neither the stopping rule nor the selection of a pair distinguishes between different segments, and the claim follows from the strong Markov property. We can therefore use identical reflected segments for the two walks of a pair while preserving the law of each walk. If $y=i$, then $x=m$, so the low walk has record maximum $m$ at the time when its minimum is $m$, i.e., it starts at $m$. The segment then consists of a single point.

\paragraph{Step 1b: Clocks.} We let the walks move at different speeds. Fix an integer $L\ge2$, and for each index $0<j<K$, let
\[
 T_j=2L^{\lfloor K/2\rfloor-\min(j,K-j)}.
\]
Time proceeds in integer ticks. At each tick, a walk at index $j$ moves up with probability $1/(2T_j)$, moves down with probability $1/(2T_j)$, and holds otherwise. Given the sequence of visited indices, the waiting times are independent geometric random variables on $\{1,2,\ldots\}$ with means $T_j=T_{K-j}$. Each walk is born at a uniformly random tick in $\{0,\ldots,\mathcal T-1\}$, independently of its trajectory. At each tick, all births precede all expirations.

We now couple the two walks of each pair. For an immediate pair, place the instantaneous vertex at the designated visit. For a record pair or a stopping pair, choose the birth of the high walk $u$ uniformly, and let the low walk $v$ be born at the tick when $u$ makes its decision at $i$. Let $D$ be the duration of $v$ until its first visit to $m$, with $D=0$ if $v$ starts at $m$. We let $u$ hold at $i$ for $D$ additional ticks. In a record pair, $u$ and $v$ then use identical waiting times on the reflected segments. In a stopping pair, $v$ expires at $m$, and $u$ proceeds freely.

\paragraph{Step 1c: The error of the coupling.} This coupling changes the law of $u$ only by replacing the geometric waiting time $S$ after its decision at $i$ by $S+D$. For a fixed trajectory and a nonnegative integer $d$, the total variation distance satisfies
\[
 d_{\rm TV}\bigl(\mathcal L(S),\mathcal L(S+d)\bigr)=1-(1-1/T_i)^d\le d/T_i.
\]
Before its first visit to $m$, the low walk visits only indices strictly between $m=K-i$ and $r\le i$, whose mean waiting times are at most $T_i/L$. The average error is therefore at most the expected number of steps before the first visit to $m$, divided by $L$. For fixed $K$, this expected number of steps is finite, also when we condition on a pool of positive mass, so the error vanishes as $L\to\infty$. No delay is needed if $y=i$.

The coupling also shifts the birth of $v$ relative to a uniform birth time by a displacement $S'$, which is finite almost surely and independent of the uniform birth of $u$. Given the trajectories and waiting times, translating the uniform distribution by $S'$ changes it by at most $\min(1,|S'|/\mathcal T)$ in total variation. For fixed $L$, this error vanishes as $\mathcal T\to\infty$. Finally, we truncate all walks at a common tick $H\ge\mathcal T$ by letting all remaining vertices expire at their current indices. For fixed $L$ and $\mathcal T$, the mass of affected pairs vanishes as $H\to\infty$. Whenever the coupling requires more mass of some trajectory than is available, we delete the excess pairs. This loses at most the sum of the errors above, so the remaining mass of pairs is $J-o(1)$ when we let $H$, $\mathcal T$, and $L$ tend to infinity in this order.

\paragraph{Step 2a: Random words.} Assume for now that all masses and all probabilities in the programs are rational. We generate all walks from a single \emph{public word}, a sequence of independent uniform letters from an alphabet of size $q$, with one letter per tick including tick zero. We choose $q$ so that every transition, including the random choices upon arrival at an index, corresponds to an integer number of letters. Each vertex has a \emph{private word}, which determines its trajectory. Letters before its birth and after its expiration are ignored. We explain below how private words are obtained from the public word.

\paragraph{Step 2b: Compatible continuations.} Consider a high walk $u$ and a low walk $v$. Compare the index of $u$ with the reflected index of $v$. The sum of their indices is at least $K$ if and only if the former is at least the latter. We show that whenever this holds, the next letters of $u$ and $v$ can be paired by a bijection such that it continues to hold until the first expiration. If the two are equal, pair the letters so that the reflected walks make the same move. If they are at distance one, pair the letters so that, for each of the two directions, the set of letters that move one walk in this direction contains the corresponding set of the other walk, using disjoint sets for the two directions. Then, the two walks never cross. If their distance is at least two, every bijection is safe for one tick. We apply this rule anew at every tick until and including the first expiration.

The coupling of Step 1 is consistent with such bijections, even if we prescribe which letters $u$ and $v$ receive. While $v$ approaches $m$, the walk $u$ holds, and $v$ has a strictly larger probability of moving than $u$. At distance one, the pairing above therefore allows $u$ to hold while $v$ moves in either direction, or while $v$ holds. When the two are equal, the prescribed moves coincide after reflection. Within each class of letters that cause the same move, the letters can be permuted arbitrarily. For an immediate pair, only the inequality at the birth of the instantaneous vertex matters.

\paragraph{Step 2c: The input.} Place one copy of the population on each side of the bipartition. For each program and each birth tick, create the same number of copies for each automorphism $g$ of the rooted $q$-ary tree of depth $H+1$ that represents all words. An automorphism permutes the possible next letters after every prefix. The private word of the copy that corresponds to $g$ is $g\omega$, where $\omega$ is the public word. We scale the population so that all numbers of copies are integers. When a vertex is born, connect it to a live vertex on the opposite side if and only if the sum of their indices stays at least $K$ until the first of their expirations on \emph{every} continuation of the current public prefix. Use a fixed order within each group of simultaneous events.

This is a legal input for every public word. All births, edges, and expirations through tick $t$ are functions of the first $t+1$ public letters, and a vertex receives no new edges after it expires.

\paragraph{Step 3: The offline matching.} Fix the public word. Within each program and birth tick, every private word occurs with the same number of copies. Consider a pair of private words that is prescribed by the coupling, and the two corresponding classes of copies. We claim that at least one edge exists between the two classes. Map the public word to the two private words up to the birth of the later vertex, and use the bijections of Step 2b at all subsequent ticks, consistently with the prescribed letters. The corresponding copies are connected.

Moreover, the bipartite graph between the two classes is biregular. If $g\omega=g'\omega$, then $g^{-1}g'$ fixes $\omega$, and right composition with it maps $g$ to $g'$. Applying the same right composition to all copies permutes the continuations of the current public prefix, and hence preserves the edges. The automorphisms that fix $\omega$ thus act on the graph between the two classes and act transitively on each class. Copies with the same automorphism are interchangeable.

Consequently, any mass assigned to a pair of classes can be spread uniformly over the edges between them, which gives the same load to all copies within each class. For each trajectory, use the uniform distribution over the private words that realize it, and realize each pair in both orientations across the bipartition. Since the mass of each trajectory is respected, the loads are at most one. This is a fractional matching of size $2(J-o(1))$, where the size is measured in units of the population. By the integrality of the bipartite matching polytope, there is an integral matching of at least this size, for every public word.

\paragraph{Step 4: The online algorithm.} Consider any online algorithm, and give it the public prefix through the current tick at all times. The next private letter of each vertex is still uniform given this information. Hence, the price of each copy is a martingale from its birth until its expiration, and the expected sum of the final prices of all vertices is $2I$. Whenever the algorithm increases the weight of an edge, the sum of the current prices of its endpoints is at least one, and so is the conditional expectation of the sum of their final prices. Multiplying by the increments, summing over all of them, and using the unit capacities, we find that the expected total weight is at most $2I$. This also holds for randomized algorithms whose random choices are independent of the public word. If an algorithm is $\alpha$-competitive on every input, averaging over the public word gives $2\alpha(J-o(1))\le2I$, and hence $\alpha\le I/J$ in the limit.

Finally, suppose that the masses or probabilities are not rational. After fixing the horizon $H$, approximate them by rational numbers. The probabilities of the finitely many trajectories and the total initial price vary continuously, and deleting excess pairs loses an arbitrarily small mass. This completes the proof of \Cref{lem:glue}, and hence of the upper bound in \Cref{lem:sandwich}.

\subsection{A Price Profile for All Starting Prices}\label{sec:profile}

We return to prices in $[0,1]$. Throughout this subsection, fix a multiple $K$ of $50$ with $K\ge10^7$, and let $\Gamma=U_K$. The upper bound just proved and the lower bound of \citet{HTWZ26} give $0.599\le\Gamma\le0.614$. Let $\lambda=1-\Gamma\in[0.386,0.401]$ and $A(x)=(x-\lambda)_+$, where $a_+=\max\{a,0\}$.

The linear programs only control walks that start at low prices, and each program has its own cutoff. The algorithm needs a single function that controls walks from every starting price. We obtain it from the solutions for two adjacent cutoffs.

\paragraph{Profiles.} For a function $W:\grid\to\mathbb R$, define its forward slopes $d(x)=(W(x+\delta)-W(x))/\delta$ for $x<1$ and $d(1)=0$, and let
\begin{equation}\label{eq:BF}
 B(x)=W(x)-x\,d(x),\qquad F(x,y)=B(x)+y\,d(x)\qquad\text{for } y\le x.
\end{equation}
Thus, $F(x,\cdot)$ is the linear function through the points $(x,W(x))$ and $(x+\delta,W(x+\delta))$, evaluated at $y\le x$, and $B(x)=F(x,0)$. The definitions imply
\begin{equation}\label{eq:B-increment}
 B(x)-B(x-\delta)=x\bigl(d(x-\delta)-d(x)\bigr).
\end{equation}
We call $W$ a \emph{profile} with cutoff $h$ if it is nondecreasing and concave with $W(0)=0$ and $W(1)=\Gamma$, and if $B\ge A$ on $\grid$, with equality below $r=1-h$. For a profile, \eqref{eq:B-increment} shows that $B$ is nondecreasing, and $F(x,y)$ is nondecreasing in both arguments: its increment in the first argument is $(x+\delta-y)(d(x)-d(x+\delta))\ge0$. Consequently, $0\le F\le\Gamma$. For a profile, we write
\begin{equation}\label{eq:defect}
 c=d(0),\qquad a=1-c+\sum_{0<x\le r}\frac{A(x)-A(x-\delta)}{x},\qquad e=ah-(r-\lambda).
\end{equation}
The number $e$ measures how far the profile is from satisfying $F(r,h)=h$, as we will see in \Cref{sec:stopped}.

\begin{lemma}\label{lem:profile}
There are a cutoff $h$ and a rational profile $W$ with cutoff $h$ such that $c\le1$, $|e|\le10\delta$, and, for every low price $b>0$ and every deterministic rule for a low walk,
\begin{equation}\label{eq:profile-budget}
 \E[\text{payment to a low walk from }b]\le(1+50\delta)b,
\end{equation}
where the payments are those of the linear program with the values $W(i)$ and $k(i,y)=F(i,y)$. The profile can be computed in time polynomial in $K$.
\end{lemma}

\subsubsection{Proof of \texorpdfstring{\Cref{lem:profile}}{the Profile Lemma}}

\paragraph{Normalizing a feasible solution.} For every cutoff, the feasible values of $\Gamma$ form a closed interval that contains zero and the optimal value. Hence, the same value $\Gamma=U_K$ is feasible at every cutoff. Fix a cutoff and a feasible solution $(W,k)$ with this $\Gamma$. Constraint \eqref{eq:lp-barrier} states that $k(i,y)\le F(i,y)$ for all high $i<1$. Increasing $k(i,y)$ to $F(i,y)$ only lowers the payments to low walks, so we may assume that $k=F$. In particular, $B(i)\ge A(i)$ by \eqref{eq:lp-zero}, and $W$ is concave on $[r,1]$ by \eqref{eq:lp-shape}.

Next, replace $W$ by $\min(W,\Gamma)$, and again set $k=F$. This preserves concavity and gives $W(1)=\Gamma$. The new $W$ is nondecreasing, since it is concave and its right endpoint is a maximum. At an $i$ with $W(i)$ unchanged, the value $F(i,y)$ for $y\le i$ can only increase. At the other $i$, the new value $F(i,y)$ is at least $\Gamma$, so the corresponding stopping and record payments are at most zero. A low walk can always continue instead and receive a nonnegative amount, since backward induction in \eqref{eq:lp-barrier} and \eqref{eq:lp-zero} shows that the values $W(i)$ are nonnegative. Hence, \eqref{eq:lp-budget} still holds, and so does $B\ge A$.

Finally, extend $W$ to prices $x<r$ by requiring $B(x)=A(x)$, i.e., by setting
\[
 W(x)=\frac{\delta A(x)+x\,W(x+\delta)}{x+\delta}
\]
in decreasing order of $x$. In particular, $W(0)=0$. Since $B$ is nondecreasing below $r$ and $B(r)\ge A(r)$, \eqref{eq:B-increment} shows that the slopes are nonincreasing below and across $r$. Hence, $W$ is concave and nondecreasing, and it is a profile.

\paragraph{The initial slope.} For a symmetric walk with running maximum $M$ and current price $p$, the process $F(M,p)$ is a bounded martingale. This is a discrete version of the Az\'ema--Yor martingale~\citep{CEO12,FYY24}. Indeed, $F(M,\cdot)$ is linear, and at $p=M$ an upward step leads to the value $W(M+\delta)$, which agrees with the linear extrapolation of $F(M,\cdot)$. Consider the low walk that starts at $\delta$ and only ends at $0$ or $r$. It can receive the payment $A(M)=F(M,0)$ at zero and $W(r)=F(r,r)$ at $r$. Hence, \eqref{eq:lp-budget} gives $c\delta=W(\delta)=F(\delta,\delta)\le\delta$, i.e., $c\le1$. Moreover, summing \eqref{eq:B-increment} gives
\begin{equation}\label{eq:slope-lower}
 c=\sum_{0<x\le1}\frac{B(x)-B(x-\delta)}{x}\ge\sum_{0<x\le1}\frac{A(x)-A(x-\delta)}{x}\ge-\log\lambda-\frac{\delta}{\lambda}.
\end{equation}
The first inequality follows from summation by parts, since $B\ge A$, with equality at $0$ and $1$. The second holds because the sum approximates $\int_\lambda^1\frac{\dd x}{x}$ by right endpoints. More generally, for every grid point $z\ge\lambda$,
\begin{equation}\label{eq:log-sum}
 0\le\log\frac z\lambda-\sum_{0<x\le z}\frac{A(x)-A(x-\delta)}{x}\le\frac\delta\lambda,
\end{equation}
since the error on each piece of $[\lambda,z]$ is at most its length times the oscillation of $1/x$ on it.

\paragraph{Opposite signs at the extreme cutoffs.} Choose one normalized profile for each cutoff. At $h=0.40$, \eqref{eq:slope-lower} and \eqref{eq:log-sum} give $a\le1+\log0.6+\delta/\lambda<0.49$, so $e<0.196-0.199<0$. At $h=0.48$, $c\le1$ gives $a\ge\log(0.52/\lambda)-\delta/\lambda$. The function $0.48\log(0.52/\lambda)-0.52+\lambda$ is decreasing in $\lambda$ on $[0.386,0.401]$ and exceeds $0.005$ at $\lambda=0.401$, so $e>0$. Unless $e=0$ at some cutoff, in which case we are done, there are two adjacent cutoffs $h$ and $h'=h+\delta$ with $e<0$ at $h$ and $e>0$ at $h'$. Let $r'=1-h'=r-\delta$.

\paragraph{Transferring a profile to the adjacent cutoff.} Let $W'$ be the profile chosen for $h'$, with $B'$ defined accordingly. Define its \emph{transfer} to the cutoff $h$ by keeping its values from $r$ upwards, and extending it below $r$ by $B=A$ as above. The transfer is a profile with cutoff $h$, and only the intercept at $r'$ changes, from $B'(r')$ to $A(r')$. By the first equality in \eqref{eq:slope-lower}, $c$ decreases by $(B'(r')-A(r'))(1/r'-1/r)\le4\delta$. The sum in \eqref{eq:defect} gains the term for $x=r$, which is $\delta/r$. Hence, $a$ increases. Since $a\in[0,1]$ before the transfer, the transfer satisfies $e\ge-2\delta$.

We claim that the transfer satisfies \eqref{eq:profile-budget}. Consider a rule for low walks with cutoff $h$, starting from $b\le h$. Until the walk first reaches $r'$ or stops, the rule is also valid for the cutoff $h'$ with the same payments, since they only involve $F(i,\cdot)$ for $i\ge r$. With the cutoff $h'$, the walk receives $W'(r')$ upon reaching $r'$. With the cutoff $h$, it continues. Unless it visits $h$ before $r$, which has conditional probability $\delta/(r-h)$, it cannot stop before $r$, and its next payment is $W(r)$. We have $W(r)-W'(r')\le\delta$, since the slopes of $W'$ are at most one, and all payments are at most one. The walk reaches $r'$ with probability at most $b/r'$. Since $r-h\ge0.04$ and $r'\ge0.52$, the expected payment exceeds the one for $h'$ by at most
\[
 \frac{b}{r'}\left(\delta+\frac{\delta}{r-h}\right)\le50\delta b.
\]

\paragraph{Interpolation.} If the transfer still satisfies $e\le0$, then $|e|\le2\delta$, and we use it. Otherwise, a convex combination of the transfer and the profile chosen for $h$ satisfies $e=0$, and we use this combination. For a fixed cutoff and a fixed rule, all expected payments are affine in $W$ when $k=F$, so \eqref{eq:profile-budget} holds for the combination, as do the remaining properties.

For the running time, solve the linear programs of \Cref{lem:compact} for all cutoffs, using rational basic solutions. All further steps are rational arithmetic with polynomially many operations. This completes the proof of \Cref{lem:profile}. \hfill$\square$

\subsubsection{Payoffs of Stopped Walks}\label{sec:stopped}

For the rest of this subsection, fix the cutoff $h$ and the profile $W$ of \Cref{lem:profile}. Consider a symmetric walk that starts at any $b\in\grid$ and is absorbed at $0$ and $1$. Let $p$ be its current price, and let $m$ and $M$ be its running minimum and maximum. For $m\le x$, let
\[
 g_m(x)=\Gamma-F(1-m,1-x),
\]
which is nondecreasing in both $m$ and $x$. For a high price $1-m$, this is the record payment for the pair $(m,x)$. Define the \emph{record value} $D$ and the \emph{payoff} $R$ of the walk up to the current time by
\begin{equation}\label{eq:payoff}
 D=\max_{t}\,g_{m_t}(p_t),\qquad R=\max\{F(M,p),\,D,\,\Gamma-B(1-m)\},
\end{equation}
where $t$ ranges over all times up to the current one, and $m_t$ and $p_t$ are the running minimum and the price at time $t$. The maximum defining $D$ is attained when the walk first reaches a new maximum, since an earlier visit to a price at least as high had at least as large a running minimum. The following lemma is the only property of the profile that the algorithm needs.

\begin{lemma}\label{lem:stopped}
For every $b\in\grid$ and every stopping time $\tau$, the payoff satisfies $\E[R_\tau]\le(1+100\delta)b$. This holds even if the stopping time uses additional information, as long as each step is symmetric conditioned on this information.
\end{lemma}

In the proof, we construct a bounded supermartingale that starts at a value of at most $(1+100\delta)b$ and is at least $R$ at all times. If $b=0$, then $R=\max\{0,\Gamma-F(1,1)\}=0$. We first consider $0<b\le h$, distinguishing whether the walk has reached $r$.

\paragraph{After reaching $r$.} We claim that
\begin{equation}\label{eq:join}
 W(r)=A(r)+r(1-a),\qquad d(r)\le1-a,\qquad F(r,h)\ge h-e.
\end{equation}
By \eqref{eq:B-increment} and $B=A$ below $r$, we have $1-a=d(r-\delta)-(A(r)-A(r-\delta))/r$. Since $W(r)=B(r-\delta)+r\,d(r-\delta)$, the first identity follows. The second claim follows from $W(r)=B(r)+r\,d(r)\ge A(r)+r\,d(r)$. Therefore, $F(r,h)=W(r)-(r-h)d(r)\ge A(r)+h(1-a)=h-e$.

Since $d(r)\le1$ and $e\le10\delta$, we get $F(r,m)\ge m-10\delta$ for all $m\le h$. After the walk has reached $r$, we have $M\ge r$ and $m\le h$, so
\[
 \Gamma-B(1-m)\le\Gamma-A(1-m)\le m\le F(r,m)+10\delta\le F(M,p)+10\delta.
\]
To bound $D$, note that the running minimum has been at most $h$ at all times. By monotonicity, $D\le\Gamma-F(r,1-M)$. At $M=r$, this bound is $\Gamma-F(r,h)\le\Gamma-h+10\delta=A(r)+10\delta$, and it increases in $M$ with slope $d(r)\le1$. Hence, $D\le A(M)+10\delta\le F(M,p)+10\delta$. We conclude that the martingale $F(M,p)+10\delta$ is at least $R$ from the first visit to $r$ on. At this visit, its value is $W(r)+10\delta$.

\paragraph{Before reaching $r$.} Consider the following stopping problem. At $0$, the walk receives $\max\{A(M),D\}$. At $r$, it receives $W(r)+10\delta$. Whenever $p=m$, including at later visits to the current minimum, it may stop and receive $\Gamma-B(1-m)$. Let $V$ be the optimal expected payment given the current state $(p,m,M,D)$. It exists, by approximation with finite horizons, since the payments are bounded and the walk ends almost surely. The process $V$ is a supermartingale until the walk reaches $0$ or $r$.

First, we bound the initial value of $V$. We claim that some optimal rule never stops at a later visit to the current minimum. For a fixed $p=m$, the value of continuing for one step and then acting optimally is nondecreasing in $M$ and $D$. Indeed, we can couple the future steps, and then the stopping payments and the payment at $r$ are identical, while the payment at $0$ can only increase. Between two visits to $m$ without a new minimum, $M$ and $D$ can only increase. Hence, a rule that stops only if this is strictly better than continuing never stops at a later visit. Such a rule is optimal, since the walk ends almost surely. At first visits to a new minimum, all the relevant information is contained in the record list. The initial value of $V$ is therefore at most the bound in \eqref{eq:profile-budget} plus $10\delta$ times the probability of reaching $r$, which is at most $b/r$.

Next, we show that $V\ge R$ before the walk reaches $0$ or $r$.
\begin{itemize}
\item $V\ge F(M,p)$: continue until $0$ or $r$, and use the martingale $F(M,p)$, which ends at $A(M)$ or $W(r)$.
\item $V\ge D$: continue until $0$ or $r$. At $0$, all previous records are still available. At $r$, we have $W(r)+10\delta\ge A(r)+10\delta\ge D$.
\item $V\ge\Gamma-B(1-m)$: continue until the walk returns to $m$, where it can stop for this payment, or reaches $r$, where it receives $W(r)+10\delta\ge F(r,h)+10\delta\ge h\ge m\ge\Gamma-B(1-m)$.
\end{itemize}

At $r$, the values of $V$ and of the martingale $F(M,p)+10\delta$ agree. Combining the two gives a bounded supermartingale that is at least $R$ at all times and whose initial value is at most $(1+50\delta)b+10\delta b/r\le(1+100\delta)b$. The argument remains valid if the stopping time uses additional information, since the supermartingale property only requires symmetric steps. This proves \Cref{lem:stopped} for $0<b\le h$.

\paragraph{Starting above the cutoff.} For $b>h$, we construct a bounded martingale with initial value at most $b$ that is at all times at least $F(M,p)$, $D$, and $m$. This is sufficient, since $\Gamma-B(1-m)\le\Gamma-A(1-m)\le m$.

\paragraph{A martingale for functions of the maximum.} For a nondecreasing function $f$ on $\grid$, let
\begin{equation}\label{eq:HK}
 H_f(M,p)=f(M)+p\sum_{M<x\le1}\frac{f(x)-f(x-\delta)}x .
\end{equation}
This is the conditional expectation of $f$ applied to the maximum of the walk at absorption, since a walk at $p$ reaches $x>M$ with probability $p/x$. Hence, $H_f(M,p)$ is a bounded martingale. It is nondecreasing in $f$, and in $M$ and $p$ for $p\le M$. By \eqref{eq:B-increment}, $H_B=F$. In particular, $F(M,p)\ge F(p,p)=W(p)$.

\paragraph{Starting prices $b\ge1/2$.} Since $c\le1$, the function $\Delta(x)=x-W(x)$ is nonnegative and nondecreasing. By monotonicity, $D\le\Gamma-F(1-M,1-M)=\Gamma-W(1-M)$. Since $M\ge b\ge1/2>\lambda$, we have $B(M)\ge M-\lambda$, and hence
\[
 D-B(M)\le(1-M)-W(1-M)=\Delta(1-M)\le\Delta(b).
\]
Also, $m=W(m)+\Delta(m)\le F(M,p)+\Delta(b)$. Therefore, the martingale $F(M,p)+\Delta(b)$, whose initial value is $W(b)+\Delta(b)=b$, is sufficient.

\paragraph{Starting prices $h<b<1/2$.} For $M\ge b$, let $f(M)=\max\{B(M),g_b(M)\}$. This is nondecreasing with $f(1)=\Gamma$. We claim that
\begin{equation}\label{eq:HK-bound}
 H_f(b,b)\le b .
\end{equation}
Given this claim, consider the martingale $H_f(M,p)+b-H_f(b,b)$, whose initial value is $b$. It is at least $H_B(M,p)=F(M,p)$, and at least $f(M)\ge g_b(M)\ge D$. By \eqref{eq:HK-bound} and $f(b)\ge0$, the slope of $H_f(b,\cdot)$ is at most one, so
\[
 H_f(M,p)+b-H_f(b,b)\ge H_f(b,m)+b-H_f(b,b)\ge m .
\]

It remains to prove \eqref{eq:HK-bound}. First, note that $h>\lambda$, since otherwise $h\le0.401$ and $r-\lambda\ge0.198$, while \eqref{eq:slope-lower} and \eqref{eq:log-sum} give $a\le1+\log0.6+\delta/\lambda<0.49$, which contradicts $|ah-(r-\lambda)|\le10\delta$. For real $b\in[h,1/2]$, let
\[
 \alpha_b=1-c+\log\frac{1-b}\lambda,\qquad T_b=1-\frac{1-b-\lambda}{\alpha_b},\qquad\Lambda_b=-c+\log\frac b\lambda+\frac\lambda b .
\]
We have $0.22<\alpha_b<0.536$. Indeed, $\alpha_b$ is smallest at $b=1/2$, where it is at least $\log(0.5/0.401)$, and largest at $b=h$, where \eqref{eq:log-sum} and $|e|\le10\delta$ give $\alpha_h\le(r-\lambda)/h+(10/h+1/\lambda)\delta<0.536$.

Since $b$ and $1-b$ are below $r$ and at least $\lambda$, we can use $B=A$ and \eqref{eq:log-sum} to bound the slopes there. This gives $1-W(b)/b\ge\Lambda_b-\delta/\lambda$ and, for $M\ge b$,
\[
 g_b(M)-B(M)\le b-(1-M)\,d(1-b)-(M-\lambda)\le\alpha_b(T_b-M).
\]
The maximum at absorption is a grid point $x\in[b,1)$ with probability $b\delta/(x(x+\delta))$, and $f(1)=B(1)$. Let $\phi(t)=t-1-\log t$. Then,
\begin{align*}
 \frac{H_f(b,b)-W(b)}b&\le\sum_{b\le x<1}\frac{\delta\,\alpha_b(T_b-x)_+}{x(x+\delta)}\le\int_b^1\frac{\alpha_b(T_b-x)_+}{x^2}\dd x+1.5\delta\\
 &=\alpha_b\,\phi\bigl(\max\{1,T_b/b\}\bigr)+1.5\delta .
\end{align*}
The second inequality holds because $\delta/(x(x+\delta))=\int_x^{x+\delta}u^{-2}\dd u$ and $\alpha_b(T_b-x)_+$ is $1$-Lipschitz, so the error is at most $\delta(1/b-1)$. Let $P_b=\alpha_b\,\phi(\max\{1,T_b/b\})$. To prove \eqref{eq:HK-bound}, it suffices to show that
\begin{equation}\label{eq:gap}
 \Lambda_b-P_b\ge(1/\lambda+1.5)\delta .
\end{equation}

The function $\Lambda_b$ is nondecreasing for $b\ge\lambda$. Both $\alpha_b$ and $T_b/b$ are decreasing on $[h,1/2]$, where the latter follows from
\[
 \alpha_b^2\bigl(T_b-b\,T_b'\bigr)=\alpha_b^2-(1-\lambda)\alpha_b+b\left(1-\frac\lambda{1-b}\right)\ge0.099-\frac{0.614^2}4>0 .
\]
Here, the last term before the inequality is smallest at $b=1/2$, since its derivative $1-\lambda/(1-b)^2$ is negative on $[h,1/2]$. Hence, $P_b$ is nonincreasing, and it suffices to bound $\Lambda_h-P_h$. Let $t=r/h\ge13/12$. A direct calculation gives
\[
 \Lambda_h-\phi(t)=\frac{\alpha_hh-r+\lambda}h,\qquad T_h-r=\frac{\alpha_hh-r+\lambda}{\alpha_h},
\]
so $|e|\le10\delta$ and \eqref{eq:log-sum} imply $|\Lambda_h-\phi(t)|\le28\delta$ and $|T_h/h-t|\le130\delta$. Since $\phi$ is increasing and $1$-Lipschitz on $[1,\infty)$, and $\phi(t)=\int_1^t\frac{u-1}u\dd u\ge\frac{(t-1)^2}{2t}\ge\frac1{312}$,
\[
 \Lambda_b-P_b\ge\Lambda_h-P_h\ge(1-\alpha_h)\phi(t)-158\delta\ge\frac{0.464}{312}-158\delta .
\]
For $K\ge10^7$, this proves \eqref{eq:gap}. This completes the proof of \Cref{lem:stopped}. \hfill$\square$

\subsection{A Fixed-Grid Algorithm for General Graphs}\label{sec:fixed}

We now turn a price profile into an online algorithm. We continue to use a grid of mesh $\delta=1/K$. We state the properties of the profile needed for each step so that the same deadline rule can also be used when the price function changes over time.

\paragraph{Price functions.} A \emph{price function} is a nondecreasing, concave, and $1$-Lipschitz function $W:\grid\to[0,1]$ with $W(0)=0$. For a price function, let $\Gamma=W(1)$, and define $d$, $B$, and $F$ by \eqref{eq:BF}. As for profiles, $F$ is nondecreasing in both arguments, and $0\le F\le\Gamma$. The profile of \Cref{lem:profile} is a price function, since $d\le c\le1$. Let
\begin{equation}\label{eq:constants}
 s=1+\delta,\qquad C=(1+100\delta)s.
\end{equation}
For the profile of \Cref{lem:profile}, our goal is a competitive ratio of $\Gamma/C=U_K/((1+100/K)(1+1/K))$.

\subsubsection{Pairings of Price Walks}\label{sec:pairings}

Fix a price function $W$ on the grid and a time during the execution of the algorithm. Let $G$ be the graph revealed so far, and let $L$ be the set of live vertices. A \emph{price vector} assigns a price $z_w\in[0,1]$ to each live vertex, such that the prices of the endpoints of each edge sum to at least one:
\[
 Z_L=\{z\in[0,1]^L: z_u+z_v\ge1\text{ for every edge }uv\text{ of }G\text{ with }u,v\in L\}.
\]
These prices are real numbers that need not lie on the grid. We scale them up slightly so that rounding to the grid preserves the constraints.

\paragraph{Walks.} Given $z\in Z_L$, each live vertex $w$ performs a random walk on $\grid$ as follows. Let $\hat z_w=\min\{1,sz_w\}$. The walk starts at one of the two adjacent grid points that enclose $\hat z_w$, chosen at random such that its expected starting price is at most $\hat z_w$. If $\hat z_w\in\grid$, it starts at $\hat z_w$. At each time, the walk may stop or move to an adjacent grid point. Given the past and the fact that it continues, it moves up with probability at most $1/2$. It stops at the latest when it reaches $0$ or $1$. The walks of different vertices need not be defined on a common probability space.

For a stopped walk of $w$, let $t_w$, $m_w$, and $M_w$ be its final price, minimum, and maximum. Let
\[
 Q_w=F(M_w,t_w),
\]
and let $R_w$ be the final payoff in \eqref{eq:payoff}. Clearly, $R_w\ge Q_w$.

\begin{lemma}\label{lem:expected-payoff}
Let $W$ be the profile of \Cref{lem:profile}. For every live vertex $w$ and every walk as above, $\E[Q_w]\le c\,s\,z_w$ and $\E[R_w]\le\min\{Cz_w,\Gamma\}$.
\end{lemma}
\begin{proof}
For a symmetric walk, $F(M,p)$ is a martingale. Since $F$ is nondecreasing in $p$, it is a supermartingale for the walks that we consider. Its initial value at a starting price $b$ is $W(b)\le cb$, by concavity. Averaging over the starting price gives the first bound.

For the second bound, first fix the starting price $b$. Couple the walk with a symmetric walk that starts at $b$, using the same uniform random number in each step to decide whether to move up. The symmetric walk stays weakly above the original walk. Run it until it reaches $1$ or the original walk stops. If the symmetric walk reaches $1$, its payoff is $\Gamma$, which is the largest possible value. Otherwise, the prices of the symmetric walk are weakly larger at all times, and the payoff $R$ is nondecreasing in all prices of a walk. Hence, the payoff of the original walk is at most that of the stopped symmetric walk, whose expectation is at most $(1+100\delta)b$ by \Cref{lem:stopped}. Averaging over the starting price gives $\E[R_w]\le(1+100\delta)sz_w=Cz_w$. Finally, $R_w\le\Gamma$ always holds.
\end{proof}

\paragraph{Compatible outcomes.} We now pair the outcomes of the walks across the edges of $G$. Let $uv$ be an edge between two live vertices such that $u$ arrived before $v$. We call $u$ the \emph{older} and $v$ the \emph{newer} endpoint. An outcome of the walk of $u$ and an outcome of the walk of $v$ are \emph{compatible} if at least one of the following two conditions holds.
\begin{enumerate}
\item[(i)] At some time, the walk of $v$ is at a price $x$ and has running minimum $m$ such that $M_u\ge1-m$ and $t_u\ge1-x$.
\item[(ii)] The final minimum of $v$ satisfies $M_u\ge1-m_v$.
\end{enumerate}
In other words, only the newer endpoint needs to provide a \emph{witness} for the edge. This asymmetry reflects the order in which the algorithm learns about the vertices.

\begin{lemma}\label{lem:witness}
If the outcomes of the older endpoint $u$ and the newer endpoint $v$ are compatible, then $Q_u+R_v\ge\Gamma$.
\end{lemma}
\begin{proof}
In case (i), monotonicity of $F$ gives $Q_u=F(M_u,t_u)\ge F(1-m,1-x)$, while $R_v\ge g_m(x)=\Gamma-F(1-m,1-x)$. In case (ii), $Q_u\ge B(M_u)\ge B(1-m_v)$, while $R_v\ge\Gamma-B(1-m_v)$.
\end{proof}

\paragraph{Pairings and the potential.} A \emph{pairing} for a price vector $z\in Z_L$ consists of a walk for each live vertex and a fractional matching of the outcomes. Each live vertex distributes its unit probability mass of outcomes among its incident edges and the option of staying unpaired. Each expired vertex distributes a unit mass, without any outcomes, in the same way. For each edge, the two endpoints assign the same mass to it. If both endpoints are live, this mass is coupled such that all coupled outcomes are compatible. If at least one endpoint has expired, there is no further restriction. The coupling may depend on the completed walks, and we require no consistency between the couplings of different edges.

A pairing earns $\Gamma$ for each unit of mass on an edge, counted once per edge, and $Q_w$ for each unpaired outcome of each live vertex $w$, integrated over the mass. Unpaired mass of expired vertices earns nothing. Let $\Phi_{G,L}(z)$ be the maximum total earnings of a pairing for $z$. The maximum exists because the possible pairings can be described by a compact set, as we show in \Cref{lem:label-lp}. If no vertex is live, then
\begin{equation}\label{eq:final-potential}
 \Phi_{G,\varnothing}\ge\Gamma\cdot\opt,
\end{equation}
where $\opt$ refers to $G$, since the edges of a maximum matching form a pairing.

\subsubsection{Monotonicity and Concavity}\label{sec:joining}

Two properties of the pairing value allow us to make a single decision that works for every price vector.

\begin{lemma}\label{lem:concave}
The function $\Phi_{G,L}$ is nondecreasing in each coordinate and concave on $Z_L$.
\end{lemma}
\begin{proof}
For monotonicity, let $z\le z'$ be in $Z_L$. We start at $z'$, decrease all prices deterministically along the line segment to $z$, and then use an optimal pairing for $z$. For concavity, let $z'=\theta z^1+(1-\theta)z^2$ with $z^1,z^2\in Z_L$ and $\theta\in(0,1)$. We start at $z'$, move randomly along the segment between $z^1$ and $z^2$ until we reach $z^1$ or $z^2$, with probabilities $\theta$ and $1-\theta$, and then use an optimal pairing for the endpoint that we reached. In both cases, we need to turn the combined process into walks on the grid that remain compatible, and to show that the earnings do not decrease.

\emph{The common prefix.} We move along the segment between consecutive \emph{knots}: the starting point, the endpoints, and all points where some scaled coordinate $sz_w\le1$ crosses a grid point. In the random case, from an interior knot we move to one of the two adjacent knots, with probabilities that preserve the mean, until we reach an endpoint. This happens almost surely, and with the required probabilities. If $z^1=z^2$, there is nothing to show. All price vectors along the way are in $Z_L$, which is convex.

\emph{Recording on the grid.} For each vertex $w$, follow its scaled and capped price $\hat z_w$ along the prefix, and then its walk in the pairing for the endpoint. Record the first grid point that is visited, and after that each visit to a grid point different from the last recorded one. Stop recording when $0$ or $1$ is recorded. No grid point is skipped, so consecutive recorded prices are adjacent. If the prefix visits no grid point, the starting price of the original walk is recorded first. This is a valid walk for the price $z'_w$. Indeed, the combined process is a bounded supermartingale, since capping preserves this property and the original walk starts at an expected price of at most the scaled price at the endpoint. By optional stopping, the first recorded price has expectation at most $\hat z'_w$. Also by optional stopping, the expected change between one recorded price and the next is at most zero, where we count a change of zero if no further price is recorded. Conditioned on a further recorded price, the expected change is therefore also at most zero, so the walk moves up with probability at most $1/2$.

\emph{The new pairing.} Conditioned on the prefix, use the same couplings as in the pairing for the endpoint. If the walk of a vertex $w$ reaches $1$ during the prefix, unpair its mass from all edges to live vertices. The recorded walk of $w$ ends at $1$, so now $Q_w=F(1,1)=\Gamma$, and the earnings do not decrease. Mass on edges to expired vertices is kept. If the walk of $w$ reaches $0$ during the prefix, the original process also stays at $0$. In all other cases, the final price does not change, and the maximum can only increase. Hence, the earnings of unpaired outcomes do not decrease.

\emph{Compatibility.} It remains to show that coupled outcomes of an edge $uv$ between live vertices are still compatible, where $u$ is older, and neither walk reached $1$ during the prefix. We keep the witness from the original pairing. In case (i), the visit of $v$ to $x$ is still recorded, or $x$ was the last recorded price at that time. The final price $t_u$ is unchanged, so $t_u\ge1-x$. The maximum of $u$ can only have increased. The minimum of $v$, in either case, can only have decreased, by a recorded visit to a price $m$ during the prefix. At that time, the scaled price of $v$ was $m$, so the scaled price of $u$ was at least $s-m=1+\delta-m$. The recorded price of $u$ always differs from its current scaled price by at most $\delta$. If nothing had been recorded for $u$, then its first recorded price is one of the two grid points that enclose its scaled price at that time. In either case, $M_u\ge1-m$, as required.
\end{proof}

\subsubsection{The Potential and the Algorithm}\label{sec:potential}

Let $\alg$ also denote the total weight assigned so far, and let $a=(a_w)_{w\in L}$ be the vector of remaining capacities of the live vertices. For a price function $W$, define the \emph{potential}
\begin{equation}\label{eq:potential}
 J_W(G,L,a)=\max_{z\in Z_L}\left\{\frac1C\,\Phi_{G,L}(z)-\sum_{w\in L}a_wz_w\right\},
\end{equation}
where $\Phi_{G,L}$ and $C$ depend on $W$ and its grid. The potential is the largest amount by which the value of a pairing exceeds the value of the remaining capacities. The algorithm only assigns weights at deadlines, and maintains
\begin{equation}\label{eq:invariant}
 \alg\ge J_W(G,L,a).
\end{equation}
Initially, both sides are zero. After all vertices have expired, \eqref{eq:final-potential} gives $\alg\ge\frac\Gamma C\,\opt$. It remains to maintain \eqref{eq:invariant}. The next lemma is the only step that uses the bound on stopped walks in \Cref{lem:stopped}.

\begin{lemma}\label{lem:arrival}
Let $W$ be the profile of \Cref{lem:profile}. Then, the potential $J_W$ does not increase when a vertex arrives.
\end{lemma}
\begin{proof}
Let $G$ and $L$ be the graph and the live set before the arrival of $v$, let $G^+$ be the new graph, and let $L^+=L\cup\{v\}$. All neighbors of $v$ in $G^+$ are live and older than $v$. Fix $z\in Z_{L^+}$ and an optimal pairing for it. Remove the walk of $v$, and let all outcomes that were paired with $v$ be unpaired. The result is a pairing for the restriction of $z$ to $L$. For each unit of mass that was paired with an outcome of a neighbor $u$, the earnings change from $\Gamma$ to $Q_u\ge\Gamma-R_v$, by \Cref{lem:witness}. For each unpaired outcome of $v$, we lose $Q_v\le R_v$. The total loss is at most $\E[R_v]\le Cz_v$ by \Cref{lem:expected-payoff}. Therefore, $\frac1C\,\Phi_{G^+,L^+}(z)\le\frac1C\,\Phi_{G,L}(z|_L)+z_v$. Since the capacity of $v$ is one, the term $a_vz_v=z_v$ in \eqref{eq:potential} covers the difference.
\end{proof}

At the deadline of a vertex $u$, let $L'=L\setminus\{u\}$, and let $A$ be the set of live neighbors of $u$. The algorithm assigns a weight $x_v$ to the edge $uv$ for each $v\in A$. An \emph{allocation} $x$ is feasible if $0\le x_v\le a_v$ for all $v\in A$ and $\sum_{v\in A}x_v\le a_u$. We write $a-x$ for the remaining capacities of the vertices in $L'$ after the allocation, where $x_v=0$ for $v\notin A$.

\begin{lemma}\label{lem:deadline}
For every price function $W$, the deadline of $u$ satisfies
\begin{equation}\label{eq:deadline}
 \min_{x\text{ feasible}}\left\{J_W(G,L',a-x)-\sum_{v\in A}x_v\right\}\le J_W(G,L,a).
\end{equation}
\end{lemma}
\begin{proof}
\emph{A single price vector.} Fix $z\in Z_{L'}$. We first show that some feasible allocation $x$ satisfies
\begin{equation}\label{eq:deadline-z}
 \frac1C\,\Phi_{G,L'}(z)-\sum_{v\in L'}a_vz_v-\sum_{v\in A}x_v(1-z_v)\le J_W(G,L,a).
\end{equation}
By linear programming duality,
\begin{equation}\label{eq:star-dual}
 \max_{x\text{ feasible}}\sum_{v\in A}x_v(1-z_v)=\min\Bigl\{a_uq+\sum_{v\in A}a_ve_v: q,e_v\ge0,\ q+z_v+e_v\ge1\text{ for all }v\in A\Bigr\}.
\end{equation}
Take an optimal dual solution with $0\le q\le1$ and $e_v=(1-q-z_v)_+$ for $v\in A$, and let $e_v=0$ for $v\in L'\setminus A$. The vector that assigns $q$ to $u$ and $z_v+e_v$ to each $v\in L'$ belongs to $Z_L$. We claim that
\begin{equation}\label{eq:revive}
 \Phi_{G,L}(q,z+e)\ge\Phi_{G,L'}(z).
\end{equation}
By \Cref{lem:concave}, there is a pairing for the live set $L'$ and the prices $z+e$ that earns at least $\Phi_{G,L'}(z)$. In this pairing, $u$ has expired. We turn $u$ into a live vertex whose walk starts according to the price $q$ and stops immediately. The mass of $u$ is distributed among its edges as before, independently of its starting price, and the mass that is unpaired earns at least zero. We need to check compatibility on the edges to $v\in A$. Since $s(q+z_v+e_v)\ge1+\delta$ and the starting price of each walk is less than $\delta$ below its scaled and capped price, the starting prices of $u$ and $v$ sum to more than $1-\delta$, and hence to at least one, as both are on the grid. If $u$ is older, condition (i) holds at the first visit of $v$, since $M_u=t_u$ is the starting price of $u$. If $u$ is newer, condition (ii) holds, since $m_u$ is the starting price of $u$ and $M_v$ is at least the starting price of $v$. This proves \eqref{eq:revive}.

By \eqref{eq:revive} and the definition of the potential at the prices $(q,z+e)$,
\[
 \frac1C\,\Phi_{G,L'}(z)-\sum_{v\in L'}a_vz_v-\Bigl(a_uq+\sum_{v\in A}a_ve_v\Bigr)\le J_W(G,L,a).
\]
Together with \eqref{eq:star-dual}, this gives a feasible allocation that satisfies \eqref{eq:deadline-z}.

\emph{All price vectors.} We want a single $x$ that satisfies \eqref{eq:deadline-z} for all $z\in Z_{L'}$, which is equivalent to \eqref{eq:deadline}. The set of feasible allocations is compact, and the constraint for each $z$ is a closed condition on $x$, so it suffices to consider finitely many price vectors $z^1,\ldots,z^\ell$. By the minimax theorem, it suffices to find, for all convex weights $\theta_1,\ldots,\theta_\ell$, an allocation that satisfies the weighted average of the $\ell$ constraints. The left-hand side of \eqref{eq:deadline-z} is concave in $z$ by \Cref{lem:concave}. Hence, an allocation that satisfies the constraint for the single vector $\sum_i\theta_iz^i\in Z_{L'}$ also satisfies the average, and we have shown that such an allocation exists.
\end{proof}

\paragraph{The fixed-grid algorithm.} At each deadline, the algorithm chooses a feasible allocation that attains the minimum in \eqref{eq:deadline}, breaking ties lexicographically in the order of arrival. It does nothing at arrivals.

\paragraph{Proof of \texorpdfstring{\Cref{lem:sandwich}}{the sandwich lemma}.} The upper bound was proved in \Cref{sec:upper}. For the lower bound, run the fixed-grid algorithm with the profile of \Cref{lem:profile}. By \Cref{lem:arrival,lem:deadline}, it maintains \eqref{eq:invariant}, so it is $\Gamma/C$-competitive on general graphs, where $\Gamma=U_K$. \hfill$\square$

\subsubsection{Implementing the Deadline Rule}\label{sec:implementation}

We now show how to compute the allocation at a deadline for any rational price function $W$. Let $k$ be the number of vertices that have arrived so far. The running time will be polynomial in $K$, $k$, and the bit lengths of $W$ and the capacities. We first describe $\Phi_{G,L}$ by linear programs of polynomial size, one for each cell of a partition of $Z_L$. We then derive a separation oracle for its hypograph.

\paragraph{Labels.} The outcome of a walk enters a pairing only through a small amount of information. When a walk ends, it chooses one of the following \emph{labels}, whose entries are grid points.
\begin{itemize}
\item A label $(M,t)$, consisting of the final maximum and price. It is used for unpaired outcomes and for the older endpoint of an edge.
\item A \emph{visit label} $(m,x)$, available if the walk visited $x$ at a time when its running minimum was $m$, or a label with the final minimum. These are used for the newer endpoint of an edge.
\item A \emph{free label}, used for edges to expired vertices.
\end{itemize}
Whether two outcomes are compatible can be decided from their labels. Hence, given the distributions of the labels of all live vertices, the best pairing is a linear program with polynomially many variables: it distributes the mass of each label among the unpaired option and the compatible labels of neighbors, subject to the masses being equal on both sides, and the mass of each expired vertex among its edges.

\paragraph{One mark suffices.} Many visit labels can be available at the end of a walk. We restrict each walk to keep a single \emph{mark}, which is initially its first visit and can be replaced by the current visit at any time, and to offer only its final mark as a visit label. This does not change the set of achievable label distributions. To see this, assign arbitrary real weights to all labels. A walk that always keeps the visit of maximum weight so far can offer the best visit label at the end, and all other labels depend only on the final price, minimum, and maximum. Hence, every linear function has the same supremum over both sets. Both sets are convex, and the restricted one is a compact polytope by \Cref{lem:label-lp}, so they coincide.

\paragraph{Cells.} Divide $[0,1]$ into closed intervals at the points $j/(K+1)$ for $0\le j\le K+1$. These are the points at which the scaled price $sz$ is on the grid, or equal to $1+\delta$. A \emph{cell} is a product of such intervals over the live vertices. Within a cell, the two possible starting prices of each walk are fixed.

\begin{lemma}\label{lem:label-lp}
For each cell, there is a linear program of size polynomial in $K$ and $k$, with a fixed constraint matrix and a right-hand side that is affine in $z$, whose optimal value is $\Phi_{G,L}(z)$ for all $z\in Z_L$ in the cell. In particular, the maximum in the definition of $\Phi_{G,L}(z)$ exists.
\end{lemma}
\begin{proof}
\emph{Flow variables.} For each live vertex, consider the states $(p,m,M,a,x)$ consisting of the current price, minimum, maximum, and mark. When the walk enters a state, it may first replace the mark by the current visit. It then ends with an available label, takes a symmetric step, or takes a deterministic step down. At $0$ and $1$, it must end. Mixtures of the two kinds of steps realize every probability of moving up in $[0,1/2]$. We use a variable for the mass that takes each action in each state, and one flow conservation constraint per state, where the incoming mass includes the initial mass. There are $O(K^5)$ states per vertex. The mass that ends with each label feeds into the pairing constraints above.

Every feasible flow is realized by a walk. In integer units $i=Kp$, the nonnegative potential $i(2K-i)$ decreases in expectation by at least one in each step, so the expected number of steps is at most $K^2$, regardless of the choice of actions. Given a feasible flow, choose each action with probability proportional to its mass in the current state. The resulting process is transient, so its flow conservation constraints have a unique solution, which is the given flow. In particular, the set of feasible flows is bounded, and the maximum exists.

\emph{Starting prices.} Let the interval for a vertex $w$ be $[j/(K+1),(j+1)/(K+1)]$. If $j<K$, the walk starts at $j/K$ or $(j+1)/K$, where the mass at the upper point is at most $(K+1)z_w-j$ and the total mass is one. If $j=K$, all mass starts at $1$. The right-hand side is affine in $z$.

\emph{Boundaries of cells.} In the interior of a cell, these are exactly the valid starting distributions. At the upper end $z_w=(j+1)/(K+1)$ of an interval with $j<K$, the program also allows mass to start at $j/K$, although the scaled price is $(j+1)/K$. We show that this does not increase the value. Let this mass start at $(j+1)/K$ instead. If $j+1<K$, let it take a deterministic step down, and then proceed as before. All minima at later visits are preserved, and the maximum can only increase, so compatibility and earnings are preserved. If $j+1=K$, let it stop at $1$ and unpair it from all edges to live vertices. As in the proof of \Cref{lem:concave}, the earnings do not decrease.
\end{proof}

\paragraph{A separation oracle.} Consider the hypograph
\[
 \mathcal H_{G,L}=\{(z,y): z\in Z_L,\ 0\le y\le\Phi_{G,L}(z)\}.
\]
It is convex by \Cref{lem:concave}. By \Cref{lem:label-lp}, it is a finite union of projections of rational polytopes, one for each cell, and hence a rational polytope. Each of these polytopes is described by polynomially many constraints with coefficients of polynomial bit length, so the vertices and facets of $\mathcal H_{G,L}$ have polynomial bit length.

\begin{lemma}\label{lem:oracle}
There is a separation oracle for $\mathcal H_{G,L}$ whose running time is polynomial in $K$, $k$, and the bit lengths of $W$ and the query point.
\end{lemma}
\begin{proof}
Violations of $z\in Z_L$ or $y\ge0$ are easy to find. Assume that $z\in Z_L$. If $L=\varnothing$, solve a single linear program. Otherwise, move from $z$ slightly towards a fixed strictly interior point of $Z_L$ that avoids the boundaries of the cells, such as the vector with all coordinates equal to $1-\frac{1}{2(K+1)}$. This yields a cell that contains $z$ and an interior point $z'$ of both this cell and $Z_L$ on the same line, with polynomial bit length.

Compute $\Phi_{G,L}(z)$ using the linear program of this cell. Its dual minimizes, over a fixed polyhedron, an objective that is affine in the price vector. Among all optimal dual solutions at $z$, choose a basic one that minimizes the dual objective at $z'$. This solution defines an affine function $l$ of the price vector with $l\ge\Phi_{G,L}$ on the cell and $l(z)=\Phi_{G,L}(z)$. Moreover, $l$ and $\Phi_{G,L}$ also coincide at $z+t(z'-z)$ for all sufficiently small $t>0$. Indeed, the dual has finitely many basic solutions, whose objectives are affine along the segment, and our choice minimizes first the value at $z$ and then the slope.

We claim that $l\ge\Phi_{G,L}$ on all of $Z_L$. Let $\bar z$ be such a point $z+t(z'-z)$ in the interior of the cell. If $l(\hat z)<\Phi_{G,L}(\hat z)$ for some $\hat z\in Z_L$, then concavity of $\Phi_{G,L}-l$ along the segment from $\bar z$ to $\hat z$ yields points arbitrarily close to $\bar z$, and thus in the cell, where $\Phi_{G,L}>l$, which is a contradiction. Hence, if the query satisfies $y>\Phi_{G,L}(z)$, the inequality $y'\le l(z')$, for all points $(z',y')$, separates it from $\mathcal H_{G,L}$.
\end{proof}

\paragraph{Computing the allocation.} We minimize $y$ over all feasible allocations $x$ and all numbers $y$ with $|y|\le2k+2$ such that
\begin{equation}\label{eq:epigraph}
 y\ge\frac1C\,\Phi_{G,L'}(z)-\sum_{v\in L'}a_vz_v-\sum_{v\in A}x_v(1-z_v)\qquad\text{for all }z\in Z_{L'}.
\end{equation}
The bound on $|y|$ does not exclude an optimal solution, since all terms are bounded by $k$. To separate a candidate $(x,y)$, maximize the right-hand side of \eqref{eq:epigraph} over $\mathcal H_{G,L'}$, where the second coordinate of a point in $\mathcal H_{G,L'}$ replaces $\Phi_{G,L'}(z)$. A maximizing vertex gives a violated constraint if there is one. By the equivalence of separation and optimization for rational polyhedra~\citep{GLS93} and \Cref{lem:oracle}, this takes polynomial time. A second application of the same equivalence yields the lexicographically smallest optimal allocation.

\paragraph{Bit lengths.} The bit lengths of the capacities do not blow up over the course of the algorithm, even if we use a different rational price function at each deadline. Let $q$ be a common denominator of the current capacities. The constraint \eqref{eq:epigraph} for each vertex of $\mathcal H_{G,L'}$ can be scaled to have integer coefficients and a right-hand side in $q^{-1}\mathbb Z$, where the bit lengths of the coefficients are polynomial in $K$, $k$, and the bit length of $W$, and do not depend on $q$. The same holds for the feasibility constraints. The chosen allocation is determined by a nonsingular subsystem of tight constraints. By Cramer's rule, the new common denominator can be chosen as $q$ times the absolute value of the determinant of an integer matrix. Hence, each deadline adds only polynomially many bits.

\subsection{Changing the Grid}\label{sec:optimal}

By \Cref{lem:sandwich}, the fixed-grid algorithm is $(\rho-O(1/K))$-competitive. To attain $\rho$ exactly, we refine the grid as more vertices arrive. The remainder of \Cref{sec:fractional} has the following structure. In this subsection, we show that the potential changes only slightly if we change the grid, provided that the two price functions are close to each other. This lets us define a potential for functions on $[0,1]$. In \Cref{sec:optimal-profile}, we identify a function $W_\star$ on $[0,1]$ whose potential certifies the ratio $\rho$. In \Cref{sec:sampling}, we show how to approximate $W_\star$. In \Cref{sec:final}, we combine these ingredients. The algorithm uses finer and finer approximations of $W_\star$, and the total error is covered by a constant surplus that it earns when the first edge appears.

The main difficulty in comparing two grids is that the earnings of unpaired outcomes depend on the slopes of the price function, and two functions that are uniformly close can have very different slopes. We therefore shift all prices up slightly before we compare them. Concavity then bounds the slope of one function by a difference quotient of the other.

\begin{lemma}\label{lem:gridchange}
Let $0<\xi\le10^{-3}$, and let $W_1$ and $W_2$ be price functions on two grids of mesh at most $\xi^2$ whose linear interpolations differ by at most $4\xi^2$ everywhere. If $k$ vertices have arrived, then
\[
 |J_{W_1}(G,L,a)-J_{W_2}(G,L,a)|=O(k\xi)
\]
for all live sets $L$ and all capacities $a\in[0,1]^L$.
\end{lemma}
\begin{proof}
We use the subscripts $1$ and $2$ for the quantities of the two grids. Fix $z\in Z_L$ and a pairing for the first grid. We construct a pairing for the second grid and the prices $z'_w=\min\{1,z_w+5\xi\}$, which are in $Z_L$, and bound the loss.

\emph{The walks.} Consider a live vertex $w$. Its scaled and capped price on the second grid is at least its scaled and capped price on the first grid plus $4\xi$, capped at one. First, decrease the price deterministically to the latter value if necessary. Then, follow the original walk, with all prices shifted up by $4\xi$ and capped at one. This preserves the supermartingale property, including for the random choice of the starting price. If the new walk reaches one, we stop it, and complete the original walk separately if we need its outcome.

We record this process on the second grid. We refine each transition, including the random choice of the starting price. Given the past and the fact that the walk continues, first decrease the price to the mean of the two possible shifted next prices. Then, move between these two prices by a martingale with knots at the starting point, the two endpoints, and all grid points in between, until an endpoint is reached. If the two endpoints coincide after capping, choose between their continuations with the original probabilities. Subdivide each deterministic decrease at the grid points. When the walk stops, decrease the price to the next grid point below, unless it is on the grid. Record the first grid point that is reached, and then each visit to a grid point different from the last recorded one. As in the proof of \Cref{lem:concave}, optional stopping shows that the recorded prices form a valid walk on the second grid. Conditioning each refined transition on the endpoint that it reaches gives a conditional law of the new walk given the original walk.

\emph{Comparing the walks.} Suppose that the new walk does not reach one. For each visit of the original walk to a price $x$, the new walk has a recorded visit within $2\xi^2$ of $x+4\xi$: take the last recorded visit at this time, or the first future one if there is none, in which case the price stays in one grid cell until then. During a refined transition, the price stays within one mesh of the first grid from its shifted starting price, and the starting price is chosen within one cell of the first grid. Hence, the running minimum of the new walk at the corresponding visit is at least the running minimum of the original walk plus $4\xi-2\xi^2$, and the same holds for the final minima. The final prices satisfy $t_2\ge t_1$. For the maxima, we have
\begin{equation}\label{eq:max-shift}
 3\xi\le M_2-M_1\le6\xi .
\end{equation}
The lower bound follows from the visit that corresponds to the maximum of the original walk. For the upper bound, all prices up to the end of the initial deterministic decrease are at most the scaled initial price on the second grid, which is at most $z_w+5\xi+\xi^2$, while the first price of the original walk is at least $z_w-\xi^2$. All later prices are at most $M_1+4\xi+\xi^2$, since a refined transition can exceed its shifted starting price by at most one mesh of the first grid.

\emph{The pairing.} For each edge, couple the new walks of its endpoints through the original coupling and the conditional laws above, so each walk has the correct law. Keep all mass on edges to expired vertices. If one of two coupled walks reaches one, unpair both. This walk then earns $\Gamma_2$, so the loss is at most $(\Gamma_1-\Gamma_2)_+\le4\xi^2$ per unit of mass. Otherwise, the coupled outcomes remain compatible. In case (i), the maximum and the final price of the older endpoint do not decrease, and the newer endpoint has a corresponding visit at which its price and its running minimum are at least as large as before. In case (ii), the maximum of the older endpoint and the final minimum of the newer endpoint do not decrease.

\emph{Unpaired outcomes.} A walk that reaches one earns $\Gamma_2\ge\Gamma_1-4\xi^2$. Consider any other unpaired outcome. We extend $W_1$ and $W_2$ by linear interpolation. By concavity and \eqref{eq:max-shift},
\[
 d_2(M_2)\le\frac{W_2(M_2)-W_2(M_1)}{M_2-M_1}\le d_1(M_1)+\frac{8\xi^2}{3\xi}.
\]
Since $Q_i=W_i(M_i)-(M_i-t_i)\,d_i(M_i)$, $t_2\ge t_1$, $M_2-M_1\le6\xi$, and $W_2(M_2)\ge W_1(M_1)-4\xi^2$, we get $Q_2\ge Q_1-O(\xi)$.

\emph{Conclusion.} The total mass of pairs and unpaired outcomes is at most $k$, so the earnings decrease by $O(k\xi)$. Both values of $C$ are $1+O(\xi^2)$, and the prices in \eqref{eq:potential} increase by at most $5\xi$ per vertex. Hence, $J_{W_2}\ge J_{W_1}-O(k\xi)$. Exchanging the roles of the two grids proves the claim.
\end{proof}

\paragraph{The limiting potential.} We also call a function $W:[0,1]\to[0,1]$ a price function if it is nondecreasing, concave, and $1$-Lipschitz with $W(0)=0$. Let $W^\delta$ be its restriction to the grid of mesh $\delta$, where $1/\delta$ is an integer, and define
\begin{equation}\label{eq:limit-potential}
 J^\infty_W(G,L,a)=\lim_{\delta\to0}J_{W^\delta}(G,L,a).
\end{equation}
The linear interpolation of $W^\delta$ differs from $W$ by at most $\delta$. By \Cref{lem:gridchange}, the limit exists, and the convergence is uniform over the capacities for every fixed graph. More generally, if a price function $\widetilde W$ on a grid of mesh at most $\xi^2$ satisfies $|\widetilde W-W|\le\xi^2$ after linear interpolation, then
\begin{equation}\label{eq:approx-J}
 |J_{\widetilde W}(G,L,a)-J^\infty_W(G,L,a)|=O(k\xi).
\end{equation}
By \eqref{eq:potential}, each $J_{W^\delta}$ is $1$-Lipschitz in the capacities with respect to the $\ell_1$ norm, and so is $J^\infty_W$. The set of feasible allocations is compact and does not depend on the grid. We can therefore take the limit in \Cref{lem:deadline}, and obtain
\begin{equation}\label{eq:limit-deadline}
 \min_{x\text{ feasible}}\left\{J^\infty_W(G,L',a-x)-\sum_{v\in A}x_v\right\}\le J^\infty_W(G,L,a)
\end{equation}
for every price function $W$ on $[0,1]$. By \eqref{eq:final-potential}, $J^\infty_W(G,\varnothing,a)\ge W(1)\cdot\opt$ at the end.

\subsection{The Optimal Price Profile}\label{sec:optimal-profile}

We look for a price function $W$ on $[0,1]$ with $W(1)=\rho$ whose limiting potential does not increase at arrivals and decreases by a constant when the first edge appears. We could take a limit of the profiles in \Cref{lem:profile}, but we do not know how fast they converge, or even whether the limit is unique. We therefore characterize the desired functions by inequalities for Brownian motion. These inequalities have a largest solution, and this is the function that we will approximate.

\subsubsection{Reflected Profiles}\label{sec:reflected}

Let $H=0.48$ and $\sigma=1/4000$. We consider target ratios $\Gamma\in[0.598,0.614]$. The bounds of \citet{HTWZ26} and \citet{TZ24} put $\rho$ in its interior, so we can perturb the target in either direction. Let $\lambda=1-\Gamma$ and $A(x)=(x-\lambda)_+$. For a convex function $P$, we write $P'(q)$ for its right derivative, except that we use the left derivative at $q=H$ if $P$ is only defined on $[0,H]$.

\paragraph{Definition.} It is convenient to describe a price function $W$ by the convex function $q\mapsto W(1)-W(1-q)$, and to prescribe it only for $q\le H$. A \emph{reflected profile} is a continuous, convex, and nondecreasing function $P:[0,H]\to\mathbb R$ with $P(0)=0$ and
\begin{equation}\label{eq:cap}
 P(q)+(1-q)P'(q)\le q\qquad\text{for }0\le q\le H .
\end{equation}
In particular, $0\le P'(q)\le q/(1-q)<1$. Condition \eqref{eq:cap} corresponds to the condition $B\ge A$ for profiles in \Cref{sec:profile}. Let
\begin{equation}\label{eq:budget}
 \theta_q(P)=1-\log(1-q)+\frac{P(q)-q}{1-q},\qquad\theta(P)=\theta_H(P),\qquad\beta_\Gamma(P)=\theta(P)+\log\lambda .
\end{equation}
We call $\theta(P)$ the \emph{budget} of $P$. Almost everywhere, the derivative of $\theta_q(P)$ with respect to $q$ is $(P(q)+(1-q)P'(q)-q)/(1-q)^2$. Hence, \eqref{eq:cap} is equivalent to $\theta_q(P)$ being nonincreasing in $q$. Since $\theta_0(P)=1$, this gives $\theta(P)\le1$ and
\begin{equation}\label{eq:P-upper}
 P(q)\le q+(1-q)\log(1-q).
\end{equation}

\paragraph{The score.} Let $p_t$ be a standard Brownian motion that starts at $b\in[0,H]$ and is absorbed at $0$ and $1$. Let $m_t$ and $M_t$ be its running minimum and maximum, and let $M$ be its final maximum. We write $\Pr\nolimits_b$ and $\E_b$ to indicate the starting price. In analogy to \Cref{sec:stopped}, define
\begin{equation}\label{eq:cost}
 g_q(x)=P(q)+(x-q)P'(q)\text{ for }q\le x,\qquad D=\sup_tg_{m_t}(p_t),\qquad Y=\max\{A(M),D\},
\end{equation}
and let $\cost_\Gamma(P,b)=\E_b[Y]$. We call $Y$ the \emph{score} and $\cost_\Gamma(P,b)$ the \emph{cost} of $P$ at $b$. The record payment $g_q(x)$ is nondecreasing in both arguments, and $g_q(x)\le q$ by \eqref{eq:cap}. We often use the \emph{maximum law}: $\Pr\nolimits_b[M\ge x]=b/x$ for $b\le x\le1$.

\paragraph{Feasibility.} We say that $P$ is \emph{feasible} at $\Gamma$ if
\begin{equation}\label{eq:feasible}
 \beta_\Gamma(P)\ge\sigma\qquad\text{and}\qquad\cost_\Gamma(P,b)\le b\,\theta(P)\text{ for all }0\le b\le H .
\end{equation}
Thus, a single number, the budget, bounds the cost at all starting prices. We will show that a reflected profile that is feasible at $\Gamma$ exists only if $\Gamma\le\rho$ (\Cref{lem:limit-arrival}), and that one exists at $\Gamma=\rho$ (\Cref{lem:existence}).

\subsubsection{The Largest Feasible Profile}\label{sec:largest}

\begin{lemma}\label{lem:score-law}
Let $P$ be a reflected profile and $0<b\le H$. For $\max\{P(b),b-\lambda\}<v<\Gamma$,
\begin{equation}\label{eq:score-law}
 \Pr\nolimits_b[Y\le v]=(v-P(b))\min_{0\le q\le b}\frac{1-q/(\lambda+v)}{v-P(q)} .
\end{equation}
For $v<\max\{P(b),b-\lambda\}$, this probability is zero.
\end{lemma}
\begin{proof}
The last claim holds since $Y\ge g_b(b)=P(b)$ and $Y\ge A(M)\ge b-\lambda$. For the first claim, the event $Y\le v$ states that, while the running minimum is $q$, the price stays weakly below the barrier
\[
 u(q)=\min\bigl\{\lambda+v,\ q+(v-P(q))/P'(q)\bigr\},
\]
where the second term is infinite if $P'(q)=0$. By convexity, $u$ is nonincreasing, and $u(q)-q$ is bounded away from zero.

The probability of staying strictly below the barrier is $\exp\bigl(-\int_0^b\frac{\dd q}{u(q)-q}\bigr)$. To see this, partition $[0,b]$. While the minimum decreases from $q_i$ to $q_{i-1}$, bound the barrier by its values at $q_i$ and $q_{i-1}$. For a constant barrier $u$, the probability of success is $(u-q_i)/(u-q_{i-1})$. Multiply these probabilities by the strong Markov property, take logarithms, and refine the partition. Since $u$ is monotone, the Riemann sums converge even if $u$ has jumps. Comparing with the barrier for $v+\epsilon$ and using the continuity of the right-hand side of \eqref{eq:score-law} in $v$, we get the same probability for staying weakly below the barrier.

It remains to compute the integral. The expression $P(q)+(\lambda+v-q)P'(q)-v$ is nondecreasing in $q$, since $q<\lambda+v$. The first term in $u(q)$ is the smaller one if this expression is negative, and the second one is if it is positive. Let $q_0\in[0,b]$ be the point where the sign changes, or the corresponding endpoint if there is none. Integrating the two pieces gives
\[
 \frac{\lambda+v-q_0}{\lambda+v}\cdot\frac{v-P(b)}{v-P(q_0)} .
\]
The same expression determines the sign of the derivative of $(1-q/(\lambda+v))/(v-P(q))$ almost everywhere. Hence, this function attains its minimum over $[0,b]$ at $q_0$.
\end{proof}

\begin{lemma}\label{lem:closure}
Fix $\Gamma\in[0.598,0.614]$.
\begin{enumerate}
\item[(a)] Let $P_1$ and $P_2$ be reflected profiles, and let $\theta\in\mathbb R$. If $\cost_\Gamma(P_i,b)\le b\theta$ for $i\in\{1,2\}$ and all $b\in[0,H]$, then $\max\{P_1,P_2\}$ is a reflected profile with the same property.
\item[(b)] If reflected profiles $P_n$ converge uniformly to $P$, then $P$ is a reflected profile, and $\cost_\Gamma(P_n,b)$ converges to $\cost_\Gamma(P,b)$ for all $b\in[0,H]$.
\item[(c)] If some reflected profile is feasible at $\Gamma$, then there is a largest one, i.e., a feasible reflected profile $P$ such that $P\ge Q$ pointwise for every feasible reflected profile $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $P=\max\{P_1,P_2\}$. It is convex and nondecreasing, and the slope $P'(q)$ is a slope of some $P_i$ with $P_i(q)=P(q)$, so \eqref{eq:cap} holds. Fix $b>0$, and suppose that $P(b)=P_1(b)$. Since $P\ge P_1$ on $[0,b]$, \eqref{eq:score-law} shows that $\Pr\nolimits_b[Y\le v]$ is at least as large for $P$ as for $P_1$, for all $v$. Hence, $\cost_\Gamma(P,b)\le\cost_\Gamma(P_1,b)\le b\theta$.

(b) The limit is continuous, convex, and nondecreasing, and \eqref{eq:cap} is preserved since it is equivalent to $\theta_q$ being nonincreasing in $q$. The convergence of the costs follows from \eqref{eq:score-law} and bounded convergence in $v$. The case $b=0$ is trivial.

(c) If $P_1$ and $P_2$ are feasible, then so is $\max\{P_1,P_2\}$ by (a) with $\theta=\theta(\max\{P_1,P_2\})\ge\max\{\theta(P_1),\theta(P_2)\}$. Consider the pointwise supremum over all feasible reflected profiles. Using a countable dense set of points and finite maxima, we obtain an increasing sequence of feasible reflected profiles that converges to the supremum on a dense set. Since all of them are $1$-Lipschitz, the convergence is uniform, and the limit is feasible by (b).
\end{proof}

\subsubsection{From a Feasible Profile to a Price Function}\label{sec:extension}

Let $P$ be a reflected profile that is feasible at $\Gamma$. We extend it to a price function on $[0,1]$ and prove the analogue of \Cref{lem:stopped}.

\paragraph{The point of extension.} We claim that there is some $h\in[0.40,H]$ with
\begin{equation}\label{eq:extension-point}
 P(h)=h-r\bar d,\qquad\text{where }r=1-h\text{ and }\bar d=1-\frac{r-\lambda}h .
\end{equation}
The right-hand side equals $3h-2+\Gamma/h-\Gamma$. Throughout $[0.40,0.402]$, it is decreasing in $h$ and increasing in $\Gamma$, so it is at least $3(0.402)-2+0.598/0.402-0.598>0.0955$. On the same interval, $P(h)\le0.402+0.598\log(0.598)<0.095$ by \eqref{eq:P-upper}. The last estimate follows by retaining the first two terms of $-\log(0.598)=2\sum_{i\ge0}w^{2i+1}/(2i+1)$ with $w=0.402/1.598$. At $h=H$, the condition $\beta_\Gamma(P)\ge0$ gives a lower bound on $P(H)$ that exceeds the right-hand side by
\[
 (1-H)\left(1+\log\frac{1-H}\lambda-\frac\Gamma H\right)>0 .
\]
This expression is increasing in $\Gamma$ and positive at $\Gamma=0.598$, since $\log(0.52/0.402)\ge 2(0.52-0.402)/(0.52+0.402)$. The claim follows by continuity. Moreover, every such point $h$ satisfies $h>0.402\ge\lambda$.

\paragraph{The extension.} Let $\bar\theta=\theta_h(P)\ge\theta(P)$ and $\bar\beta=\bar\theta+\log\lambda\ge\sigma$. Define
\begin{equation}\label{eq:extension}
 \bar P(q)=\begin{cases}
 P(q)&\text{if }0\le q\le h,\\
 q-(1-q)\bigl[1-\bar\beta-\log((1-q)/\lambda)\bigr]&\text{if }h<q\le\Gamma,\\
 \Gamma-(1-q)(1-\bar\beta)&\text{if }\Gamma<q\le1,
 \end{cases}
 \qquad W(x)=\Gamma-\bar P(1-x).
\end{equation}
The function $\bar P$ is continuous. On $[h,\Gamma]$, $\theta_q(\bar P)$ is constant, so \eqref{eq:cap} holds with equality. In particular, the right derivative of $\bar P$ at $h$ is $(h-P(h))/r=\bar d$, which is at least the left derivative by \eqref{eq:cap}. Hence, $\bar P$ is convex, nondecreasing, and $1$-Lipschitz, and $W$ is a price function with $W(1)=\Gamma$ and initial slope $1-\bar\beta\le1-\sigma$. We write $W'$ for the right derivative of $W$, with $W'(1)=0$, and let
\[
 B(x)=W(x)-x\,W'(x),\qquad F(x,y)=B(x)+y\,W'(x)\text{ for }y\le x .
\]
We have $B\ge A$, with equality on $[0,r)$, and $W(r)=A(r)+r\bar d$. From now on, we define $g_q$ and $D$ in \eqref{eq:cost} using $\bar P$, so $g_q$ is defined for all $q\le1$. If $P$ and $\bar P$ have different slopes at $h$, this does not affect the cost at $b=h$, since \eqref{eq:score-law} only involves the values of $P$. Let $D_t$ be the supremum of $g_{m_{t'}}(p_{t'})$ over all $t'\le t$.

\begin{lemma}\label{lem:limit-stopped}
For every $b\in[0,1]$ and every stopping time $\tau$ up to absorption,
\begin{equation}\label{eq:limit-stopped}
 \E_b\bigl[\max\{F(M_\tau,p_\tau),\,D_\tau,\,\Gamma-B(1-m_\tau)\}\bigr]\le b .
\end{equation}
Moreover, the restriction of $\bar P$ to $[0,H]$ is a reflected profile that is feasible at $\Gamma$, with budget $\bar\theta$.
\end{lemma}
\begin{proof}
Since $\Gamma-B(1-m)\le\Gamma-A(1-m)\le m$, it suffices to construct, for each $b$, a bounded supermartingale that starts at a value of at most $b$ and is at all times at least $F(M_t,p_t)$, $D_t$, and $m_t$. The case $b=0$ is trivial.

\emph{A martingale.} For a right-continuous and nondecreasing function $f$, a walk at price $p_t$ reaches $y>M_t$ with probability $p_t/y$, so
\[
 \E_b[f(M)\mid\mathcal F_t]=f(M_t)+p_t\int_{(M_t,1]}\frac{\dd f(y)}y ,
\]
where $\mathcal F_t$ is the history up to time $t$. This is nondecreasing in $f$, $M_t$, and $p_t$. For $f=B$, we have $\dd B(y)=-y\dd W'(y)$, and the right-hand side equals $F(M_t,p_t)$. Hence, $F(M_t,p_t)$ is a bounded martingale, namely an Az\'ema--Yor martingale~\citep{CEO12}. By concavity, $F(M_t,p_t)\ge W(p_t)$.

\emph{Starting prices $b\ge1/2$.} The function $\Delta(x)=x-W(x)$ is nonnegative and nondecreasing. Hence, $m_t\le W(m_t)+\Delta(b)$ and
\[
 D_t-B(M_t)\le\Gamma-W(1-M_t)-A(M_t)=\Delta(1-M_t)\le\Delta(b).
\]
The martingale $F(M_t,p_t)+\Delta(b)$, which starts at $W(b)+\Delta(b)=b$, is sufficient.

\emph{Starting prices $h\le b\le1/2$.} For $x\ge b$, let $f(x)=\max\{B(x),g_b(x)\}$. As in the proof of \Cref{lem:stopped}, let
\[
 \alpha_b=\bar\beta+\log\frac{1-b}\lambda,\qquad T_b=1-\frac{1-b-\lambda}{\alpha_b},\qquad\Lambda_b=\bar\beta-1+\log\frac b\lambda+\frac\lambda b ,
\]
and $\phi(t)=t-1-\log t$. For $x\ge b$, we have $g_b(x)-(x-\lambda)=\alpha_b(T_b-x)$. The maximum law gives
\begin{equation}\label{eq:high-start}
 \frac1b\,\E_b\bigl[(g_b(M)-A(M))_+\bigr]\le\alpha_b\,\phi(\max\{1,T_b/b\})\le\Lambda_b .
\end{equation}
The first inequality follows by integrating $\alpha_b(T_b-x)_+$ against $\dd x/x^2$ over $[b,1]$, where the atom at $M=1$ does not contribute. For the second one, $\Lambda_b$ is increasing in $b$, while $\alpha_b$ and $T_b/b$ are decreasing, since
\[
 \alpha_b^2\bigl(T_b-b\,T_b'\bigr)=\alpha_b^2-\Gamma\alpha_b+b\left(1-\frac\lambda{1-b}\right)>0 ,
\]
where $T_b'$ is the derivative with respect to $b$, and the last term is at least $(1-2\lambda)/2$, which exceeds $\Gamma^2/4$. At $b=h$, we have $T_h=r$, $\Lambda_h=\phi(r/h)$, and $\alpha_h=(r-\lambda)/h<1$, so the second inequality holds there, and hence for all $b\in[h,1/2]$.

For $h\le b\le1/2$, the definition of $\bar P$ gives $1-W(b)/b=\Lambda_b$ and, by the maximum law, $W(b)-\E_b[A(M)]=b(1-\bar\theta)$. Since $D\le g_b(M)$ and $B\ge A$, \eqref{eq:high-start} yields
\begin{equation}\label{eq:high-budget}
 \E_b[f(M)]\le W(b)+b\Lambda_b=b,\qquad\E_b[Y]\le\E_b[A(M)]+b\Lambda_b=b\bar\theta .
\end{equation}
Consider the martingale $\E_b[f(M)\mid\mathcal F_t]+b-\E_b[f(M)]$, which starts at $b$. It is at least $F(M_t,p_t)$ since $f\ge B$, and at least $f(M_t)\ge g_b(M_t)\ge D_t$. While $M_t=b$, it is an affine function of $p_t$ that equals $b$ at $p_t=b$ and has slope $(\E_b[f(M)]-f(b))/b\le1$, so it is at least $p_t$. By monotonicity, at every later time it is at least its value for the maximum $b$ and the price $\min\{b,p_t\}\ge m_t$. Hence, it is sufficient.

\emph{Feasibility of $\bar P$.} For $b\le h$, the cost is the same for $P$ and $\bar P$, and is at most $b\,\theta(P)\le b\bar\theta$. For $h\le b\le H$, use the second part of \eqref{eq:high-budget}. The budget of $\bar P$ is $\theta_H(\bar P)=\bar\theta$, and $\bar\beta\ge\sigma$.

\emph{Starting prices $0<b\le h$, after reaching $r$.} If $M_t\ge r$, then $F(M_t,p_t)\ge F(r,m_t)\ge m_t$, since $F(r,h)\ge A(r)+h\bar d=h$ and $F(r,\cdot)$ has slope at most one. Moreover, $D_t\le g_h(M_t)\le A(M_t)\le F(M_t,p_t)$, since $g_h(r)=P(h)+(r-h)\bar d=A(r)$ and $g_h$ has slope at most one. Hence, $F(M_t,p_t)$ is sufficient from the first visit to $r$ on. Before this visit, $D_t\le A(r)$.

\emph{Starting prices $0<b\le h$, the value without early stopping.} For $P(b)\le z\le A(r)$, let $V(b,z)$ be the expected payment if the process runs until it reaches $0$ or $r$, and receives $\max\{z,A(M),D\}$ at $0$ and $W(r)$ at $r$. We have
\begin{equation}\label{eq:V-ends}
 V(b,P(b))=\cost_\Gamma(P,b)+b(1-\bar\theta)\le b,\qquad V(b,A(r))=A(r)+b\bar d\ge b .
\end{equation}
For the first claim, once the process reaches $r$, its score is $A(M)$, whose conditional expectation is $A(r)-r\log r$ by the maximum law. We replace it by $W(r)=A(r)+r\bar d$, and this happens with probability $b/r$. The claim follows since $\bar d+\log r=1-\bar\theta$. The second claim holds with equality at $b=h$, and hence for $b\le h$, since $\bar d<1$.

For fixed $z$, the function $V(\cdot,z)$ is convex on $\{b\le h:P(b)\le z\}$. Indeed, let $\Psi_b(v)$ be the right-hand side of \eqref{eq:score-law}. Then,
\[
 V(b,z)=A(r)+b\bar d-\int_z^{A(r)}\Psi_b(v)\dd v .
\]
Here, $P(b)>b-\lambda$ since $\lambda+P(b)-b$ is decreasing in $b$ and equals $(r-h)A(r)/h>0$ at $b=h$. For fixed $v$, $\Psi_b(v)$ is concave in $b$ where $P(b)<v$. As long as the minimum in \eqref{eq:score-law} is attained at $q=b$, it equals $1-b/(\lambda+v)$. Afterwards, it is a fixed nonnegative multiple of the concave function $v-P(b)$. At the transition, the right derivative is at most $-1/(\lambda+v)$, by the sign of the expression in the proof of \Cref{lem:score-law}.

By \eqref{eq:V-ends} and continuity, there is some $z_b\in[P(b),A(r)]$ with $V(b,z_b)=b$. We claim that
\begin{equation}\label{eq:V-minimum}
 V(m,z_b)\ge m\qquad\text{for all }0\le m\le b .
\end{equation}
If $z_b=A(r)$, this follows from \eqref{eq:V-ends}. Otherwise, $b<h$. Let $z_b<z\le A(r)$. If $z\le P(h)$, choose $b'>b$ with $P(b')=z$, and otherwise let $b'=h$. In both cases, $V(b',z)\le b'$ by \eqref{eq:V-ends}. Since $V(b,z)\ge b$, convexity implies $V(m,z)\ge m$. Letting $z$ decrease to $z_b$ proves \eqref{eq:V-minimum}.

\emph{Starting prices $0<b\le h$, conclusion.} Until the process reaches $0$ or $r$, use the conditional expectation of the payment that defines $V(b,z_b)$, which starts at $b$. It is at least $F(M_t,p_t)$, by comparing the payments at $0$ and $r$. It is at least $D_t$, since earlier records are still available at $0$ and $D_t\le A(r)\le W(r)$. When the process is at its minimum $m$, the strong Markov property and \eqref{eq:V-minimum} show that it is at least $V(m,z_b)\ge m$, since earlier maxima and records only help. If the process is above its minimum $m$, continue until it returns to $m$ or reaches $r$, where $W(r)\ge h\ge m$. At $r$, switch to $F(M_t,p_t)$, which has the same value $W(r)$. This completes the construction.
\end{proof}

\begin{lemma}\label{lem:limit-arrival}
Let $W$ be the price function in \eqref{eq:extension} for a reflected profile that is feasible at $\Gamma$. Then, $J^\infty_W$ does not increase at arrivals, and the arrival that reveals the first edge decreases it by at least $\sigma/10$. In particular, $\Gamma\le\rho$.
\end{lemma}
\begin{proof}
\emph{Walks on a grid.} Consider the restriction $W^\delta$ of $W$ to a sufficiently fine grid of mesh $\delta$. Let $F_\delta$ and $B_\delta$ be the functions in \eqref{eq:BF} for $W^\delta$, and let $c=1-\bar\beta\le1-\sigma$ be the initial slope of $W$. We claim that the payoff \eqref{eq:payoff} of a symmetric grid walk that starts at $b$ satisfies $\E[R_\tau]\le b+\delta$ for every stopping time $\tau$. Embed the grid walk, shifted up by $\delta$, into a Brownian motion that starts at $\min\{1,b+\delta\}$, until the grid walk stops or the Brownian motion reaches $1$. In the latter case, the Brownian motion receives $\Gamma$, which is at least every payoff on the grid. If the grid walk reaches $0$, the Brownian motion is at $\delta$, and we stop.

Consider a time when the grid walk has the price $p$, the minimum $m$, and the maximum $M\le1-\delta$. The Brownian motion is at $p+\delta$, its maximum is at least $M+\delta$, and its minimum is at least $m$, since between two visits it falls by at most $\delta$ below its last visit. By concavity, $F(M,p)\le F_\delta(M,p)\le F(M+\delta,p)$. We compare the three terms in $R$ with those in \eqref{eq:limit-stopped}. First, $F_\delta(M,p)\le F(M+\delta,p)$ is at most the first term. Second, each record payment on the grid is at most $\Gamma-F(1-m,1-x)\le g_m(x)$, and hence at most a record payment of the Brownian motion. Third, $\Gamma-B_\delta(1-m)\le\Gamma-B(1-m)$, which is nondecreasing in $m$. The claim now follows from \Cref{lem:limit-stopped}. It remains valid if the stopping rule uses independent randomness.

\emph{Arrivals.} As in the proof of \Cref{lem:expected-payoff}, the claim implies that for sufficiently small $\delta$,
\begin{equation}\label{eq:limit-payoff}
 \E[Q_w]\le c\,s\,z_w,\qquad\E[R_w]\le\min\{s\,z_w+\delta,\Gamma\}.
\end{equation}
As in the proof of \Cref{lem:arrival}, an arrival increases $J_{W^\delta}$ by at most $\delta$. Letting $\delta\to0$ shows that $J^\infty_W$ does not increase.

\emph{The first edge.} Let $v$ be the arriving vertex that reveals the first edge, and let $u$ be one of its neighbors. Before this arrival, there are no edges and all live vertices have capacity one, so the limiting potential is zero by the first bound in \eqref{eq:limit-payoff}. Consider $z\in Z_L$ after the arrival. If we remove $v$ from a pairing, all remaining outcomes are unpaired. By \eqref{eq:limit-payoff},
\[
 \sum_{w\in L}z_w-\frac1C\,\Phi_{G,L}(z)\ge\left(1-\frac{cs}C\right)\sum_{w\in L\setminus\{v\}}z_w+\max\left\{0,z_v-\frac\Gamma C\right\}-\delta .
\]
We have $cs/C\le c\le1-\sigma$. If $z_u\ge0.1$, the first term is at least $\sigma/10$. Otherwise, $z_v>0.9$, and the second term is at least $0.9-0.614$. Hence, $J_{W^\delta}\le-\sigma/10+\delta$, and the claim follows by letting $\delta\to0$.

\emph{The ratio.} Consider the algorithm that attains the minimum in \eqref{eq:limit-deadline} at each deadline. Since $J^\infty_W$ does not increase at arrivals, this algorithm maintains $\alg\ge J^\infty_W(G,L,a)$, so it is $W(1)$-competitive. Here, we do not need an efficient implementation. Since $W(1)=\Gamma$, we get $\Gamma\le\rho$.
\end{proof}

\subsubsection{A Feasible Profile at the Optimum}\label{sec:existence}

We now show that a reflected profile that is feasible at $\rho$ exists, by taking a limit of the profiles in \Cref{lem:profile}. We first bound their initial slopes.

\begin{lemma}\label{lem:slope}
For every multiple $K\ge10^7$ of $50$, the profile of \Cref{lem:profile} satisfies $c=d(0)\le0.999$.
\end{lemma}
\begin{proof}
Let $b=0.36$, $x=1-b=0.64$, and $y=0.38$, which are grid points. By \eqref{eq:B-increment},
\[
 W(x)=cx-\sum_{0<u\le x}\left(\frac xu-1\right)\bigl(B(u)-B(u-\delta)\bigr).
\]
The factor $x/u-1$ decreases to zero at $u=x$. Summation by parts and $B\ge A$ show that replacing $B$ by $A$ can only increase the right-hand side. The resulting sum differs from the corresponding integral over $[\lambda,x]$ by at most $x\delta/\lambda$, as in \eqref{eq:log-sum}. Using $c\le1$, we get
\[
 \Gamma-W(x)\ge1-2x+x\log\frac x\lambda-\frac{x\delta}\lambda>0.01,
\]
where the last step uses $\log t\ge2(t-1)/(t+1)$ for $t\ge1$ and $x/\lambda\ge640/401$.

Consider the low walk that starts at $b$ and only ends at $0$ or $r$. With the payment $A(M)$ at $0$ and $W(r)$ at $r$, its expected payment is $F(b,b)=W(b)=cb$. With probability $1-b/y=1/19$, the walk reaches $0$ before $y$. In this case, $M<y<\lambda$, so $A(M)=0$, and the record pair $(b,b)$ offers the payment $\Gamma-F(1-b,1-b)=\Gamma-W(x)>0.01$ instead. Hence, \eqref{eq:profile-budget} implies $cb+0.01/19\le(1+50\delta)b$, which gives $c\le0.999$.
\end{proof}

\begin{lemma}\label{lem:existence}
There is a reflected profile $P$ that is feasible at $\rho$ and satisfies $\beta_\rho(P)\ge4\sigma$.
\end{lemma}
\begin{proof}
Let $W_\delta$ be the profiles of \Cref{lem:profile} for a sequence of grids with $\delta\to0$, extended by linear interpolation. By compactness, we can pass to a subsequence along which the functions $W_\delta$ converge uniformly to a function $W$, the cutoffs converge to some $h$, and the initial slopes converge to some $c$. We have $W(1)=\rho$, and $c\le0.999$ by \Cref{lem:slope}. Let $\Gamma=\rho$, $\lambda=1-\rho$, $r=1-h$, and $P(q)=\rho-W(1-q)$ for $q\in[0,H]$. We use the notation of \Cref{sec:extension} for $W$.

\emph{Shape.} Since the profiles satisfy $B_\delta=A_\delta$ below their cutoffs, we have
\begin{equation}\label{eq:limit-shape}
 W(x)=\begin{cases}cx&\text{if }x\le\lambda,\\x-\lambda+x(c-\log(x/\lambda))&\text{if }\lambda\le x\le r.\end{cases}
\end{equation}
Condition \eqref{eq:cap} follows from $B_\delta\ge A_\delta$ by passing to the limit at points of differentiability and then taking one-sided limits. The bound $|e|\le10\delta$ in \Cref{lem:profile} gives $h(1-c+\log(r/\lambda))=r-\lambda$. By \eqref{eq:limit-shape}, this is equivalent to \eqref{eq:extension-point}, and $W$ agrees with the extension \eqref{eq:extension} of $P$ for this $h$. In particular, $\theta(P)=1-c-\log\lambda$, and hence $\beta_\rho(P)=1-c\ge0.001=4\sigma$.

\emph{The limit of the stopped payoffs.} We claim that
\begin{equation}\label{eq:limit-terminal}
 \E_b[\max\{B(M),D\}]\le b\qquad\text{for all }0\le b\le H .
\end{equation}
This does not follow directly from uniform convergence, since $B$ and $D$ depend on the slopes of $W$. We again shift the prices up. The case $b=0$ is trivial. Let $0<b\le H$ and $0<\epsilon<(1-b)/2$. For sufficiently small $\delta$, let $b_\delta\in[b+\epsilon,b+2\epsilon]$ be a grid point. Let $q_t$ be a Brownian motion that starts at $b$ and is not absorbed. The \emph{original process} is $q_t$ until it is absorbed at $0$ or $1$, and the \emph{translated process} is $q_t+b_\delta-b$, which continues after this time. Embed a symmetric grid walk into the translated process. Stop the grid walk when it reaches $0$ or $1$, or at its first visit to a grid point at or after the time when the original process is absorbed.

If the grid walk reaches $1$, its payoff is $W_\delta(1)$, which converges to $\rho$, the largest possible value of $\max\{B(M),D\}$. Otherwise, the original process is absorbed at $0$. At this time, the translated process is at $b_\delta-b\ge\epsilon$, so for $\delta<\epsilon$, it stays positive until the grid walk stops. Moreover, its maximum on the grid is at least $M+\epsilon-\delta$, and at each time $t$, the last visited grid point is at least $p_t+\epsilon-\delta$, while the minimum on the grid is at least $m_t+\epsilon-\delta$. By concavity, the slopes of $W_\delta$ at points that are at least $\epsilon/2$ to the right of $x$ have a limit superior of at most $W'(x)$, as we can compare them with the slope of the secant between $x$ and $x+\epsilon/2$. Hence, the values of $B_\delta$ at the maximum on the grid have a limit inferior of at least $B(M)$. By the symmetric argument for the convex functions $W_\delta(1)-W_\delta(1-q)$, the record payments on the grid at the visits that correspond to time $t$ have a limit inferior of at least $g_{m_t}(p_t)$. This holds for every $t$, and hence for the supremum $D$. By Fatou's lemma and \Cref{lem:stopped}, $\E_b[\max\{B(M),D\}]\le b+2\epsilon$. Letting $\epsilon\to0$ proves \eqref{eq:limit-terminal}.

\emph{Feasibility.} For $h<b\le H$, the bound $\E_b[Y]\le b\,\theta(P)$ is the second part of \eqref{eq:high-budget}, whose proof only uses \eqref{eq:extension-point} and \eqref{eq:extension}. Let $0<b\le h$. If $M<r$, then $B(M)=A(M)$. If $M\ge r$, then $D\le g_h(M)\le A(M)$. In both cases, $\max\{B(M),D\}=Y+B(M)-A(M)$. By the maximum law and $\E_b[B(M)]=W(b)$, we have $\E_b[B(M)-A(M)]=b(1-\theta(P))$. Hence, \eqref{eq:limit-terminal} gives $\cost_\rho(P,b)\le b\,\theta(P)$.
\end{proof}

\paragraph{The optimal profile.} By \Cref{lem:existence,lem:closure}, there is a largest reflected profile $P_\star$ that is feasible at $\rho$. Let $\theta_\star=\theta(P_\star)$ and $\beta_\star=\beta_\rho(P_\star)$. Since the budget is nondecreasing in $P(H)$, \Cref{lem:existence} gives $\beta_\star\ge4\sigma$. Let $\bar P_\star$ and $W_\star$ be the functions in \eqref{eq:extension} for $P_\star$. By \Cref{lem:limit-stopped}, the restriction of $\bar P_\star$ to $[0,H]$ is feasible, and its budget is at least $\theta_\star$. By the maximality of $P_\star$, the two budgets are equal. Since $\theta_q(P_\star)$ is nonincreasing in $q$ and has the same value at $h$ and $H$, it is constant on $[h,H]$. Hence, $\bar P_\star=P_\star$ on $[0,H]$. Thus, we can compute $W_\star$ from $P_\star$ without knowing $h$, by applying the last two cases of \eqref{eq:extension} to $q>H$ with $\bar\beta=\beta_\star$.

\subsection{Approximating the Optimal Price Profile}\label{sec:sampling}

To run an online algorithm, we need rational approximations of $W_\star$. In this subsection, we prove the following lemma.

\begin{lemma}\label{lem:sampler}
Given $\varepsilon=2^{-j}$ for an integer $j\ge1$, we can compute, in time polynomial in $1/\varepsilon$, a rational price function on a uniform grid of mesh at most $\varepsilon$ whose linear interpolation differs from $W_\star$ by at most $\varepsilon$ everywhere.
\end{lemma}

This running time suffices for \Cref{thm:main}, since our algorithm only uses values of $\varepsilon$ that are inverse polynomial in the number of vertices. In \Cref{sec:evaluate}, we show that $W_\star$ can in fact be evaluated at any given point to within $\varepsilon$ in time polylogarithmic in $1/\varepsilon$, using a more involved argument.

We discretize \eqref{eq:feasible} into a linear program for a target ratio slightly below $\rho$. The program has many solutions, and we need to show that we can recover $P_\star$ from it. Two lemmas make this possible. First, any two nearly feasible reflected profiles have nearly the same budget, which allows us to bound the unknown budget $\theta_\star$. Second, a reflected profile whose cost is at most slightly above the budget $\theta_\star$ cannot exceed $P_\star$ by much. Hence, maximizing each value of $P$ separately over the program yields an approximation of $P_\star$.

\subsubsection{Stability of the Budget}\label{sec:stability}

We first collect three bounds on the cost of an arbitrary reflected profile $P$. We use them again in \Cref{sec:compute}.

\emph{The zero profile.} Every score is at least $A(M)$, and the zero function is a reflected profile whose score is exactly $A(M)$. By the maximum law,
\begin{equation}\label{eq:zero-cost}
 \cost_\Gamma(0,b)=\E_b[A(M)]\le-b\log\lambda\qquad\text{for all }0\le b\le H.
\end{equation}
This holds with equality for $b\le\lambda$. For $b>\lambda$, the expectation is $b-\lambda-b\log b$, and the bound follows from $\log(b/\lambda)\ge1-\lambda/b$.

\emph{Small starting prices.} Let $b_0=2^{-20}$, so that $2b_0(1-\log b_0)<\sigma$. By convexity, $P(q)\le q\,P'(q)$, so $g_q(x)\le x\,P'(q)\le2bx$ for $q\le b\le b_0$, and hence $D\le2bM$. The maximum law gives $\E_b[M]=b(1-\log b)$. Together with \eqref{eq:zero-cost}, we get
\begin{equation}\label{eq:small-b}
 \cost_\Gamma(P,b)<b\,(\sigma-\log\lambda)\qquad\text{for all }0<b\le b_0 .
\end{equation}

\emph{Changing the target ratio.} For $0.598\le\Gamma\le\Gamma'\le0.614$, we have
\begin{equation}\label{eq:shift}
 b\,(\Gamma'-\Gamma)\le\cost_{\Gamma'}(P,b)-\cost_\Gamma(P,b)\le3b\,(\Gamma'-\Gamma)\qquad\text{for all }0\le b\le H.
\end{equation}
Indeed, only $A(M)$ depends on the target ratio, and it increases by at most $\Gamma'-\Gamma$. It increases only if $M>1-\Gamma'$, which has probability at most $b/(1-\Gamma')\le3b$. For the lower bound, the process reaches $1$ with probability $b$, and then the score increases by exactly $\Gamma'-\Gamma$, since all record payments are at most $H$.

\begin{lemma}\label{lem:stability}
Let $0.598\le\Gamma\le\rho$ and $\epsilon\ge0$, and let $P_1$ and $P_2$ be reflected profiles with $\beta_\Gamma(P_i)\ge2\sigma$ and
\[
 \cost_\Gamma(P_i,b)\le b\,(\theta(P_i)+\epsilon)\qquad\text{for all }0\le b\le H\text{ and }i\in\{1,2\}.
\]
Then,
\begin{equation}\label{eq:cube}
 |\theta(P_1)-\theta(P_2)|^3=O(\epsilon+\rho-\Gamma).
\end{equation}
\end{lemma}
\begin{proof}
Let $u=|\theta(P_1)-\theta(P_2)|\le1$, and assume that $u>0$. Let $P_0=(P_1+P_2)/2$, which is a reflected profile with $\theta(P_0)=(\theta(P_1)+\theta(P_2))/2$. We show that averaging creates slack: there is an absolute constant $\kappa>0$ with
\begin{equation}\label{eq:slack}
 \cost_\Gamma(P_0,b)\le b\,(\theta(P_0)+\epsilon-\kappa u^3)\qquad\text{for all }0\le b\le H .
\end{equation}
Let $Y_0$, $Y_1$, and $Y_2$ be the scores of the three profiles on the same path. Each record payment is linear in the profile, so $Y_0\le(Y_1+Y_2)/2$.

\emph{Small starting prices.} Let $0<b\le b_0$. Since $\theta(P_0)=\beta_\Gamma(P_0)-\log\lambda\ge2\sigma-\log\lambda$, \eqref{eq:small-b} leaves a slack of at least $\sigma b$, which proves \eqref{eq:slack} for these $b$ if $\kappa\le\sigma$.

\emph{Large starting prices.} Let $b_0\le b\le H$. If $b(\theta(P_i)+\epsilon)-\E_b[Y_i]\ge bu/4$ for some $i\in\{1,2\}$, then averaging proves \eqref{eq:slack} for $\kappa\le1/8$. Otherwise, $|\E_b[Y_1]-\E_b[Y_2]|\ge bu/2$. Let $q=bu/4$, and stop the process when it first reaches $q$ or $1$. If it reaches $1$, let $Z_1=Z_2=\Gamma$. If it reaches $q$, let $Z_i$ be the maximum of $q$, the current value of $A(M_t)$, and all record payments so far for $P_i$. All later record payments are at most $q$. If $v$ is the value of $A$ at the maximum of the process after reaching $q$, then $Y_i$ is at most $\max\{Z_i,v\}$ and at least $\max\{Z_i,v\}-q$. Consequently,
\[
 \E_b[|Z_1-Z_2|]\ge\E_b[|Y_1-Y_2|]-q\ge\frac{bu}4 .
\]
Condition on the path until it reaches $q$. By the maximum law, $v$ has the density $q/(\lambda+v)^2\ge q$ on $(q,\Gamma)$, and the remaining probability is on $v\le q$ and $v=\Gamma$. For $v\in(q,\Gamma)$, we have $Y_i=\max\{Z_i,v\}$ for $i\in\{1,2\}$ and $Y_0\le\max\{(Z_1+Z_2)/2,v\}$. For $v$ between $Z_1$ and $Z_2$, the difference between $(\max\{Z_1,v\}+\max\{Z_2,v\})/2$ and $\max\{(Z_1+Z_2)/2,v\}$ is a triangle of area $(Z_1-Z_2)^2/8$. For all other $v$, we still have $Y_0\le(Y_1+Y_2)/2$. By Jensen's inequality,
\[
 \E_b\left[\frac{Y_1+Y_2}2-Y_0\right]\ge\frac q8\,\E_b\bigl[(Z_1-Z_2)^2\bigr]\ge\frac q8\left(\frac{bu}4\right)^2=\frac{b^3u^3}{512}\ge\frac{b_0^2}{512}\,bu^3 .
\]
This proves \eqref{eq:slack} for every sufficiently small $\kappa$.

\emph{Conclusion.} If $\kappa u^3\le\epsilon$, then \eqref{eq:cube} holds. Otherwise, let $\zeta=\kappa u^3-\epsilon>0$. We use the slack to increase the target ratio to $\Gamma+\zeta/4$. By \eqref{eq:shift}, the cost at $b$ increases by at most $3b\zeta/4$. The budget does not change, and $\beta_\Gamma$ decreases by at most $3\zeta/4$. If $\kappa$ is sufficiently small, then $\Gamma+\zeta/4\le0.614$, since $\rho\le0.6132$ by \citet{TZ24}, and $P_0$ is feasible at $\Gamma+\zeta/4$. By \Cref{lem:limit-arrival}, $\Gamma+\zeta/4\le\rho$, and hence $\kappa u^3\le\epsilon+4(\rho-\Gamma)$.
\end{proof}

\begin{lemma}\label{lem:domination}
Let $e\ge0$. If a reflected profile $P$ satisfies $\cost_\rho(P,b)\le b\,(\theta_\star+e)$ for all $0\le b\le H$, then $P\le P_\star+e/\beta_\star$ pointwise.
\end{lemma}
\begin{proof}
By \eqref{eq:zero-cost}, the cost of the zero profile at $b$ is at most $-b\log(1-\rho)=b(\theta_\star-\beta_\star)$. Let $\mu=e/(\beta_\star+e)$ and $Q=(1-\mu)P$. By the convexity of the score, the cost of $Q$ at $b$ is at most $b\bigl((1-\mu)(\theta_\star+e)+\mu(\theta_\star-\beta_\star)\bigr)=b\theta_\star$. By \Cref{lem:closure}, $\max\{Q,P_\star\}$ is a reflected profile whose cost at $b$ is at most $b\theta_\star$. Its budget is at least $\theta_\star$, so it is feasible at $\rho$. The maximality of $P_\star$ gives $Q\le P_\star$. Since $P\le1$, we get $P=Q+\mu P\le P_\star+\mu\le P_\star+e/\beta_\star$.
\end{proof}

\subsubsection{The Linear Program}\label{sec:sampling-lp}

Let $1/\delta$ be a multiple of $50$ that is at least a sufficiently large constant, such that in particular $10\delta\le\sigma$. We describe a linear program for the grid of mesh $\delta$. We first compute the following numbers.
\begin{itemize}
\item A rational number $\Gamma\in[0.599,\rho]$ with $\rho-\Gamma\le\delta$. By \Cref{lem:sandwich}, we can use the lower bound in \eqref{eq:sandwich} for a sufficiently large $K=O(1/\delta)$, or the lower bound $0.599$ of \citet{HTWZ26} if this is larger.
\item Rational approximations of $\log(1-H)$ and $\log\lambda$ with errors of at most $\delta$ each, where $\lambda=1-\Gamma$. Since both arguments are bounded away from zero, $O(\log(1/\delta))$ terms of the power series suffice.
\end{itemize}
Let $\widehat\theta(P)$ and $\widehat\beta(P)$ be the resulting approximations of $\theta(P)$ and $\beta_\Gamma(P)$, which are affine functions of $P(H)$ with errors of at most $\delta$ and $2\delta$, respectively.

\paragraph{The program.} The variables are the values of $P$ at the grid points in $[0,H]$, and we extend $P$ by linear interpolation. We require that $P$ is a reflected profile. It suffices to impose \eqref{eq:cap} at the grid points, since its left-hand side is constant on each open linear piece. We also require that $\widehat\beta(P)\ge3\sigma$ and that
\begin{equation}\label{eq:sampling-budget}
 \cost^\delta_\Gamma(P,b)\le b\,\widehat\theta(P)+10\delta\qquad\text{for all grid points }0\le b\le H,
\end{equation}
where $\cost^\delta_\Gamma$ is defined like $\cost_\Gamma$, but for a symmetric walk on the grid in place of Brownian motion.

This is a linear program of size polynomial in $1/\delta$, by the argument of \Cref{lem:compact}. It suffices to record $g_m(x)$ when the walk reaches a new maximum $x$, where $m$ is its current minimum, since an earlier visit to a price at least as high has at least as large a minimum. We keep track of the minimum, the maximum, which of the two was attained last, and one marked record, which can be replaced at each new maximum. At absorption, the walk receives the larger of $A(M)$ and the marked record. For each state, we use a variable for an upper bound on the expected score, and one constraint for each choice. There are $O(\delta^{-4})$ states.

\paragraph{The program contains an approximation of $P_\star$.} Consider the \emph{delayed} profile with the values $P(i\delta)=P_\star((i\delta-2\delta)_+)$. We claim that it is feasible for the program. It is convex and nondecreasing. Let $l$ be a grid point and $q=(l-\delta)_+$. The slope of $P$ that we use at $l$ is at most $P_\star'(q)$, also for $l=H$, where we use the left derivative. Since $P(l)\le P_\star(q)$, the record payment $g_l(x)$ for $P$ is at most the record payment $g_q(x)$ for $P_\star$, for all $x\ge l$. For $x=1$, this gives \eqref{eq:cap}. Embed the grid walk into Brownian motion. When the minimum on the grid is $l$, the minimum of the Brownian motion is at least $q$. Hence, every record payment for $P$ on the grid is at most a record payment for $P_\star$ of the Brownian motion. Since $\Gamma\le\rho$, the value of $A(M)$ on the grid is also at most the corresponding value for $\rho$. This gives $\cost^\delta_\Gamma(P,b)\le b\theta_\star$. Moreover,
\begin{equation}\label{eq:delayed-budget}
 |\widehat\theta(P)-\theta_\star|\le\frac{2\delta}{1-H}+\delta<5\delta ,
\end{equation}
which implies \eqref{eq:sampling-budget} and $\widehat\beta(P)\ge3\sigma$ for sufficiently small $\delta$. The delayed profile may have irrational values, but it shows that the program has a rational solution.

\paragraph{Every solution is nearly feasible.} Let $P$ be a solution of the program. We claim that
\begin{equation}\label{eq:solution-cost}
 \cost_\Gamma(P,b)\le b\,\bigl(\theta(P)+\epsilon_\delta\bigr)\quad\text{for all }0\le b\le H,\qquad\text{where }\epsilon_\delta=\frac{13\delta}{b_0}
\end{equation}
and $b_0=2^{-20}$ as above. For $b\le b_0$, this follows from \eqref{eq:small-b}, since $\beta_\Gamma(P)\ge\widehat\beta(P)-2\delta\ge2\sigma$. Let $b>b_0$. If $b$ is a grid point, embed the grid walk into Brownian motion. At all times, the minimum of the Brownian motion is at most the minimum on the grid, and its price is at most the last visited grid point plus $\delta$. Since the record payments and $A$ are nondecreasing and $1$-Lipschitz in the price, $\cost_\Gamma(P,b)\le\cost^\delta_\Gamma(P,b)+\delta$. If $b$ is not a grid point, round it up to the next one. This does not decrease the cost: translate the path until one of the two processes is absorbed. If the lower process reaches $0$ first, its score is at most that of the higher one. If the higher process reaches $1$ first, its score is $\Gamma$, which is the largest possible value. Altogether, \eqref{eq:sampling-budget} gives $\cost_\Gamma(P,b)\le b\,\theta(P)+13\delta$, which implies \eqref{eq:solution-cost}.

\subsubsection{Proof of \texorpdfstring{\Cref{lem:sampler}}{the approximation lemma}}\label{sec:sampler-proof}

\paragraph{Bounding the error.} Compute the minimum and the maximum of $\widehat\theta(P)$ over the solutions of the program, and let $w_\delta$ be their difference. By \eqref{eq:solution-cost} and \Cref{lem:stability}, $w_\delta=O(\delta^{1/3})$. By \eqref{eq:delayed-budget}, some solution satisfies $|\widehat\theta-\theta_\star|\le5\delta$. Hence, every solution $P$ satisfies $|\theta(P)-\theta_\star|\le w_\delta+6\delta$. Increasing the target ratio from $\Gamma$ to $\rho$ increases the cost at $b$ by at most $3b\delta$ by \eqref{eq:shift}. Therefore,
\[
 \cost_\rho(P,b)\le b\,(\theta_\star+e_\delta)\quad\text{for all }0\le b\le H,\qquad\text{where }e_\delta=w_\delta+9\delta+\epsilon_\delta .
\]
By \Cref{lem:domination}, every solution satisfies $P\le P_\star+e_\delta/(4\sigma)$.

\paragraph{The approximation.} For each grid point in $[0,H]$, maximize the value of $P$ at this point over the program, and let $\widetilde P$ be the linear interpolation of the resulting values. We do not need the maxima to be attained by a common solution. The delayed profile shows that each value is at least $P_\star-2\delta$ at this point. Together with the upper bound and the Lipschitz continuity of $P_\star$, we get
\[
 |\widetilde P(q)-P_\star(q)|\le3\delta+\frac{e_\delta}{4\sigma}\qquad\text{for all }0\le q\le H .
\]
For $q>H$, we use \eqref{eq:extension}, with $\Gamma$ in place of $\rho$ and with $\widehat\theta+\log(1-\Gamma)$ in place of $\beta_\star$, where $\widehat\theta$ is the value of $\widehat\theta(P)$ for an arbitrary solution. In terms of $x=1-q$, we obtain
\[
 \widetilde W(x)=\begin{cases}
 x\,(1-\widehat\theta-\log(1-\Gamma))&\text{if }q>\Gamma,\\
 \Gamma-q+x\,(1-\widehat\theta-\log x)&\text{if }H<q\le\Gamma,\\
 \Gamma-\widetilde P(q)&\text{if }q\le H.
 \end{cases}
\]
The first two cases agree at $q=\Gamma$, and each of them is $1$-Lipschitz in $\Gamma$ and in $\widehat\theta$. Hence,
\[
 |\widetilde W(x)-W_\star(x)|\le E_\delta:=4\delta+\frac{e_\delta}\sigma\qquad\text{for all }0\le x\le1 ,
\]
and $E_\delta=O(\delta^{1/3})$.

\paragraph{The algorithm.} Start with a constant $\delta$, and halve it until $E_\delta\le\varepsilon/8$. We can compute $E_\delta$ exactly, since $w_\delta$ is the difference of two optimal values of rational linear programs. In particular, we do not need to know the constant in \Cref{lem:stability}. The final value satisfies $1/\delta=O(\varepsilon^{-3})$. Then, compute $\widetilde P$, and evaluate $\widetilde W$ on the grid of mesh $\varepsilon/4$ with an additional error of at most $\varepsilon/8$, using the power series of the logarithm. By linear programming, find a rational price function on this grid whose values differ from these numbers by at most $\varepsilon/4$. One exists, since the restriction of $W_\star$ has this property. It differs from $W_\star$ by at most $\varepsilon/2$ at the grid points, and hence by at most $\varepsilon$ after linear interpolation, since both functions are $1$-Lipschitz. The algorithm solves polynomially many rational linear programs of size polynomial in $1/\varepsilon$. This completes the proof of \Cref{lem:sampler}. \hfill$\square$

\subsection{The Optimal Algorithm}\label{sec:final}

\Cref{alg:main} is the fixed-grid algorithm of \Cref{sec:fixed}, except that at each deadline, it uses a new approximation of $W_\star$, whose accuracy depends on the number $j$ of events so far. Here, $\tau=2^{-i}$ is a sufficiently small constant. All linear programs in the computation of $W$ are solved deterministically.

\begin{algorithm}[t]
\caption{Optimal fully online fractional matching}\label{alg:main}
\begin{algorithmic}[1]
\State Initialize an empty graph $G$, an empty live set $L$, and $j\gets0$.
\Statex \textbf{Arrival of a vertex $v$}
\State Set $j\gets j+1$. Add $v$ and its revealed edges to $G$, add $v$ to $L$, and set $a_v\gets1$.
\Statex \textbf{Deadline of a vertex $u$ with live neighbors $A$}
\State Set $j\gets j+1$ and $L\gets L\setminus\{u\}$.
\State Let $\varepsilon_j$ be the largest power of two with $\varepsilon_j\le\tau^2j^{-6}$. Compute the price function $W$ of \Cref{lem:sampler} for $\varepsilon_j$.
\State Compute the lexicographically smallest feasible allocation $x$ that minimizes $J_W(G,L,a-x)-\sum_{v\in A}x_v$.
\State For each $v\in A$, assign the weight $x_v$ to the edge $uv$ and set $a_v\gets a_v-x_v$.
\end{algorithmic}
\end{algorithm}

\paragraph{Proof of \texorpdfstring{\Cref{thm:main}}{Theorem 1}.} The optimal ratios on bipartite and general graphs are both $\rho$ by \Cref{lem:sandwich} and \eqref{eq:rate}, and the digits of $\rho$ follow from \eqref{eq:digits}, which we prove in \Cref{app:digits} and do not use before. It remains to show that knowing the number of vertices does not help, and to analyze \Cref{alg:main}.

\emph{Knowing the number of vertices.} Let $\gamma>\rho$. By \Cref{sec:upper}, there is a distribution over bipartite inputs with a bounded number of vertices on which the expected total weight of every online algorithm is less than $\gamma$ times the expected size of a maximum matching. Add isolated vertices at the end of these inputs, so that all of them have the same number of vertices. This does not change the maximum matchings, and knowing the number of vertices now provides no information about the input. Hence, no online algorithm that knows the number of vertices is $\gamma$-competitive.

\emph{Competitive ratio.} Consider the difference $\alg-J^\infty_{W_\star}(G,L,a)$, which is initially zero. By \Cref{lem:limit-arrival}, it does not decrease at arrivals, and it increases by at least $\sigma/10$ when the first edge appears. Consider a deadline that is the $j$th event. At most $j$ vertices have arrived. By \Cref{lem:sampler} and \eqref{eq:approx-J} with $\xi=\tau j^{-3}$, replacing $J^\infty_{W_\star}$ by $J_W$ changes the objective by $O(j\xi)$ for every feasible allocation. The chosen allocation therefore attains the minimum in \eqref{eq:limit-deadline} for $W_\star$ up to an additive error of $O(j\xi)$, so the difference decreases by at most $O(j\xi)=O(\tau j^{-2})$. The total decrease over all deadlines is $O(\tau\sum_{j\ge1}j^{-2})=O(\tau)$, which is less than $\sigma/10$ for a sufficiently small constant $\tau$. If the graph has an edge, then at the end, $\alg\ge J^\infty_{W_\star}(G,\varnothing,a)\ge\rho\cdot\opt$. If it has no edge, then $\opt=0$.

\emph{Running time.} After $k$ arrivals, there have been $j\le2k$ events, so $1/\varepsilon_j$ is polynomial in $k$. By \Cref{lem:sampler}, each price function is computed in time polynomial in $k$, and hence has polynomial size. By \Cref{sec:implementation}, each allocation is computed in polynomial time, and the bit lengths of the capacities remain polynomial. The algorithm uses only the events so far, and does not know the number of vertices. \hfill$\square$

\paragraph{A fixed number of vertices.} \Cref{thm:main} concerns the worst case over all inputs. For a particular number of vertices, a ratio larger than $\rho$ may be possible, as \Cref{sec:small} illustrates.

\section{Computing the Constant}\label{sec:compute}

In this section, we prove \Cref{thm:compute}. By \Cref{lem:sandwich}, solving the linear programs for a grid of size $O(1/\varepsilon)$ approximates $\rho$ to within $\varepsilon$, but this takes time polynomial in $1/\varepsilon$. To replace $1/\varepsilon$ by $\log(1/\varepsilon)$, we avoid grids altogether and work directly with reflected profiles. In \Cref{sec:structure}, we show that the optimal profile, and the largest feasible profiles for nearby budgets, consist of a bounded number of pieces, each of which solves a differential equation. In \Cref{sec:cert}, we give a test for three candidate profiles that certifies a short interval containing $\rho$. In \Cref{sec:algorithm}, we search for candidates that pass this test. In \Cref{sec:evaluate}, we show that the same search evaluates $W_\star$.

We use the notation of \Cref{sec:optimal-profile,sec:sampling}. We no longer need the functions $B$ and $F$ and the constant $C$ of \Cref{sec:fractional}, and give new meanings to these letters.

\subsection{The Structure of Extremal Profiles}\label{sec:structure}

A profile $P$ earns the budget $\theta(P)$ and incurs the cost $\cost_\Gamma(P,b)$ at each starting price $b$. To understand the profiles near the optimum, we separate the budget that a profile earns from the budget that it may spend. For $a\in\mathbb R$, let $\mathcal P_\Gamma(a)$ be the set of all reflected profiles $P$ that satisfy
\begin{equation}\label{eq:E}
 E(b):=\cost_\Gamma(P,b)-ab\le0\qquad\text{for all }0\le b\le H,
\end{equation}
with no requirement on $\theta(P)$. We call $a$ the \emph{prescribed budget}, and define the \emph{surplus}
\[
 F_\Gamma(a)=\sup_{P\in\mathcal P_\Gamma(a)}\theta(P)-a,\qquad\text{where }\sup\varnothing=-\infty .
\]
Since the score is a supremum of affine functions of $P$ on every path, the cost is convex in $P$. Mixing profiles therefore shows that $F_\Gamma$ is concave. Moreover, $F_\Gamma(a)+a$ is nondecreasing in $a$. By \Cref{lem:closure}, $\mathcal P_\Gamma(a)$ is closed under pointwise maxima and uniform limits. As in the proof of \Cref{lem:closure}(c), it has a largest member whenever it is nonempty.

\paragraph{The profiles that we study.} In the rest of \Cref{sec:structure}, we fix $\Gamma=\rho$, and let $P_a$ be the largest member of $\mathcal P_\rho(a)$. We have $P_{\theta_\star}=P_\star$, since a member that is larger than $P_\star$ has a budget of at least $\theta_\star$ and would itself be feasible at $\rho$. The profile $P_a$ exists for every $a$ in a neighborhood of $\theta_\star$. Indeed, by \eqref{eq:zero-cost} and the convexity of the cost, scaling down $P_\star$ gives a member of $\mathcal P_\rho(a)$, and
\begin{equation}\label{eq:scale}
 P_a\ge(1-\xi)P_\star,\qquad\text{where }\xi=\frac{(\theta_\star-a)_+}{\beta_\star}.
\end{equation}
We only consider a neighborhood in which $a+\log\lambda\ge2\sigma$ and $\theta(P_a)+\log\lambda\ge2\sigma$. Such a neighborhood exists by \eqref{eq:scale}, since $\beta_\star\ge4\sigma$. Our algorithm does not need to know it.

We usually write $P$ for $P_a$, and let $\beta=a+\log\lambda$ and
\[
 G(b)=b-P(b)-(1-b)P'(b).
\]
Condition \eqref{eq:cap}, which we call the \emph{cap}, states that $G\ge0$. A point $b$ is \emph{tight} if $E(b)=0$, and \emph{slack} if $E(b)<0$. We will show that $P$ consists of pieces of three types: it follows the cap with $G=0$, it is affine, or it keeps \eqref{eq:E} tight. The difficulty is to bound the number of pieces uniformly in $a$.

\paragraph{Avoiding singularities.} Two bounds keep the analysis away from singularities. First, since $\theta_b(P)\ge\theta(P)\ge\sigma-\log\lambda$, we have
\begin{equation}\label{eq:contact-gap}
 \lambda+P(b)-b\ge\lambda-(1-b)+(1-b)\log\frac{1-b}\lambda+(1-b)\sigma\ge(1-b)\sigma>0 .
\end{equation}
Second, by \eqref{eq:small-b}, $E<0$ on $(0,b_0]$ for every reflected profile and every prescribed budget $a\ge\sigma-\log\lambda$. Here, $b_0=2^{-20}$ is the constant from \Cref{sec:stability}.

\subsubsection{Slack Intervals}\label{sec:slack}

The \emph{cap continuation} of $P$ from a point $s$ is the function on $[s,H]$ that agrees with $P$ at $s$ and satisfies the cap with equality. It keeps $\theta_b$ equal to $\theta_s(P)$, and its second derivative is $1/(1-b)$. Since $\theta_b(P)$ is nonincreasing in $b$, the cap continuation is at least $P$ on $[s,H]$. A \emph{cap portion} is an interval on which $G=0$.

\begin{lemma}\label{lem:slack}
Each connected component of $\{b\in(0,H):E(b)<0\}$ consists of a cap portion followed by an affine portion tangent to it, where either portion may be empty. The first component starts at $0$ with a cap portion of positive length. In particular, $P(b)>0$ and $P'(b)>0$ for all $b>0$.
\end{lemma}
\begin{proof}
Let $[s,t]$ be a closed interval inside a slack component. We define a replacement for $P$ on $[s,t]$. If the tangent of the cap continuation at $s$ is at most $P(t)$ at $t$, follow the cap continuation from $s$ up to some $u\in[s,t]$ and its tangent afterwards, where we choose $u$ such that the replacement ends at $P(t)$. This is possible, since following the cap continuation all the way ends at a value of at least $P(t)$. Otherwise, use the chord of $P$ from $s$ to $t$. The chord satisfies \eqref{eq:cap}, since its slope is at most the slope of the cap continuation at $s$, and $G$ increases at rate one along any line.

The replacement is at least $P$, by the bound on the cap continuation and convexity. It keeps the values at the endpoints and does not decrease the values in between, so it joins convexly at both ends. By \eqref{eq:score-law}, the cost does not increase outside $[s,t]$. Inside $[s,t]$, the constraint \eqref{eq:E} is slack by a uniform amount, so by the convexity of the cost, a mixture that puts a sufficiently small positive weight on the replacement still satisfies it. Since $P$ is the largest member of $\mathcal P_\rho(a)$, the replacement coincides with $P$. We exhaust the component by such intervals and take a convergent subsequence of the points $u$, which proves the claimed form.

Consider the first component, which contains $(0,b_0]$. If it did not start with a cap portion of positive length, it would be affine, with slope zero by \eqref{eq:cap} at $q=0$, and hence $P$ would vanish on it. By \eqref{eq:zero-cost}, the cost at its right endpoint would be at most $-b\log\lambda<ab$, so this endpoint would not be tight and $P$ would vanish everywhere. This is impossible, since $\theta(P)+\log\lambda>0$ by our choice of the neighborhood, whereas $\theta(0)+\log\lambda=1-\frac H{1-H}+\log\frac\lambda{1-H}<0$.
\end{proof}

\subsubsection{Differentiating the Cost}\label{sec:differentiate}

Let $d=P'$. We want to express $E$ and its derivatives through $P$ and $d$. At a corner of $P$, we temporarily allow $d$ to be any number between the two one-sided slopes. Let
\[
 C=C(b,d)=\frac{P(b)+(\lambda-b)\,d}{1-d}.
\]
For $b>0$, we have $P(b)<C<\Gamma$. The first inequality follows from \eqref{eq:contact-gap}, and the second one from $P(b)+(1-b)\,d\le b<\Gamma$. Consider the graph of the slope of $P$, completed by the vertical intervals at the corners. We parametrize it by $b+d$, so that both coordinates are Lipschitz and $\dd P=d\,\dd b$ almost everywhere. Differentiating the definition of $C$ gives
\begin{equation}\label{eq:C}
 (1-d)\,\dd C=(\lambda+C-b)\,\dd d .
\end{equation}
In particular, $C$ is nondecreasing along the graph, and $d$ is constant wherever $C$ is.

\paragraph{The cost.} For $0<v\le C(H)$, choose a point $(q,d_q)$ of the completed graph with $C(q,d_q)=v$, and let
\[
 J(v)=\frac1{(\lambda+v)\,d_q}.
\]
This is well defined, since $d$ is constant wherever $C$ is, and $J$ is positive and continuous. In \eqref{eq:score-law}, the derivative of the minimized expression with respect to $q$ has the sign of $C(q)-v$ wherever it exists. Hence, the minimum equals $J(v)$ if $P(b)<v<C$, also if it is attained at a corner. If $C<v<\Gamma$, the minimum is attained at $q=b$. Let
\[
 B=\beta+\log\left(1+\frac C\lambda\right)=a+\log(\lambda+C),\qquad I=\int_{P(b)}^CJ(v)\dd v .
\]
Integrating \eqref{eq:score-law} over $v$ gives
\begin{equation}\label{eq:cost-form}
 E=C-\int_{P(b)}^C(v-P(b))\,J(v)\dd v-bB .
\end{equation}
We differentiate this along the completed graph. Since $(C-P)\,J(C)=1-b/(\lambda+C)$ and $d\,J(C)=1/(\lambda+C)$, the terms with $\dd C$ cancel, and we get
\begin{equation}\label{eq:dif}
 \dd E=(dI-B)\dd b,\qquad\dd(dI-B)=I\dd d-d^2J(P)\dd b .
\end{equation}

\paragraph{There are no corners.} By \eqref{eq:dif}, the one-sided derivatives of $E$ at $b$ are the values of $dI-B$ at the two endpoints of the vertical interval at $b$. Since $I>0$, the right derivative at a corner is strictly larger than the left derivative. This is impossible at a tight point in $(0,H)$, where $E$ has a maximum. By \Cref{lem:slack}, there are no corners at slack points either. Hence, $P$ is continuously differentiable, with one-sided derivatives at the endpoints.

\paragraph{The slope.} For $b>0$, let
\begin{equation}\label{eq:system}
 z=\frac{E'}d=I-\frac Bd,\qquad f=\frac{d^3J(P)}B,\qquad\text{so that }\ \dd z=\frac B{d^2}\,(\dd d-f\dd b)
\end{equation}
by \eqref{eq:dif}. We claim that $d$ is Lipschitz on every compact interval $[s,H]$ with $s>0$. Between two tight points in $(0,H)$, integrating \eqref{eq:system} bounds the increase of $d$ by a constant times the length of the interval, since $z$ vanishes at both points and $B/d^2$ is bounded above and bounded away from zero. On slack intervals, the claim follows from \Cref{lem:slack}. Any interval splits into an interval between tight points and at most two slack intervals, and we take a limit at $H$. It follows that $z$ is Lipschitz as well. Since $z=0$ at all tight points in $(0,H)$, $z'=0$ almost everywhere on the set of tight points. Therefore, almost everywhere,
\begin{equation}\label{eq:modes}
 d'=\begin{cases}
  1/(1-b)&\text{on a slack cap portion},\\
  0&\text{on a slack affine portion},\\
  f&\text{on the set of tight points}.
 \end{cases}
\end{equation}

\paragraph{The endpoints of slack intervals.} Consider a slack component $(l,r)$.
\begin{itemize}
\item If $l>0$ and $r<H$, or if $l>0$, $r=H$, and $E(H)=0$, then the component begins with a cap portion of positive length. Otherwise, $z(l)=0$ and $z'=-d\,J(P)<0$ on a line that extends to $r$, which contradicts $E(r)=0$. In particular, $G(l)=0$.
\item Every nonempty affine portion ends at a tight point. Otherwise, it ends at $H$ with $E(H)<0$. Replace $P$ on a short final interval by its cap continuation, which is strictly larger, since $G$ increases at rate one along the line. As in the proof of \Cref{lem:slack}, a small mixture satisfies \eqref{eq:E}, which contradicts the maximality of $P$.
\end{itemize}

\subsubsection{A Uniform Bound on the Number of Pieces}\label{sec:uniform}

By \eqref{eq:modes}, $P$ solves a differential equation on each piece. On a tight interval, this equation depends through $J(P(b))$ on an earlier part of the profile. The following lemma states that, nevertheless, there is a finite description whose size does not depend on $a$. We only need it to bound the running time of our algorithm.

\begin{lemma}\label{lem:uniform}
There are a neighborhood of $\theta_\star$ and a constant $M_0$ such that for every $a$ in this neighborhood, $[0,H]$ can be divided into at most $M_0$ intervals with the following properties.
\begin{enumerate}
\item[(a)] On each interval, $P_a$ follows the cap, is affine, or keeps \eqref{eq:E} tight.
\item[(b)] On each interval, $P_a$, $P_a'$, and $P_a''$ are coordinates of a solution of an autonomous polynomial differential system. The dimension and the degree of the system and the absolute values of its coefficients and states are at most $M_0$.
\item[(c)] On each interval and for every $n\ge0$, $P_a''$ differs from its Taylor polynomial of degree $n$ at the left endpoint by at most $M_02^{-n}$.
\end{enumerate}
At a breakpoint, $P_a''$ refers to the one-sided second derivative from the interval in question.
\end{lemma}

The rest of this subsection proves the lemma. We say that a bound is \emph{uniform} if it holds for all $a$ in a sufficiently small neighborhood of $\theta_\star$. The proof constructs $P$ on short successive intervals, which we call \emph{layers}. We first show that on a tight interval, the relevant earlier part of the profile lies at a uniform positive distance to the left. Hence, it belongs to previous layers. To count the slack components in a layer, we then associate with each of them a point on its cap portion at which $E'/d$ stops decreasing. These points lie on boundedly many curves that are determined by the previous layers, and we show that no curve contains two of them.

\paragraph{Uniform bounds and the delay.} The first slack component contains $(0,b_0]$. Moreover, there is some $s\in(0,b_0)$ such that $P_a$ follows the cap on $[0,s]$ for all $a$ in the neighborhood. To see this, note that $P_a(b_0)$ is bounded away from zero by \eqref{eq:scale}, whereas a tangent that leaves the cap at a point close to zero has a value close to zero at $b_0$. On $[s,H]$, the functions $P$, $d$, $1-d$, $B$, and $\lambda+P-b$ therefore have uniform positive lower bounds. The argument after \eqref{eq:system} gives a uniform Lipschitz bound on $d$, first on $[s,H]$, and then on $[0,H]$ because of the common initial cap portion. Hence, $C$ is uniformly Lipschitz. Since
\[
 C(b)-P(b)=\frac{d(b)\,(\lambda+P(b)-b)}{1-d(b)}
\]
has a uniform positive lower bound on $[s,H]$, there is a constant $\delta>0$ such that every $q$ with $C(q)=P(b)$ satisfies $q\le b-\delta$. We call $\delta$ the \emph{delay}. Finally, $1/J(v)=v+q\,d(q)-P(q)\ge v$ gives $J(v)\le1/v$, and $J$ is uniformly Lipschitz on $[P_a(s),C(H)]$, since \eqref{eq:C} shows that the slope is a Lipschitz function of $C$, and the slope is at least $v/(\lambda+v)$ where $C=v$.

\paragraph{Layers and definable sets.} Starting at $s$, we divide $[s,H]$ into layers of equal length, where this length is smaller than $\delta$ and satisfies one more upper bound below. Suppose that we have already proved the lemma for the part of the profile before the current layer $[t,t']$. This holds for the part $[0,s]$, where $d'=1/(1-b)$, and the derivative of $1/(1-b)$ is its square.

We use the o-minimality of the real field with restricted analytic functions, which is due to \citet{vdD86} and builds on a theorem of \citet{Gab68}. A \emph{restricted analytic function} agrees on a compact box with a function that is analytic on a neighborhood of this box, and is zero outside of the box. A set is \emph{definable} if it can be described by a first-order formula that uses such functions, real arithmetic, the order, and real parameters. We need two facts. First, every definable subset of $\mathbb R$ is a finite union of intervals and points. Second, consider a definable family of sets of pairs $(y,b)$ such that for each choice of the parameters and each $y$, there are finitely many $b$. Then, there is a common bound on the number of continuous functions $r$, each defined on an interval or a point, whose graphs $b=r(y)$ cover a member of the family. This follows by decomposing the family into cells~\citep{vdD98}, with the parameters first, followed by $y$, and then $b$. Since the fibers are finite, only graphs occur in the last coordinate, and the number of cells bounds the number of graphs for every choice of the parameters.

The previous part of the profile belongs to a single definable family for all $a$ in the neighborhood. Indeed, by the induction hypothesis, it consists of boundedly many solutions of polynomial differential systems of bounded dimension and degree, with bounded coefficients and states. As we show at the end of the proof, the solution of such a system is jointly analytic in the elapsed time, the coefficients, and the initial state, on a time interval of uniform length. We can therefore describe the previous part by concatenating a bounded number of restricted analytic functions, where the breakpoints, coefficients, and initial states are real parameters. We do not need to know how these parameters depend on $a$. In particular, the restriction of $J$ to the values that $C$ takes before $t$ is definable in this family, by the formula that expresses $C(q)=v$ and $q\le t$. We restrict the parameters to those for which this formula defines a function. By the choice of the delay, this restriction of $J$ supplies the value $J(P(b))$ for every $b$ in the layer. We do not assume anything about the complexity of the profile on the layer itself.

\paragraph{Marks.} Let $y(b)=\theta_b(P)$, and define
\[
 d_c(b,y)=1-\log(1-b)-y,\qquad P_c(b,y)=b-(1-b)\,d_c(b,y).
\]
Then, $P(b)=P_c(b,y(b))$ and $d(b)=d_c(b,y(b))-G(b)/(1-b)$. Moreover, $y'=-G/(1-b)^2$. Let
\[
 \Psi(b,y,g)=1-\frac{(1-b)\,w^3\,J(P_c(b,y))}{a+\log\bigl((\lambda+P_c(b,y)-bw)/(1-w)\bigr)},\qquad\text{where }w=d_c(b,y)-\frac g{1-b}.
\]
Since $G'=1-(1-b)\,d'$ and $\lambda+C=(\lambda+P-bd)/(1-d)$, \eqref{eq:modes} gives $G'=\Psi(b,y(b),G(b))$ almost everywhere on the set of tight points. On a slack cap portion, $G=0$, $y$ is constant, and
\begin{equation}\label{eq:sign}
 z'=\frac B{d^2(1-b)}\,\Psi(b,y,0).
\end{equation}
We restrict $\Psi$ to a bounded domain on which $P_c$, $w$, $1-w$, $\lambda+P_c-b$, and the denominator are at least a positive constant that is smaller than the uniform lower bounds for the profiles $P_a$. All logarithms are then restricted to compact subintervals of $(0,\infty)$, so $\Psi$ is definable in the same family as the previous part of the profile.

Consider a slack component whose closure is contained in the open layer $(t,t')$. It starts and ends at tight points, and begins with a cap portion. We have $z=0$ at its left endpoint. Since $E'=dz$, and $E$ is zero at both endpoints and negative in between, $z$ is negative somewhere and positive somewhere later. On the affine portion, $z$ is decreasing. Hence, by \eqref{eq:sign}, $\Psi(b,y,0)$ is negative at some point of the cap portion and positive at some later point of it. Consider the maximal interval around the former point on which $\Psi(\cdot,y,0)$ is negative, and call its right endpoint the \emph{mark} of the component. The mark lies in the interior of the cap portion, and $\Psi(b,y,0)=0$ at the mark.

For each fixed $y$, the set $\{b:\Psi(b,y,0)<0\}$ is definable, so it has finitely many boundary points. This holds even if $\Psi(\cdot,y,0)$ vanishes on an interval. By the second fact above, applied to the boundary points in the restricted domain with $\Psi=0$, there is a uniform bound on the number of graphs $b=r(y)$ that contain all marks.

\paragraph{Each graph contains at most one mark.} Suppose that a graph contains two marks $(y_1,b_1)$ and $(y_2,b_2)$ with $b_1<b_2$. Since $y$ is nonincreasing and equal values of $y$ would give the same point of the graph, $y_1>y_2$. Let
\[
 u=b_2-b_1,\qquad\Delta=y_1-y_2,\qquad G_{\max}=\max_{b_1\le b\le b_2}G(b).
\]
By continuity, for every $b\in[b_1,b_2]$, there is some $\bar y\in[y_2,y_1]$ with $b=r(\bar y)$, and hence $\Psi(b,\bar y,0)=0$. Since $|y(b)-\bar y|\le\Delta$ and $\Psi$ has a uniform Lipschitz constant $L$ in $y$ and $g$, we get
\[
 |\Psi(b,y(b),G(b))|\le L\,(\Delta+G_{\max}).
\]
Here, we use that both evaluations involve the same function $J$ from the previous layers, which is uniformly Lipschitz. By \eqref{eq:modes}, $G'$ is zero on slack cap portions and one on affine portions, so $G'\ge-L\,(\Delta+G_{\max})$ almost everywhere on $[b_1,b_2]$. Integrating backwards from $G(b_2)=0$, and integrating $y'=-G/(1-b)^2$, we obtain
\[
 G_{\max}\le Lu\,(\Delta+G_{\max}),\qquad\Delta\le4u\,G_{\max}.
\]
We choose the length of the layers such that $Lu(1+4u)<1$. Then, $G_{\max}=\Delta=0$, which is a contradiction. The constant $L$ only depends on the uniform bounds above and not on the layer. Hence, the number of slack components whose closures are contained in $(t,t')$ is uniformly bounded. The closure of every other slack component that intersects the layer contains $t$ or $t'$, so there are at most two of them.

\paragraph{Tight intervals.} Outside the slack components, the layer consists of a bounded number of closed tight intervals and tight points. On a tight interval, $P'=d$ and $d'=f$. We subdivide it at every point at which $P(b)$ equals the value of $C$ at an endpoint of a previous piece. This only adds a bounded number of pieces, since $P$ is increasing. On each resulting piece, the point $q$ with $C(q)=P(b)$ lies in a single previous piece on which $C$ is not constant, since a previous affine piece corresponds to a single value of $C$. On cap portions and tight pieces, $d'$ has a uniform positive lower bound. For tight pieces, this follows from $f=d^3J(P)/B$, the lower bound on $d$, and $J(P)\ge1$. By \eqref{eq:C}, $C'$ has a uniform positive lower bound as well.

Suppose that the states $X$ of the previous piece satisfy $X'=V(X)$, and include the price, the value, and the slope. On the new piece, we add $q$ and $X(q)$ as further states, whose derivatives with respect to $b$ are
\[
 q'=\frac{d(b)}{C'(q)},\qquad\frac{\dd}{\dd b}X(q)=V(X(q))\,q' .
\]
Together with $b'=1$, $P'=d$, and $d'=d^3/((\lambda+P)\,d(q)\,B)$, this is a differential system for the new piece, in which we only divide by quantities that are bounded away from zero. To make it polynomial, we add a state for each reciprocal and each logarithm that occurs, using $(1/w)'=-w'(1/w)^2$ and $(\log w)'=w'/w$. We process these expressions in the order of their dependencies. Finally, we add $P''$ as a state, whose derivative follows from its polynomial expression. Cap portions and affine portions clearly have such a description. All bounds remain finite and uniform. Since the number of layers is fixed, this proves (a) and (b).

\paragraph{Analyticity and Taylor polynomials.} It remains to prove (c) and the joint analyticity that we used above. Consider a polynomial differential system with the bounds in (b), and extend the coefficients and initial states to slightly larger complex boxes. The vector field and its derivatives with respect to the states have uniform bounds there. On a sufficiently small complex disk of times, Picard iteration is a contraction, and its iterates are holomorphic and converge uniformly. Hence, the solution is jointly analytic, and the radius of the disk has a uniform positive lower bound. We subdivide all pieces so that their lengths are at most half of this radius. Then, (c) follows from Cauchy's estimate. This completes the proof of \Cref{lem:uniform}. \hfill$\square$

\subsection{Certifying an Interval with Three Profiles}\label{sec:cert}

From now on, $\Gamma\in[0.598,0.614]$ is again a variable target ratio, and $\lambda=1-\Gamma$. We do not know how many pieces the optimal profile has, where they meet, or which constraints are tight. In this subsection, we show that three explicit profiles nevertheless suffice to certify a short interval that contains $\rho$. The first profile shows that $\Gamma$ is feasible, and hence $\Gamma\le\rho$. The other two profiles bound the surplus at two nearby prescribed budgets from above. By concavity, this bounds the surplus at all prescribed budgets, and hence $\rho$. The test allows for small errors, so that piecewise polynomials can pass it.

\paragraph{The test.} Let $k\ge50$ be an integer, and let $h=2^{-k}$ and $\eta=h^{12}$. A \emph{candidate} consists of $\Gamma\in[0.598,0.614]$, three prescribed budgets $a_-=a_0-h$, $a_0$, and $a_+=a_0+h$ with $a_-+\log\lambda\ge\sigma$, and three continuously differentiable reflected profiles $P_-$, $P_0$, and $P_+$ with $\lambda+P(b)>b$ for all $b\in[0,H]$. The \emph{central} profile must satisfy
\begin{equation}\label{eq:center}
 \theta(P_0)\ge a_0\qquad\text{and}\qquad\cost_\Gamma(P_0,b)\le b\,a_0\quad\text{for all }b_0\le b\le H.
\end{equation}
The two \emph{outer} profiles must satisfy, for $(P,a)=(P_-,a_-)$ and $(P,a)=(P_+,a_+)$,
\begin{equation}\label{eq:outer}
 \theta(P)\le a-h^4\qquad\text{and}\qquad\cost_\Gamma(P,b)\le b\,a+\eta\quad\text{for all }b_0\le b\le H.
\end{equation}
In addition, for each outer profile, the candidate must divide $[0,H]$ into finitely many closed \emph{blocks} that only share endpoints, where each block has one of the following types.
\begin{itemize}
\item A \emph{tight block} is contained in $[b_0,H]$, and $\cost_\Gamma(P,b)\ge b\,a-\eta$ for all its points $b$.
\item A \emph{cap block} satisfies $G(b)\le\eta$ for all its points $b$.
\item On a \emph{line block}, the chord of $P$ between the endpoints exceeds $P$ by at most $\eta$. Its right endpoint $t$ satisfies $t\ge b_0$ and $\cost_\Gamma(P,t)\ge t\,a-\eta$.
\end{itemize}
We call the points of tight blocks and the right endpoints of line blocks \emph{tested points}. The candidate \emph{passes} if it satisfies all these conditions.

\begin{lemma}\label{lem:comparison}
Let $(P,a)$ be $(P_-,a_-)$ or $(P_+,a_+)$ for a candidate that passes. Then, $Q\le P+h^5+2\eta$ pointwise for every $Q\in\mathcal P_\Gamma(a)$. In particular, $F_\Gamma(a)<0$.
\end{lemma}
\begin{proof}
Let $\widetilde Q=(1-h^5)\,Q$. By the convexity of the cost, \eqref{eq:zero-cost}, and $a+\log\lambda\ge\sigma$, the cost of $\widetilde Q$ at $b$ is at most $ba-b\sigma h^5$. We show that $\widetilde Q\le P+2\eta$, which implies the first claim since $Q\le1$. Let $D=\widetilde Q-P$, let $D_{\max}$ be its maximum, and suppose that $D_{\max}>2\eta$.

\emph{A tested point.} We claim that some tested point $b$ satisfies $D(b)\ge D_{\max}-\eta$. Start at a point where $D$ attains its maximum. If this point is in a line block, then by the convexity of $\widetilde Q$, one of the endpoints of the block satisfies $D\ge D_{\max}-\eta$. If it is the right endpoint, it is a tested point. On a cap block, \eqref{eq:cap} for $\widetilde Q$ implies $D'\le(\eta-D)/(1-b)$ almost everywhere, so $D$ is nonincreasing where it exceeds $\eta$. Hence, while $D>\eta$, we can move to the left endpoint of a cap block without a loss. We continue to the left through cap blocks until we reach a tight block, the right endpoint of a line block, or the origin. The first two cases yield a tested point, and the last one is impossible since $D(0)=0$. The only loss occurs in the initial line block and is at most $\eta$.

\emph{Comparing the costs.} At this point $b$, we compare the probabilities that the scores of $\widetilde Q$ and $P$ are at most $v$. Let $\sqrt\eta\le v-\widetilde Q(b)$ and $v<\Gamma$. Since $D(q)\le D(b)+\eta$ for all $q\le b$, we have
\[
 \frac{v-\widetilde Q(b)}{v-\widetilde Q(q)}\le\frac{v-P(b)-D(b)}{v-P(q)-D(b)}+\frac\eta{v-\widetilde Q(q)}\le\frac{v-P(b)}{v-P(q)}+\sqrt\eta .
\]
Applying this to a point $q$ that attains the minimum in \eqref{eq:score-law} for $P$ shows that the probability for $\widetilde Q$ is at most the probability for $P$ plus $\sqrt\eta$. For $v<\widetilde Q(b)$, the probability for $\widetilde Q$ is zero, and the values in between form an interval of length $\sqrt\eta$. Therefore,
\[
 ba-b\sigma h^5\ge\cost_\Gamma(\widetilde Q,b)\ge\cost_\Gamma(P,b)-2\sqrt\eta\ge ba-\eta-2\sqrt\eta .
\]
This is a contradiction, since $b\ge b_0$ and $\eta+2\sqrt\eta<3h^6<b_0\sigma h^5$.

\emph{The surplus.} Since $\theta(P)$ increases at rate $1/(1-H)$ in $P(H)$, the first claim and \eqref{eq:outer} give $\theta(Q)-a\le-h^4+(h^5+2\eta)/(1-H)<-h^4/2$ for all $Q\in\mathcal P_\Gamma(a)$.
\end{proof}

\begin{lemma}\label{lem:global}
If a candidate passes, then $\Gamma\le\rho\le\Gamma+2h$ and $a_-<\theta_\star-(\rho-\Gamma)<a_+$.
\end{lemma}
\begin{proof}
By \eqref{eq:center} and \eqref{eq:small-b}, $P_0$ is feasible at $\Gamma$, so $\Gamma\le\rho$ by \Cref{lem:limit-arrival}. Moreover, $F_\Gamma(a_0)\ge0$. By \Cref{lem:comparison}, $F_\Gamma(a_-)<0$ and $F_\Gamma(a_+)<0$. Since $F_\Gamma$ is concave, $F_\Gamma(a)\ge0$ implies $a_-<a<a_+$.

Let $\Delta=\rho-\Gamma\ge0$ and $a=\theta_\star-\Delta$. By \eqref{eq:shift}, $P_\star\in\mathcal P_\Gamma(a)$, and hence $F_\Gamma(a)\ge\theta_\star-a=\Delta\ge0$. It follows that $a_-<a<a_+$. Since $F_\Gamma(a)+a$ is nondecreasing in $a$, we get $\Delta\le F_\Gamma(a)\le F_\Gamma(a_+)+a_+-a<a_+-a_-=2h$.
\end{proof}

\paragraph{Numerical bounds.} For the digits of $\rho$ in \Cref{thm:main}, we do not need to search for a candidate. In \Cref{app:digits}, we specify three profiles, verify them by interval arithmetic, and use the same argument as above to show that
\begin{equation}\label{eq:digits}
\begin{aligned}
 \rho&>0.60638917768383928327775555082159851626633231816,\\
 \rho&<0.60638917768383928327775555082159851626643231816.
\end{aligned}
\end{equation}

\subsection{The Search Algorithm}\label{sec:algorithm}

We now prove \Cref{thm:compute}. Let $\varepsilon=2^{-p}$ for an integer $p\ge1$. By \Cref{lem:global}, it suffices to find a candidate that passes the test for some $h\le\varepsilon/4$. By \Cref{lem:uniform}, we expect that profiles with a bounded number of pieces suffice. A polynomial of degree $O(p)$ approximates each piece to within $\varepsilon$. However, if we searched over all its coefficients, the number of unknowns would grow with $p$, and we could not guarantee a running time polynomial in $p$. We instead generate the coefficients from a differential system of bounded size, and only search over the coefficients and the initial state of this system. Since the number of unknowns is bounded, an algorithm for real polynomial inequalities decides in time polynomial in $p$ whether suitable values exist. This is all that we need, since we can then locate $\Gamma$ by bisection. We do not know the bound in \Cref{lem:uniform}, so we try larger and larger descriptions until we succeed.

\subsubsection{Candidates of a Given Size}\label{sec:candidates}

In stage $m=1,2,\ldots$, we use the parameters
\[
 k=p+50+m,\quad h=2^{-k},\quad\eta=h^{12},\quad\omega=h^{26},\quad q_0=2^{-20-m},\quad n=32k .
\]
Each of the three profiles consists of at most $m$ polynomial pieces with real breakpoints. For each piece, the unknowns are its endpoints, a polynomial vector field $V$ of dimension $m$ and total degree at most $m$, and an initial vector $Y_0\in\mathbb R^m$. They define the Taylor coefficients of the solution of $Y'=V(Y)$ with $Y(0)=Y_0$ by
\begin{equation}\label{eq:taylor}
 Y_{i+1}=\frac1{i+1}\,[t^i]\,V\Bigl(\sum_{j=0}^iY_jt^j\Bigr)\qquad\text{for }0\le i<n,
\end{equation}
where $[t^i]$ denotes the coefficient of $t^i$. If the piece starts at $s$, its second derivative is
\begin{equation}\label{eq:template}
 P''(b)=\sum_{i=0}^n(Y_i)_1\,(b-s)^i,
\end{equation}
where $(Y_i)_1$ is the first coordinate of $Y_i$. We integrate twice, starting with $P(0)=P'(0)=0$ and requiring that $P$ and $P'$ are continuous at the breakpoints. We only use the polynomial \eqref{eq:template}, so it does not matter whether the differential system has a solution on the entire piece.

We require that $P''\ge0$, $G\ge0$, and $\lambda+P(b)>b$ for all $b\in[0,H]$, and that
\begin{equation}\label{eq:cut}
 P'(q_0)\ge\frac{q_0}2\qquad\text{and}\qquad C(q_0)\le P(b_0),
\end{equation}
where $C(b)=C(b,P'(b))$ is the function in \Cref{sec:differentiate}. For each outer profile, there is a separate division of $[0,H]$ into at most $m$ blocks, whose endpoints are also unknowns. We try all choices of the numbers of pieces and blocks and the types of the blocks.

\subsubsection{Testing a Candidate with Polynomial Inequalities}\label{sec:testing}

The cost involves integrals and logarithms. We replace them by polynomials with a sufficiently small error.

\paragraph{The cost.} Let $b\in[b_0,H]$, and choose $r\in[q_0,b]$ with $C(r)=P(b)$. Such a point exists by \eqref{eq:cut} and $C(b)\ge P(b)$. Since $C$ is nondecreasing and piecewise smooth, we can substitute $v=C(q)$ in \eqref{eq:cost-form}. With $d=P'$ and
\[
 A_i(x)=\int_{q_0}^xC(q)^i\,\frac{C'(q)}{(\lambda+C(q))\,d(q)}\dd q\qquad\text{for }i\in\{0,1\},
\]
we get
\begin{equation}\label{eq:primitive}
 \cost_\Gamma(P,b)=C(b)-\bigl[A_1(b)-A_1(r)\bigr]+P(b)\bigl[A_0(b)-A_0(r)\bigr]-b\log(\lambda+C(b)).
\end{equation}
If $C$ is constant around $r$, every choice of $r$ gives the same value.

\paragraph{Replacing integrals and logarithms.} The integrands of $A_0$ and $A_1$ are rational functions on each piece. Writing $d$, $P$, and $P''$ for their values at $q$, they are
\[
 \frac{(1-d)\,(\lambda+P-q)\,P''}D\quad\text{and}\quad\frac{(P+(\lambda-q)\,d)\,(\lambda+P-q)\,P''}D,
\]
respectively, where $D=(1-d)^2\,(\lambda+P-qd)\,d$. On $[q_0,H]$, we have $\zeta\le D\le1$ for $\zeta=2^{-14}q_0$. Indeed, $1-d\ge1/13$ by \eqref{eq:cap}, $d\ge q_0/2$ by \eqref{eq:cut}, and $\lambda+P-qd=(1-d)(\lambda+C)\ge(1-d)\lambda$. The upper bound follows from $P\le qd$. Both numerators are between zero and $P''$, whose integral is at most one. Let $n_0$ be the smallest positive integer with $(1-\zeta)^{n_0}/\zeta\le\omega/8$. We replace $1/D$ by $\sum_{j=0}^{n_0-1}(1-D)^j$, and integrate the resulting polynomials exactly. This changes each definite integral by at most $\omega/8$. We also replace each logarithm $\log x$ by $-\sum_{j=1}^{n_0}(1-x)^j/j$. The arguments $\lambda+C(b)$, $\lambda$, and $1-H$ are in $[\zeta,1]$, so this again changes the value by at most $\omega/8$. Altogether, the values of $\cost_\Gamma(P,b)$, $\theta(P)$, and $a_-+\log\lambda$ change by at most $\omega$ each. We tighten every inequality in \Cref{sec:cert} that involves one of these values by $\omega$. For example, we require that the approximate cost on a tight block is at least $ba-\eta+\omega$. Hence, a candidate that satisfies the tightened inequalities passes the exact test. All other conditions are already polynomial.

\paragraph{The formula.} We obtain a first-order formula over the reals. The unknowns are quantified existentially. The points $b$ and $r$ are quantified universally, over all $b$ in the respective piece or block and all $r$ with $C(r)=P(b)$. We distinguish the finitely many cases for the relative order of $q_0$, $b$, $r$, and the breakpoints, split the integrals at the breakpoints, and clear all denominators, whose signs are known. The coefficients in \eqref{eq:taylor} and of the integrals are polynomials in the unknowns, which we compute symbolically. In particular, there is no variable for a Taylor coefficient.

\subsubsection{The Algorithm and Its Running Time}\label{sec:search}

\paragraph{The algorithm.} The algorithm has two steps.
\begin{enumerate}
\item For $m=1,2,\ldots$, decide whether there is a candidate of stage $m$ that satisfies the tightened inequalities. Stop at the first stage for which the answer is yes.
\item For this stage, start with the interval $[0.598,0.614]$ for $\Gamma$, and bisect it $p+2$ times. In each step, decide whether there is such a candidate whose $\Gamma$ is in the closed left half. If so, keep the left half, and otherwise the right half. Output the midpoint of the final interval.
\end{enumerate}
For the decisions, we use a decision algorithm for the first-order theory of the reals whose number of bit operations is polynomial in the size of the formula if the number of variables is fixed~\citep{Renegar}.

\paragraph{Correctness.} The final interval contains the ratio $\Gamma$ of some candidate that passes. By \Cref{lem:global}, $|\Gamma-\rho|\le2h$. Since $2h\le2^{-p-50}$, and the final interval has length less than $2^{-p-2}$, the output is within $\varepsilon=2^{-p}$ of $\rho$. The set of ratios that pass need not be an interval.

\paragraph{The time for one stage.} Fix $m$. The number of variables is bounded. We show that the size of the formula is polynomial in $p$. We have $n_0=O_m(p)$. By induction, each coordinate of $Y_i$ is a polynomial of degree at most $1+mi$ in the unknowns. Moreover, $i!\,Y_i$ has integer coefficients, since it is obtained from $V$ by applying the differential operator $\sum_jV_j\partial_j$ repeatedly. Each application increases the sum of the absolute values of the coefficients by a factor of $O_m(i+1)$, so their bit lengths are $O_m((i+1)\log(i+2))$. \citet{BGP12} use similar bounds to compute derivatives of solutions of a given polynomial system. In our case, the coefficients of the system and the initial state are unknowns. All other operations, i.e., shifting the argument to $b-s$, integrating, taking powers up to $n_0$, and clearing denominators, keep the degrees and the bit lengths polynomial in $p$. Since the number of variables is bounded, a polynomial of degree polynomial in $p$ has polynomially many monomials. Hence, the formula has size polynomial in $p$, and each stage takes $\operatorname{poly}(p)$ bit operations, where the polynomial depends on $m$.

\subsubsection{The Number of Stages Is Bounded}\label{sec:termination}

It remains to show that the algorithm stops at a stage that is bounded independently of $p$. For all sufficiently large $k$, we construct a candidate from $P_\star$ and the profiles $P_{a_-}$ and $P_{a_+}$ of \Cref{sec:structure}, which are defined for the ratio $\rho$. Let
\begin{equation}\label{eq:targets}
 \Gamma=\rho-h^{15},\qquad a_0=\theta_\star-\frac{h^{15}}2,\qquad a_\pm=a_0\pm h .
\end{equation}
For sufficiently small $h$, we have $\Gamma\in[0.598,0.614]$ since $0.599\le\rho\le0.6132$, and $a_-+\log\lambda\ge2\sigma$ since $\beta_\star\ge4\sigma$.

\paragraph{The outer profiles have a deficit.} We claim that for all sufficiently small $h$,
\begin{equation}\label{eq:deficit}
 \theta(P_a)\le a-2h^4\qquad\text{for }a\in\{a_-,a_+\}.
\end{equation}
First, $\theta(P_a)\le a$ for all $a$ in the neighborhood of $\theta_\star$, since otherwise, by \eqref{eq:shift}, $P_a$ would be feasible at a ratio larger than $\rho$, which contradicts \Cref{lem:limit-arrival}. Suppose that \eqref{eq:deficit} fails for some $a\in\{a_-,a_+\}$. Then, $|\theta(P_a)-\theta_\star|\ge h-h^{15}/2-2h^4\ge h/2$. On the other hand, $\cost_\rho(P_a,b)\le ba\le b\,(\theta(P_a)+2h^4)$ for all $b$. Hence, \Cref{lem:stability} for the ratio $\rho$ and the profiles $P_a$ and $P_\star$ gives $|\theta(P_a)-\theta_\star|^3=O(h^4)$, which is impossible for sufficiently small $h$.

\paragraph{Approximating the profiles.} Let $U\in\{P_{a_-},P_\star,P_{a_+}\}$. To create some slack in the conditions $P''\ge0$ and $G\ge0$, we first replace $U$ by
\[
 U^\circ=(1-h^{20})\,U+\frac{h^{20}}4\,b^2 .
\]
The function $b^2/4$ has second derivative $1/2$, and its value of $G$ is $b/2+b^2/4\ge b/2$. By \Cref{lem:uniform}, we can divide $[0,H]$ into a bounded number of pieces, on each of which the second derivative of $U^\circ$ is the first coordinate of a solution of a polynomial differential system of bounded size. Let $\widehat U$ be the profile that we obtain from these systems by \eqref{eq:template} and by integrating twice.

Since $n=32k$, \Cref{lem:uniform}(c) shows that there is a constant $M_1$ such that the second derivatives of $\widehat U$ and $U^\circ$ differ by at most $M_1h^{32}$. Hence, the first derivatives at $b$ differ by at most $bM_1h^{32}$, and the values differ by at most $b^2M_1h^{32}/2$. Therefore, $\widehat U''\ge0$ and $G\ge0$ hold for $\widehat U$ if $h$ is sufficiently small, also for $b$ close to zero. Moreover, $\widehat U$ and its first derivative differ from $U$ and its first derivative by $O(h^{20})$ everywhere. The same bound holds for the budgets, for the values of $G$, and for the costs at a fixed ratio, by comparing the scores on every path. In particular, $\lambda+\widehat U(b)>b$ by \eqref{eq:contact-gap}.

\paragraph{The approximations pass the tightened test.} We check the conditions for sufficiently small $h$ and sufficiently large $m$.
\begin{itemize}
\item \emph{Condition \eqref{eq:cut}.} For sufficiently small $q_0$, $U$ follows the cap up to $q_0$, so $U'(q_0)=-\log(1-q_0)\ge q_0$. The error in the first derivative at $q_0$ is $O(h^{20}q_0)$, which implies the first part. By \eqref{eq:cap} and $\lambda+C\le1$, we have $C(q_0)\le q_0$ for $\widehat U$, whereas $\widehat U(b_0)$ is bounded away from zero.
\item \emph{The central profile.} By \eqref{eq:shift} and \eqref{eq:targets}, $\cost_\Gamma(P_\star,b)\le b\,(\theta_\star-h^{15})=ba_0-bh^{15}/2$, and $\theta(P_\star)=a_0+h^{15}/2$. For $b\ge b_0$, both margins exceed the error $O(h^{20})$ and the tightening $\omega=h^{26}$.
\item \emph{The outer profiles.} The first condition in \eqref{eq:outer} follows from \eqref{eq:deficit}. For the conditions on the cost, changing the ratio from $\rho$ to $\Gamma$ changes the cost by at most $3bh^{15}$, which is negligible compared to $\eta=h^{12}$, as are the error $O(h^{20})$ and the tightening. We use the cap portions, the affine portions, and the tight intervals as blocks. All positive tight points are larger than $b_0$, the origin belongs to the initial cap block, and by \Cref{sec:differentiate}, every affine portion ends at a tight point. The values of $G$ on cap blocks and the distances between chords and the profile on line blocks change from zero to $O(h^{20})$.
\end{itemize}

\paragraph{Conclusion.} The numbers of pieces and blocks and the dimensions and degrees of the systems above have upper bounds that do not depend on $k$. Hence, there is a constant $m_\star$ such that for $m=m_\star$ and every $p\ge1$, these bounds are at most $m$, and $h=2^{-(p+50+m)}$ and $q_0=2^{-20-m}$ are sufficiently small for all arguments above. The algorithm therefore stops at stage $m_\star$ or earlier. Each of these boundedly many stages takes $\operatorname{poly}(p)$ bit operations, and so does the second step. The constant $m_\star$ only appears in the analysis. This completes the proof of \Cref{thm:compute}. \hfill$\square$

\subsection{Evaluating the Optimal Price Profile}\label{sec:evaluate}

The same algorithm evaluates the optimal price profile at any point in time polylogarithmic in $1/\varepsilon$, whereas the algorithm in \Cref{sec:sampling} takes time polynomial in $1/\varepsilon$.

\begin{lemma}\label{lem:pointwise}
Given $\varepsilon=2^{-p}$ for an integer $p\ge1$ and a rational number $x\in[0,1]$, we can compute a rational number within $\varepsilon$ of $W_\star(x)$ in time polynomial in $\log(1/\varepsilon)$ and the bit length of $x$.
\end{lemma}
\begin{proof}
Consider any candidate that passes. We show that its profile $P_+$ is close to $P_\star$. Let $\Delta=\rho-\Gamma\in[0,2h]$. By \Cref{lem:global}, $\theta_\star-\Delta\in(a_-,a_+)$. By \eqref{eq:shift}, $P_\star\in\mathcal P_\Gamma(\theta_\star-\Delta)\subseteq\mathcal P_\Gamma(a_+)$, so $P_\star\le P_++h^5+2\eta$ by \Cref{lem:comparison}. Conversely, $a_+<\theta_\star+2h$, so \eqref{eq:shift}, \eqref{eq:outer}, and $\eta\le b_0h$ give
\[
 \cost_\rho(P_+,b)\le b\,a_++\eta+3b\Delta\le b\,(\theta_\star+9h)\qquad\text{for all }b_0\le b\le H.
\]
For $b\le b_0$, the same bound follows from \eqref{eq:small-b}. By \Cref{lem:domination}, $P_+\le P_\star+9h/\beta_\star$. Since $\beta_\star\ge4\sigma$, the two profiles differ by at most $10^4h$ everywhere.

First, let $1-x\le H$. We bisect the interval $[0,1]$ for the value $P_+(1-x)$, where each step decides whether there is a candidate that satisfies the tightened inequalities and has $P_+(1-x)$ in the left half. All these candidates approximate $P_\star(1-x)$, so we obtain an approximation of $P_\star(1-x)$, and hence of $W_\star(x)=\rho-P_\star(1-x)$. Next, let $1-x>H$. As we observed after \Cref{lem:existence}, we can use the last two cases of \eqref{eq:extension}, which simplify to
\[
 W_\star(x)=(x-\lambda_\star)_++x\,\bigl(1-\theta_\star-\log\max\{x,\lambda_\star\}\bigr),\qquad\text{where }\lambda_\star=1-\rho .
\]
We compute $\theta_\star$ from $P_\star(H)$. Since $\lambda_\star$ and $1-H$ are bounded away from zero, the result is Lipschitz in the approximated quantities, so it suffices to compute them with a constant number of additional bits. The logarithms can be evaluated by their power series.
\end{proof}

\paragraph{A faster online algorithm.} We can use \Cref{lem:pointwise} to speed up the computation in \Cref{lem:sampler}. Let $\delta=\varepsilon/50$, and approximate $W_\star$ at each multiple of $\delta$ to within $\delta^2/8$, using the exact value $0$ at $0$. Clip the difference quotients of consecutive values to $[0,1]$, and replace each of them by the minimum of all difference quotients up to it. Since the corresponding difference quotients of $W_\star$ are nonincreasing and in $[0,1]$, each resulting slope is within $\delta/4$ of the true one. Hence, these slopes define a price function on the grid whose linear interpolation differs from $W_\star$ by at most $\delta/4+2\delta<\varepsilon$ everywhere. This takes only $\varepsilon^{-1}\operatorname{polylog}(1/\varepsilon)$ bit operations. In \Cref{alg:main}, the time to compute the price functions then becomes negligible compared to the bound for computing the allocations.

\section{Randomized Integral Matching}\label{sec:integral}

In this section, we prove \Cref{thm:integral}. Both algorithms assign an independent rank, uniform in $[0,1]$, to each vertex upon arrival, and match vertices only at deadlines. When a vertex $u$ is matched at its deadline to a neighbor $v$, we call $u$ \emph{active} and $v$ \emph{passive}. In the analysis, we split the unit gained from each match between the vertices. If the expected gains of the two endpoints of every fixed edge sum to at least $\gamma$, then summing over the edges of a maximum matching shows that the algorithm is $\gamma$-competitive. This is the gain-sharing argument of \citet{DJK13}, which \citet{HKTWWZ20} extended to the fully online model.

\subsection{Bipartite Graphs}\label{sec:bip}

Suppose that two neighbors of a departing vertex have each been matched with probability one half. The first one may have been matched exactly when its rank was below one half, while the second one may have been matched independently of its rank. In Balanced Ranking~\citep{HTWZ20}, the price of a vertex is the sum of a function of its rank and a function of the probability that it is matched by the end of the current step. If this probability is the same for the two neighbors, then so are their price functions. Our algorithm differs in two ways. First, the price function of a vertex depends on the entire distribution of the ranks at which it has been matched. Second, we discount the prices of the neighbors that will have the smallest expected gain from passive matches after the step. In \Cref{sec:bip-gain}, we explain where these discounts come from.

\subsubsection{The Bidding Rule}\label{sec:bip-rule}

\paragraph{Measures.} Let $Y_v$ be the rank of $v$. At any time, define the measure
\[
 \mu_v(E)=\Pr[Y_v\in E\text{ and }v\text{ has already been matched passively}]
\]
for Borel sets $E\subseteq[0,1]$. The probability is over a hypothetical run of the algorithm on the input so far, without conditioning on the ranks that the algorithm has actually drawn. In particular, $\mu_v$ is a deterministic function of the input so far. For a given step, we write $\mu_v^-$ and $\mu_v^+$ for the measures immediately before and after the step.

\paragraph{Profiles.} The algorithm is parameterized by $m$ continuous, strictly increasing price profiles $p_1,\ldots,p_m:[0,1]\to[0,1]$ and intercepts $a_1,\ldots,a_m$ with $\max_ia_i=0$. Let
\[
 P_i(x)=a_i+\int_0^xp_i(y)\dd y,\qquad F_i(\mu)=a_i+\int p_i\dd\mu,\qquad\Psi(\mu)=\max_iF_i(\mu).
\]
Thus, $P_i(x)$ is the value of $F_i$ for a vertex that has been matched passively exactly if its rank is below $x$. For a probability vector $\theta\in\mathbb R^m$, let $p_\theta=\sum_i\theta_ip_i$, $P_\theta=\sum_i\theta_iP_i$, and $F_\theta=\sum_i\theta_iF_i$. More generally, for an affine combination $A$ of $P_1,\ldots,P_m$, let $F_A$ be the same affine combination of $F_1,\ldots,F_m$, i.e.,
\[
 F_A(\mu)=A(0)+\int A'\dd\mu .
\]

\paragraph{The bids.} Consider the deadline of a vertex $u$. We call the live neighbors of $u$ its \emph{candidates}, regardless of whether they have already been matched. If $u$ has a candidate, we choose a probability vector $\lambda$ on the candidates and a probability vector $\theta_j\in\mathbb R^m$ for each candidate $j$. The \emph{bid} of $j$ is
\[
 (1-\lambda_j)\,p_{\theta_j}(Y_j).
\]
We call $\lambda_j$ the \emph{discount} of $j$. If $u$ is unmatched, we match it to the unmatched candidate with the lowest bid, if there is one. We require that, for all candidates $j$ and all $1\le i\le m$,
\begin{equation}\label{eq:bid-support}
 \lambda_j>0\implies\Psi(\mu_j^+)=\min_v\Psi(\mu_v^+)\qquad\text{and}\qquad\theta_{j,i}>0\implies F_i(\mu_j^+)=\Psi(\mu_j^+),
\end{equation}
where $v$ ranges over the candidates. The measures after the step depend on all the chosen vectors, so \eqref{eq:bid-support} is a fixed point condition.

\paragraph{Existence.} Such vectors exist. For any choice of the vectors, at most one bid is identically zero, and all other bids are strictly increasing functions of independent uniform ranks. Hence, ties have probability zero. For almost all ranks, the decision is therefore locally constant in the vectors, and $F_i(\mu_j^+)$ is continuous in the vectors by bounded convergence. The correspondence that maps a choice of vectors to all choices that are supported on the minimizing candidates and maximizing indices in \eqref{eq:bid-support} has nonempty, compact, and convex values and a closed graph, so Kakutani's theorem yields a fixed point. The set of solutions is compact, and we use the lexicographically smallest one, so the bid functions are a deterministic function of the input so far.

We do not bound the running time of this algorithm. The rule is computable, however, since our profiles are piecewise linear with rational values. Up to null sets, the ranks that lead to a given history form a finite union of polytopes, which are defined by inequalities whose coefficients are polynomials in the vectors. We can divide the space of vectors into finitely many semialgebraic sets, on each of which these polytopes have triangulations with the same combinatorial structure. Integrating the prices over the simplices shows that \eqref{eq:bid-support} is a semialgebraic condition. By induction over the steps, quantifier elimination finds the lexicographically smallest solution, whose entries are algebraic numbers.

\subsubsection{Where the Discounts Come From}\label{sec:bip-gain}

\paragraph{Sharing the gains.} We assign the expected gain $\Psi(\mu_v)$ to each vertex $v$ for being matched passively. This gain is initially zero. In each step, it does not decrease, and it increases by at most the probability that $v$ is matched passively in this step, since all prices are in $[0,1]$. Let $M$ be the probability that $u$ is matched at its deadline. We assign the rest of the expected gain of this step, i.e., $M$ minus the total increase of $\Psi(\mu_j)$ over all candidates $j$, to $u$. This is nonnegative.

Fix an edge $uv$, where $u$ has the earlier deadline, so that $v$ is a candidate at the deadline of $u$. After this step, the expected gains of $u$ and $v$ sum to at least
\[
 Q=\Psi(\mu_u^-)+M-\sum_j\bigl(\Psi(\mu_j^+)-\Psi(\mu_j^-)\bigr)+\min_j\Psi(\mu_j^+),
\]
where $j$ ranges over the candidates. The gain of $v$ does not decrease later. It therefore suffices to show that $Q\ge0.58225$. Note that $Q$ does not depend on $v$.

\paragraph{The role of the discounts.} By \eqref{eq:bid-support}, we can replace the minimum in $Q$ by the average with weights $\lambda_j$, and $\Psi(\mu_j^+)$ by $F_{\theta_j}(\mu_j^+)$. The coefficient of $F_{\theta_j}(\mu_j^+)$ is then $-(1-\lambda_j)$, which is why we multiply the price of $j$ by $1-\lambda_j$. Let $J$ be the candidate that is matched to $u$ if there is a match. Since $F_{\theta_j}(\mu_j^+)-F_{\theta_j}(\mu_j^-)$ is the expected price of $j$ on the event that $J=j$, we get
\begin{equation}\label{eq:bid-gain}
\begin{aligned}
 Q={}&\Psi(\mu_u^-)+\sum_j\bigl(\Psi(\mu_j^-)-(1-\lambda_j)\,F_{\theta_j}(\mu_j^-)\bigr)\\
 &+\E\bigl[\mathbf 1_{\{u\text{ is matched}\}}\bigl(1-(1-\lambda_J)\,p_{\theta_J}(Y_J)\bigr)\bigr].
\end{aligned}
\end{equation}
Here and below, the event that $u$ is matched refers to a match at its deadline. The algorithm chooses the lowest bid, so it maximizes the expression inside the expectation for all ranks. We therefore obtain a lower bound on $Q$ if we keep all vectors and all previous matches, and let $u$ choose among its unmatched candidates in any other order. This does not affect whether $u$ is matched.

\paragraph{A certificate.} The following lemma provides such an order for the analysis. The function $U$ bounds the first term in \eqref{eq:bid-gain}, and $W$, multiplied by the discount $w=\lambda_v$ of a candidate $v$, bounds the summand of $v$. Moreover, $q$ replaces the bid in the comparison, and $k$ is an additional gain if $u$ is matched to $v$.

\begin{lemma}\label{lem:bip-cert}
There are $m=450$ profiles with intercepts as above such that for every $1\le i\le m$ and every $w\in(0,1]$, there exist a convex combination $U$ of $P_1,\ldots,P_m$, a function
\[
 W=P_i+\sum_jd_j\,(P_j-P_i)\qquad\text{with }d_j\ge0,\quad w\sum_jd_j\le1,\quad\text{and}\quad W'\ge0,
\]
and a nonnegative, continuous function $k$ on $[0,1]$ with the following properties. The function $q=(1-w)\,p_i+wk$ is nondecreasing with values in $[0,1]$. Moreover, let $C(h)=1-q(h)$ for $h<1$, $C(1)=0$, and
\[
 R(s,h)=\int_s^h\bigl(1-q(y)+k(y)\bigr)\dd y+(1-h+s)\,C(h).
\]
Then, for all $0\le t\le1$ and $0\le s\le h\le1$,
\begin{equation}\label{eq:bid-score}
 U(t)+W(s)+(1-t)\,R(s,h)\ge0.58225 .
\end{equation}
\end{lemma}

The proof is computer-assisted. In \Cref{app:bip}, we reduce the claim to finitely many inequalities, with an explicit bound on the rounding error, and verify them in exact arithmetic.

\paragraph{Splitting $Q$ into one term for each discounted candidate.} Consider a candidate $v$ with $\lambda_v>0$. Apply \Cref{lem:bip-cert} with $w=\lambda_v$ for each $i$ in the support of $\theta_v$, and let $U_v$, $W_v$, $k_v$, and $q_v$ be the averages of the resulting functions with weights $\theta_{v,i}$. The left-hand side of \eqref{eq:bid-score} is affine in $(U,W,k,q)$, so the inequality also holds for the averages. In particular, $q_v=(1-\lambda_v)\,p_{\theta_v}+\lambda_vk_v$. The function $(1-\lambda_v)P_{\theta_v}+\lambda_vW_v$ is a convex combination of $P_1,\ldots,P_m$, since $w\sum_jd_j\le1$ for each $i$. Hence,
\[
 \Psi(\mu_v^-)-(1-\lambda_v)\,F_{\theta_v}(\mu_v^-)\ge\lambda_v\,F_{W_v}(\mu_v^-).
\]
Similarly, $\Psi(\mu_u^-)\ge F_{U_v}(\mu_u^-)$. For a candidate $v$ with $\lambda_v=0$, the left-hand side above is nonnegative, and we let $q_v=p_{\theta_v}$ and $k_v=0$.

Let $0<\eta<1$. In the comparison, $u$ chooses its unmatched candidate $j$ with the smallest value of $(1-\eta)\,q_j(Y_j)+\eta Y_j$, where the second term ensures that this value is strictly increasing in $Y_j$. Let $J'$ be the chosen candidate if there is one, and let $A=1-q_{J'}(Y_{J'})$ if $u$ is matched and $A=0$ otherwise. For every candidate $j$, we have
\[
 1-(1-\lambda_j)\,p_{\theta_j}(y)=1-q_j(y)+\lambda_j\,k_j(y).
\]
Since the discounts sum to one, \eqref{eq:bid-gain} yields
\begin{equation}\label{eq:bid-average}
 Q\ge\sum_{v:\lambda_v>0}\lambda_v\Bigl(F_{U_v}(\mu_u^-)+F_{W_v}(\mu_v^-)+\E\bigl[A+\mathbf 1_{\{J'=v\}}\,k_v(Y_v)\bigr]\Bigr),
\end{equation}
where the indicator is zero if $u$ is not matched. It remains to bound the term for each $v$.

\subsubsection{Outcomes at One Edge}\label{sec:bip-edge}

Fix a candidate $v$ with $\lambda_v>0$, and write $U$, $W$, $k$, and $q$ for $U_v$, $W_v$, $k_v$, and $q_v$. Condition on all ranks except $Y_u$ and $Y_v$. We adapt the marginal ranks of \citet{HPTTWZ19}, which \citet{HTWZ20} used for Balanced Ranking, to the comparison above. We treat the bid functions of all previous steps as fixed, also when we consider the removal of $u$ or $v$. We ignore ties, which have probability zero.

\paragraph{Two thresholds.} Before its own deadline, a vertex affects the run only once it is chosen. Lowering its rank causes it to be chosen at the same step or earlier, since the run agrees with the run without the vertex up to this step. Hence, the ranks at which a vertex is matched passively before a given time form an interval that starts at zero. Let $t$ be the threshold for $u$ to be matched passively before its deadline when $v$ is removed, and let $s$ be the threshold for $v$ to be matched passively before the deadline of $u$ when $u$ is removed.

Adding a vertex on one side of the bipartition can only enlarge the set of unmatched live vertices on this side and can only shrink the set on the other side. This follows by induction over the deadlines. If a departing vertex is unmatched in both runs, then it either makes the same choice in both, or takes a vertex that is available only in the run in which it has more options. If it is unmatched in only one run, then its choice can only shrink the set on the opposite side in this run. In all cases, the inclusions are preserved.

Consequently, if $Y_u<t$, then $u$ is matched passively before its deadline, and if $Y_v<s$, then $v$ is matched passively before the deadline of $u$, regardless of the rank of the other endpoint. If $Y_u>t$ and $Y_v>s$, then both are still unmatched just before the deadline of $u$, since the first one to be chosen would also be chosen if the other one were removed. In this case, all previous decisions are the same as in the run without $u$ and $v$. Finally, for every $Y_v<s$, there is a threshold $z(Y_v)\ge t$ for $u$ to be matched passively before its deadline.

\paragraph{The third threshold.} In the run without $u$ and $v$, consider the best unmatched candidate of $u$ in the comparison. Let $h$ be the larger of $s$ and the threshold for $Y_v$ below which $u$ prefers $v$ to this candidate, where $h=1$ if there is no such candidate. If $h<1$, then this candidate $j$ satisfies $1-q_j(Y_j)\ge C(h)-2\eta$, since the comparison changes each price by at most $\eta$. By definition, $C(1)=0$, so we also have $A\ge C(h)-2\eta$ if there is no candidate. \Cref{tab:regions} summarizes the outcomes. In the case $Y_v<s$ and $Y_u>z(Y_v)$, the bound on $A$ holds because adding $v$ to the run without $u$ and $v$ preserves all unmatched vertices on its side, and adding $u$ does not affect any decision before its deadline.

\begin{table}[t]
\centering
\caption{Outcomes at the edge $uv$ in the comparison, given all other ranks.}\label{tab:regions}
\begin{tabular}{@{}lll@{}}
\toprule
& $u$ is matched passively if & Otherwise\\
\midrule
$Y_v<s$ & $Y_u<z(Y_v)$ & $v$ is matched passively, and $A\ge C(h)-2\eta$\\
$s<Y_v<h$ & $Y_u<t$ & $u$ is matched to $v$, and $A=1-q(Y_v)$\\
$h<Y_v$ & $Y_u<t$ & $A\ge C(h)-2\eta$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Adding up the gains.} We evaluate the term for $v$ in \eqref{eq:bid-average}, given all ranks except $Y_u$ and $Y_v$. Here, $F_U$ and $F_W$ contribute their intercepts and the integrals of $U'$ and $W'$ over the ranks at which $u$ and $v$, respectively, are matched passively before the step. Since $W'\ge0$, the contribution of $F_W$ is at least $W(s)$. The contribution of $F_U$ is $U(t)$ if $Y_v>s$ and $U(z(Y_v))$ if $Y_v<s$. For $A$ and $k$, \Cref{tab:regions} gives at least $(1-t)R(s,h)$, minus $(z(Y_v)-t)\,C(h)$ integrated over $Y_v<s$, and minus $2\eta$. If $s>0$, the term for $v$ is therefore at least the average over $z=z(Y_v)$, for $Y_v$ uniform in $[0,s]$, of
\[
 (1-s)\,U(t)+s\,U(z)+W(s)+(1-t)\,R(s,h)-s\,(z-t)\,C(h)-2\eta .
\]
If $s=0$, this holds with $z=t$. Since $q(y)\le q(h)$ for $y\le h$ and $k\ge0$, we have
\[
 R(s,h)-C(h)=\int_s^h\bigl(1-C(h)-q(y)+k(y)\bigr)\dd y\ge0 .
\]
Hence, we can replace $C(h)$ by $R(s,h)$ in the subtracted term. The result, without the term $2\eta$, is a weighted average of the left-hand side of \eqref{eq:bid-score} at $t$ and at $z$, with weights $1-s$ and $s$, so it is at least $0.58225$.

Taking the expectation over all other ranks and averaging over $v$ in \eqref{eq:bid-average}, we get $Q\ge0.58225-2\eta$ for every $0<\eta<1$, and hence $Q\ge0.58225$. This proves the first part of \Cref{thm:integral}.

\subsection{General Graphs}\label{sec:general}

In this subsection, we show that FRanking is $0.55029046$-competitive on general graphs. Recall that this algorithm assigns an independent uniform rank to each vertex and matches each unmatched vertex at its deadline to its unmatched live neighbor of minimum rank, if there is one. Since every neighbor arrives before the deadline, processing the vertices of the full graph in the order of their deadlines gives the same matching. We ignore ties, which have probability zero.

On general graphs, inserting a vertex can cause another vertex to lose its match, even a passive one. To handle this, \citet{HKTWWZ20} let an active vertex compensate a \emph{victim}, and \citet{DRSY26} introduced the notion of a \emph{backup} in their analysis of Ranking. \citet{DY26} combine and generalize the two notions. We use their compensation rule and improve the analysis in two ways. First, their analysis averages over the rank of $u$ and over the rank of its first choice, but takes a worst case over the interval of ranks of the first choice and over the backup separately for each rank of $u$. We show that the parameters $t$, $s$, $z_0$, and $b$ defined below, as well as the existence of a backup, are common to all ranks of $u$ and of its first choice, and average over both ranks before taking a worst case over them. Second, we use the second choice of $u$ to limit the loss when a passive match is disrupted.

\subsubsection{Gains and Known Bounds}\label{sec:gen-known}

\paragraph{Gains.} We use two nonnegative and nondecreasing functions $g$ and $h$ on $[0,1]$, where $h(0)=0$. When an active vertex is matched to a passive vertex of rank $z$, the passive vertex receives $g(z)$ and the active vertex receives $1-g(z)$. If removing the active vertex would cause an unmatched vertex to become matched, then this vertex is unique, and we call it the \emph{victim} of the active vertex. In this case, the active vertex transfers $h(z)$ to its victim. Let $\ell(z)=1-g(z)-h(z)$ and $\bar G(s)=\int_0^sg(y)\dd y$. We assume that $\min\{g(0),\ell(1)\}\ge h(1)$, so every matched vertex keeps at least $h(1)$. The total gain equals the size of the matching.

Fix an edge $uv$, where $u$ has the earlier deadline, and let $x$ and $y$ be the ranks of $u$ and $v$.

\paragraph{When $u$ is passive without $v$.} Fix all ranks except $y$, and suppose that $u$ is matched passively in the run without $v$. \citet{DY26} show that the expected sum of the gains of $u$ and $v$ over the choice of $y$ is at least
\begin{align*}
 \Pi(x)=\min\Bigl\{&g(x),\ \inf_{r}\bigl\{\bar G(r)+(1-r)(h(r)+g(x))\bigr\},\\
 &\inf_{b,r}\bigl\{\bar G(r)+(b-r)_+h(r)+r\,\ell(b)+(1-r)g(x)\bigr\}\Bigr\},
\end{align*}
where $b$ and $r$ range over $[0,1]$. If $u$ is unmatched in the run without $v$, they show a lower bound of $\bar G(1)$.

\paragraph{Alternating paths.} We also use the following facts of \citet{DY26} about the insertion of $v$. Suppose that $u$ is active in the run without $v$. Its \emph{backup} is the unmatched neighbor that it would choose at its deadline if its actual choice were absent. The runs with and without $v$ differ along an alternating path that starts at $v$.
\begin{enumerate}
\item[(a)] If inserting $v$ makes $u$ worse off, then $u$ is matched to its backup if it has one.
\item[(b)] Suppose that $u$ becomes unmatched, and let $w$ be its match without $v$. Then, $w$ immediately precedes $u$ on the path, and the vertex before $w$ is active, is matched to $w$, and has $u$ as its victim.
\item[(c)] Suppose that inserting $v$ at a rank just below $r$ makes $u$ worse off, but inserting it just above $r$ does not. Then, the first vertex after $v$ on the path is active in the run without $v$, and its passive partner has rank $r$. If $v$ is inserted at a higher rank and is unmatched, but is preferred by $u$ to its backup if it has one, then $v$ is the victim of this active vertex.
\end{enumerate}

\subsubsection{When \texorpdfstring{$u$}{u} Is Active without \texorpdfstring{$v$}{v}}

Suppose that $u$ is matched actively to a vertex $w$ of rank $z$ in the run without $v$. Let $b$ be the rank of its backup, and let $b=1$ if there is no backup. Let $s$ be the threshold such that, when $v$ is inserted, it is matched before the deadline of $u$ if and only if $y<s$. This is the largest rank chosen by a neighbor of $v$ that departs unmatched before $u$ in the run without $v$, where we use $1$ if this neighbor finds no match and $s=0$ if there is no such neighbor. Let
\[
 k=\max\{s,z\},\qquad\sigma=\min\{g(x),\ell(z)\},\qquad\sigma'=\begin{cases}\min\{g(x),\ell(b)\}&\text{if there is a backup},\\h(z)&\text{otherwise}.\end{cases}
\]
Our assumptions on $g$ and $h$ imply $\sigma\ge\sigma'$.

\begin{lemma}\label{lem:active}
The expected sum of the gains of $u$ and $v$ over the choice of $y$ is at least
\begin{equation}\label{eq:E1}
\begin{aligned}
 \Theta(x,z,b,s)={}&\bar G(s)+\int_s^k(1-h(y))\dd y+(1-k)\ell(z)\\
 &+\inf_{0\le r\le s}\bigl\{(s-r)\sigma+r\sigma'+(b-k)_+h(r)\bigr\}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Let $r$ be the supremum of the ranks $y$ for which inserting $v$ makes $u$ worse off, or zero if there are none. If $y>s$, then the run before the deadline of $u$ does not change. In this case, $u$ is matched to $v$ if $s<y<z$, and the joint gain is at least $1-h(y)$ after a possible transfer. If $y>k$, then $u$ still chooses $w$ and keeps at least $\ell(z)$. In particular, $r\le s$.

If $y<s$, then $v$ is passive and gains $g(y)$. If in addition $y>r$, then $u$ is not worse off, so it is passive, or it is active and its choice has rank at most $z$. In both cases, it gains at least $\sigma$. If $y<r$, then $u$ gains at least $\sigma'$: this is clear if it is not worse off. If it is worse off and has a backup, it is matched to the backup by fact (a). If it is worse off and has no backup, then it is either matched, and keeps at least $h(1)\ge h(z)$, or it is unmatched and receives $h(z)$ by fact (b).

Finally, we show that $v$ gains at least $h(r)$ if $k<y<b$. This is clear if $v$ is matched or $r=0$. Otherwise, $v$ is unmatched and is preferred by $u$ to its backup, and fact (c) shows that it is the victim of an active vertex whose partner has rank $r$, so it receives $h(r)$. Here, an unmatched $v$ does not change the other matches. This active vertex precedes $u$ on the path, so the transfer does not affect our bound for $u$. Summing the contributions and taking the infimum over $r$ gives the claim.
\end{proof}

\subsubsection{Averaging over the First Choice}

We would like to average \eqref{eq:E1} over both $x$ and $z$ before we take the worst case over the remaining parameters. This is possible because, given the identity of the first choice of $u$, the parameters $s$ and $b$ and the existence of a backup depend neither on its rank nor on the rank of $u$.

Run the algorithm without $u$ and $v$ until just before the deadline of $u$. We call this the \emph{base run}. Let $t$ be the threshold such that inserting $u$ alone makes it passive before its deadline if and only if $x<t$. If $x>t$, inserting $u$ does not change the run before its deadline.

If the base run leaves no unmatched live neighbor of $u$, then $u$ is unmatched for $x>t$ in the run without $v$, so the expected gain is at least
\begin{equation}\label{eq:no-choice}
 \int_0^t\Pi(x)\dd x+(1-t)\bar G(1).
\end{equation}

Otherwise, let $w$ be the unmatched live neighbor of $u$ with minimum rank in the base run. We condition on the identity of $w$ and on all ranks except those of $u$, $v$, and $w$. If $w$ is also removed from the base run, then there is a threshold $z_0$ such that $w$ stays unmatched when it is inserted at a rank above $z_0$, and then it does not affect any earlier choice. Let $b$ be the minimum rank of the other unmatched live neighbors of $u$, or $b=1$ if there are none. Then, $w$ is the first choice of $u$ exactly if $z_0<z<b$. Given this event, $z$ is uniform on $(z_0,b)$ and independent of $x$ and $y$, since the event is defined without $u$ and $v$. Moreover, $t$, $s$, and $b$ depend only on the earlier choices, which are the same for all $z$ in this interval. For $x>t$, adding $u$ does not change these choices, so $s$ is also the threshold in \Cref{lem:active}. We conclude that the expected gain of $u$ and $v$ is at least
\begin{equation}\label{eq:E2}
 \int_0^t\Pi(x)\dd x+\frac1{b-z_0}\int_{z_0}^b\int_t^1\Theta(x,z,b,s)\dd x\dd z
\end{equation}
for some $0\le t,s\le1$ and $0\le z_0<b\le1$, with or without a backup, where $b=1$ if there is no backup. This argument makes no independence assumption about the ranks of the two lowest unmatched neighbors, since we reveal $w$ before its rank.

\subsubsection{When a Passive Match Is Lost}

We improve the first term of \eqref{eq:E2} under the same conditioning. Let
\[
 f=\begin{cases}\ell(b)&\text{if there is a backup},\\h(z)&\text{otherwise},\end{cases}\qquad\Xi(x,z,b,s)=g(x)-\int_0^s\bigl(g(x)-g(y)-f\bigr)_+\dd y .
\]

\begin{lemma}\label{lem:passive}
For each $x<t$, the expected sum of the gains of $u$ and $v$ over the choice of $y$ is at least $\Xi(x,z,b,s)$.
\end{lemma}
\begin{proof}
If $u$ is passive in the run with both $u$ and $v$, it gains $g(x)$. Suppose that it is not. Then, removing $u$ does not change this run before the deadline of $u$. In this case, $v$ must have been matched passively before the deadline of $u$. Otherwise, removing both vertices would not change the run either, and inserting $u$ alone would not make it passive, contradicting $x<t$. Hence, $y\le s$, and $v$ gains $g(y)$. We show that $u$ gains at least $f$. The claim then follows by integrating the smaller of $g(x)$ and $g(y)+f$ over $y\le s$, and $g(x)$ over $y>s$.

Compare the base run with the run in which only $v$ is inserted. At all times, the sets of unmatched live vertices in the two runs differ by at most one vertex. Initially, only $v$ differs. If a vertex departs that is unmatched in both runs and makes different choices, then one of its choices is the extra vertex of the larger set, and its choice in the other run becomes the new difference. If the departing vertex is unmatched in only one run, it is itself the difference, and it can take one vertex that is common to both sets, which becomes the new difference.

If $u$ has two unmatched neighbors at its deadline in the base run, then at least one of the two of lowest rank remains in the other run. Hence, $u$ is matched actively to a vertex of rank at most $b$, and keeps at least $\ell(b)$. If it has only the neighbor $w$, and $u$ is matched, then it keeps at least $h(1)\ge h(z)$. It remains to consider the case that $u$ is unmatched. Then, an earlier departing vertex $a$ took $w$ in the actual run. This happened after the first difference between the runs, which occurred when $v$ was matched, since $w$ remains unmatched in the base run. Immediately after this step, the only difference between the two runs, ignoring $u$, is that $w$ is missing. If we remove $a$ from the actual run, no earlier decision changes, since $a$ was unmatched until its deadline, and $w$ is available again. The run then follows the base run until $u$ is chosen or departs, and at its deadline, $w$ is available. Hence, removing $a$ causes $u$ to be matched, so $u$ is the victim of $a$ and receives $h(z)$.
\end{proof}

Averaging over $z$, we obtain the final lower bound on the expected gain of $u$ and $v$ if the base run leaves a choice for $u$:
\begin{equation}\label{eq:E3}
 \frac1{b-z_0}\int_{z_0}^b\left(\int_0^t\max\{\Pi(x),\Xi(x,z,b,s)\}\dd x+\int_t^1\Theta(x,z,b,s)\dd x\right)\dd z .
\end{equation}

\begin{lemma}\label{lem:gen-cert}
There are functions $g$ and $h$ as above such that \eqref{eq:no-choice} exceeds $0.55029046$ for all $t$, and \eqref{eq:E3} exceeds $0.55029046$ for all $0\le t,s\le1$ and $0\le z_0<b\le1$, with or without a backup.
\end{lemma}

We use step functions on $400$ intervals. In \Cref{app:general}, we reduce the claim to finitely many inequalities and verify them in exact arithmetic. This completes the proof of \Cref{thm:integral}. \hfill$\square$

\section{Integral versus Fractional Matching on Small Graphs}\label{sec:small}

We do not know whether the optimal ratios for bipartite integral matching and for fractional matching are different. In this section, we show that the two problems are not equivalent when the number of vertices is bounded. For $N\ge2$, let $I_N$ and $F_N$ be the optimal competitive ratios for randomized integral and fractional matching, respectively, over all inputs with at most $N$ vertices whose graph is bipartite.

\begin{theorem}\label{thm:small}
For every $8\le N\le13$, on bipartite graphs with at most $N$ vertices, the optimal competitive ratio for randomized integral matching is strictly smaller than the optimal competitive ratio for fractional matching.
\end{theorem}

\Cref{tab:small} shows the values and bounds that we prove. For $N\le7$, the two ratios are equal. For the classical one-sided problem, \citet{Fei18} determined the exact optimal fractional values for every size and observed that the optimal integral and fractional values differ. \Cref{thm:small} establishes such a separation for the fully online problem. Isolated vertices do not affect the problem, so the same values apply to inputs with exactly $N$ vertices, and hence also when $N$ is known.

\begin{table}[t]
\centering
\caption{The optimal ratios $I_N$ and $F_N$ on bipartite graphs with at most $N$ vertices.}\label{tab:small}
\begin{tabular}{@{}lccc@{}}\toprule
$N$ & Integral $I_N$ & Fractional $F_N$ & Difference $F_N-I_N$\\
\midrule
$2,3$ & $1$ & $1$ & $0$\\
$4,5$ & $3/4$ & $3/4$ & $0$\\
$6,7$ & $13/18$ & $13/18$ & $0$\\
$8,9$ & $67/96$ & $17/24$ & $1/96$\\
$10,11$ & $\le137/200$ & $103/150$ & $\ge1/600$\\
$12,13$ & $\le2921/4320$ & $\ge487/720$ & $\ge1/4320$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Upper Bounds}\label{sec:small-upper}

All upper bounds come from the classical hard distribution for one-sided online bipartite matching~\citep{KVV90,Fei18}. Let $m=\lfloor N/2\rfloor$. Start with $m$ \emph{targets} on one side. Then, $m$ \emph{requests} arrive one at a time on the other side. Each request is connected to all remaining targets and expires immediately. After each request, a uniformly random remaining target expires. The offline optimum is $m$, since each request can be matched to the target that expires after it.

Let $R_m(j)$ be the maximum expected number of integral matches if exactly $j$ of the $m$ targets are initially unmatched. It is optimal to match whenever possible, since skipping a match can save at most one later match. After a match, the next expiring target is unmatched with probability $(j-1)/m$. Hence, $R_m(0)=0$, $R_m(1)=1$, and for $j\ge2$,
\begin{equation}\label{eq:F1}
 R_m(j)=1+R_{m-1}(j-1)-\frac{j-1}m\bigl(R_{m-1}(j-1)-R_{m-1}(j-2)\bigr).
\end{equation}
The values $R_m(m)$ for $m=1,\ldots,6$ are $1$, $3/2$, $13/6$, $67/24$, $137/40$, and $2921/720$. Dividing by $m$ gives the upper bounds on $I_N$.

For a fractional algorithm, let $x_i\le1$ be the expected weight assigned at request $i$. Since targets expire uniformly at random, the expected remaining capacity of the live targets after $k$ requests and expirations is $(m-k)\bigl(1-\sum_{i\le k}\frac{x_i}{m-i+1}\bigr)$. The total expected weight is at most this capacity plus $\sum_{i\le k}x_i$. Every coefficient of $x_i$ in the sum is nonnegative, so the total is at most
\begin{equation}\label{eq:F-upper}
 k+(m-k)\left(1-\sum_{i=1}^k\frac1{m-i+1}\right)\qquad\text{for every }0\le k\le m.
\end{equation}
For $m=4$ and $k=2$, this is $17/6$. For $m=5$ and $k=3$, it is $103/30$. For $m\le3$ and $k=m-1$, it equals $R_m(m)$. Dividing by $m$ gives the upper bounds on $F_N$.

\subsection{Algorithms and Lower Bounds}\label{sec:small-lower}

For $N\le9$, we use two explicit algorithms, which modify FRanking and Water-filling at a single deadline, and we verify their ratios by enumerating all bipartite graphs and all orders of deadlines up to symmetry. For $10\le N\le13$, enumerating all graphs is impractical. We instead analyze Water-filling through a recursion that keeps track of only the remaining capacities and the number of remaining edges of a fixed maximum matching. For $N\in\{12,13\}$, this recursion for unmodified Water-filling is not sufficient, and we again adjust the algorithm at a single deadline, based on edges that have already been revealed.

All our algorithms only match at deadlines. We call the deadline of a vertex \emph{active} if the vertex has at least one neighbor with a later deadline, regardless of the current matching. We also refer to the vertex itself as the active vertex. All neighbors of a vertex have arrived by its deadline, so the two algorithms for $N\le9$ depend only on the graph and the order of the deadlines, not on the arrival times.

\subsubsection{At Most Nine Vertices}\label{sec:small-nine}

Let $u$ be the first active vertex, and let $S$ be the set of its neighbors with later deadlines. Let $v$ be the second active vertex, and let $T$ be the corresponding set for $v$. Our algorithms deviate from a standard algorithm only at the second active deadline, and only if $v\in S$. In this case, $S\setminus\{v\}$ and $T$ are on opposite sides of the bipartition, and all edges between them have been revealed when $v$ departs. Indeed, a vertex of $S$ that has already expired has no neighbor in $T$, since its deadline would have been active.

\paragraph{Integral algorithm.} Use FRanking, with the following exception. If $|S|=3$ and $v\in S$, then at the deadline of $v$, choose among the unmatched vertices $w\in T$ one that minimizes the number of unmatched live neighbors of $w$ in $S\setminus\{v\}$, and break ties by the smallest rank. As usual, do nothing if $v$ is already matched or no vertex in $T$ is unmatched. The motivation is as follows. If $v$ is unmatched, then the first match used one of the two other vertices in $S$. If a vertex $w\in T$ is the only available neighbor of the last vertex in $S$, then using $w$ now can destroy a later match, so we prefer a vertex without this conflict.

\paragraph{Fractional algorithm.} Use Water-filling: at the deadline of a vertex with remaining capacity $f$ whose live neighbors have remaining capacities $c_j$, assign a total weight of $\min\{f,\sum_jc_j\}$ such that the new capacities are $\min\{c_j,\theta\}$ for a common threshold $\theta$. There are two exceptions, both for $v\in S$. In this case, the remaining capacity of $v$ is $1-1/|S|$, and all vertices in $T$ have capacity one. For $w'\in S\setminus\{v\}$, let $B_{w'}$ be the set of its neighbors in $T$.
\begin{itemize}
\item If $|S|=|T|=3$, and one of the two sets $B_{w'}$ is a pair $\{w_1,w_2\}$ while the other is a proper subset of it, assign $1/3$ to the third vertex in $T$, and $1/6$ to each of $w_1$ and $w_2$.
\item If $|S|=4$ and $|T|=2$, and for some $w\in T$ the three sets $B_{w'}$ are $\varnothing,\{w\},\{w\}$ or $\varnothing,\{w\},T$ in some order, assign $1/3$ to $w$ and $5/12$ to the other vertex in $T$.
\end{itemize}
The assigned totals of $2/3$ and $3/4$ equal the remaining capacity of $v$.

\paragraph{Enumeration.} The program \texttt{check\_horizons.cpp} computes the exact expected weight of both algorithms for every bipartite graph with nine vertices and every order of deadlines, up to symmetry. Isolated vertices do not affect the algorithms, so this covers all smaller graphs. A graph is represented by the list of neighborhoods of the vertices on the larger side, as subsets of the smaller side. We generate all nondecreasing lists and keep those that are lexicographically minimal under permutations of the smaller side followed by sorting. For the order of deadlines, we try every remaining vertex with an edge to another remaining vertex. The other vertices do not affect later decisions. Among the remaining vertices on the same side with identical neighborhoods, it suffices to try one. \Cref{tab:enumeration} shows the number of cases.

\begin{table}[t]
\centering
\caption{Number of graphs and orders of deadlines after symmetry reductions.}\label{tab:enumeration}
\begin{tabular}{@{}lrr@{}}
\toprule
Sizes of the two sides & Graphs & Orders of deadlines\\
\midrule
$1+8$ & 9 & 45\\
$2+7$ & 70 & 27,508\\
$3+6$ & 386 & 2,419,711\\
$4+5$ & 1,053 & 21,379,833\\
\bottomrule
\end{tabular}
\end{table}

For the integral algorithm, only the relative order of the ranks on each side matters. We start with the Cartesian product of all orders on the two sides. Given the set of unmatched vertices, we partition the orders on one side by the vertex that is chosen, while the orders on the other side remain unchanged. Hence, each case is again a Cartesian product, whose weight is the product of the numbers of orders. For the fractional algorithm, let $a$ and $b$ be the sizes of the two sides, and let $\Lambda_j=\operatorname{lcm}(1,\ldots,j)$. All capacities are multiples of $1/(12\Lambda_b^a\Lambda_a^b)$, since each step of Water-filling divides by an integer that is at most the size of the opposite side, and the factor $12$ accounts for the exceptions. The program checks that no division leaves a remainder.

For graphs whose maximum matching has size $1$, $2$, $3$, and $4$, the minimum expected weight of the integral algorithm is $1$, $3/2$, $13/6$, and $67/24$, and the minimum weight of the fractional algorithm is $1$, $3/2$, $13/6$, and $17/6$. Dividing by the size of the matching and minimizing over all sizes up to $\lfloor N/2\rfloor$ gives the values in \Cref{tab:small} for $N\le9$.

\subsubsection{A Recursion for Water-Filling}\label{sec:small-wf}

\begin{lemma}\label{lem:wf-monotone}
Fix the remaining graph and the order of deadlines. The total weight that Water-filling assigns in the future is nondecreasing and $1$-Lipschitz in each remaining capacity.
\end{lemma}
\begin{proof}
We use backward induction over the deadlines. Raising the capacity of the active vertex by some amount increases the current weight by some $z$ that is at most this amount, and decreases the remaining capacities of the neighbors by a total of $z$. By the Lipschitz property in the induction hypothesis, the future weight decreases by at most $z$, and by monotonicity, it does not increase. Raising the capacity of a neighbor by $a$ increases the current weight by some $z\in[0,a]$, and increases the remaining capacities, coordinatewise, by a total of $a-z$, since the threshold cannot decrease. The induction hypothesis gives the claim. Raising any other capacity does not affect the current step.
\end{proof}

In particular, removing a vertex, which is equivalent to setting its capacity to zero, cannot increase the total weight.

\paragraph{The recursion.} Fix a maximum matching, and suppose that $k$ of its edges have both endpoints remaining. By \Cref{lem:wf-monotone}, removing all other vertices gives a lower bound. For two lists $A$ and $B$ of $k$ remaining capacities, let $\mathcal L(A,B)$ be the following lower bound on the future weight, with $\mathcal L(\varnothing,\varnothing)=0$. Consider both choices $(U,V)\in\{(A,B),(B,A)\}$ for the side of the next active vertex, each index $i$ in $U$ for this vertex, and each nonempty set $S$ of indices in $V$ for its neighbors. Let $p$ be the weight that Water-filling assigns, and let $V'$ be the updated list. Then, $\mathcal L(A,B)$ is the minimum over all these choices of
\begin{equation}\label{eq:F2}
 p+\mathcal L(U\setminus i,V'\setminus j)\qquad\text{over }j\in S,
\end{equation}
where $\setminus$ removes an entry. This is a valid lower bound because the active vertex has a partner $j\in S$ in the fixed matching, which we can remove after the step. The verifier sorts the lists, removes the largest updated capacity in $S$, which yields a coordinatewise lower bound for every possible partner, and rounds all capacities down. For $k=1,\ldots,6$ and unit capacities, it obtains the lower bounds
\[
 1,\qquad3/2,\qquad13/6,\qquad25/9,\qquad103/30,\qquad437/108 .
\]
For $N\in\{10,11\}$, the minimum ratio is $103/150$, which matches the upper bound in \Cref{sec:small-upper}.

\subsubsection{Twelve and Thirteen Vertices}\label{sec:small-thirteen}

For $k=6$, the lower bound $437/108$ is smaller than the upper bound $2921/720$ for integral matching, so we modify Water-filling at one deadline.

\paragraph{The algorithm.} Let $D$ be the set of neighbors of the first active vertex with later deadlines. Use Water-filling, except possibly in one of the following two situations.
\begin{itemize}
\item If $|D|=3$, let $S=D$, and consider the second active deadline.
\item If $|D|=5$, and the set $S$ of neighbors of the second active vertex with later deadlines is a subset of $D$ of size four, consider the third active deadline.
\end{itemize}
Suppose that the active vertex $v$ at the deadline under consideration belongs to $S$ and has exactly four neighbors with later deadlines, and let $T$ be the set of these neighbors. If some vertex in $T$ has no neighbor in $S\setminus\{v\}$, let $w$ be the first such vertex in the order of arrival. Let $f$ be the remaining capacity of $v$, and assign
\[
 \frac f4+\frac1{20}\ \text{ to }w\qquad\text{and}\qquad\frac f4-\frac1{60}\ \text{ to each other vertex in }T .
\]
In all other cases, use Water-filling.

The total is $f$, which equals $2/3$ in the first situation and $11/20$ in the second. All vertices in $T$ still have capacity one, since the earlier active vertices assigned weight only to the side of $v$. All edges between $S$ and $T$ have been revealed, and a vertex in $S$ whose deadline was not active has no neighbor in $T$. Hence, the algorithm is well defined and does not need to know the bipartition.

\paragraph{Reduction to maximum matchings of size six.} The adjustment assigns the same total weight as Water-filling, and it lowers only one remaining capacity, by $1/20$. By \Cref{lem:wf-monotone}, the future weight decreases by at most $1/20$. For maximum matchings of size $k\le5$, the lower bounds of \Cref{sec:small-wf} minus $1/20$ are at least $\frac{487}{720}k$. Hence, it remains to consider $k=6$, and to show that the total weight is at least
\[
 \Omega=6\cdot\frac{487}{720}=\frac{487}{120}.
\]
We add isolated vertices so that the graph has $13$ vertices, and the two sides have sizes $6$ and $7$, where the first active vertex may be on either side.

\paragraph{The first deadline.} Fix a maximum matching that covers the first active vertex, which exists by exchanging one edge. The first active vertex assigns a total weight of one. Among the other five edges of the matching, at most $\min\{5,|D|-1\}$ endpoints on the opposite side have remaining capacity $1-1/|D|$, and all other capacities are one. For $|D|\notin\{3,5\}$, the recursion \eqref{eq:F2} with these capacities gives a total weight of at least $\Omega$.

\paragraph{The remaining cases.} For $|D|\in\{3,5\}$, the recursion is too weak, since it forgets which of the earlier vertices can still be adjacent to vertices in $T$. The program \texttt{check\_thirteen.cpp} searches over a relaxation of all possible sequences of active deadlines. It keeps every vertex, including vertices that have not arrived, until its active deadline. A vertex whose deadline is not active can be kept without any remaining edges. Allowing arbitrary sets of neighbors at later deadlines only enlarges the search space.

The search starts with $k=6$ matching edges whose endpoints are both undetermined. At each step, it tries every remaining vertex as the active vertex, and every nonempty subset of the opposite side as its neighbors. If the active vertex is not yet determined to be an endpoint of a matching edge, the search tries every undetermined neighbor as its partner, which decreases $k$ by one, and also the option that the active vertex is not covered by the matching, except at the first step. If the active vertex is already determined, only its allocation matters. A branch in which a side has fewer than $k$ undetermined vertices is impossible. For a lower bound on the future weight, we apply \eqref{eq:F2} to the $k$ smallest undetermined capacities on each side, and add the weight assigned so far. If the adjustment can still happen, we subtract an additional $1/20$. A branch ends when this lower bound is at least $\Omega$. The program performs two searches.
\begin{itemize}
\item \emph{No adjustment.} All steps use Water-filling. If the situation described in the algorithm occurs without an adjustment, then every vertex in $T$ must have a neighbor in $S\setminus\{v\}$. The search keeps track of these requirements, and rejects a branch in which a vertex of $T$ expires without such an edge. If $k=0$ and some requirement is still open, then the required edge connects two remaining vertices, and the branch is rejected if this is impossible. Such an edge contributes at least the smaller remaining capacity of its endpoints to the future weight, since one of the endpoints is exhausted at the first of their deadlines. The search uses the minimum over all possible required edges, for a single edge.
\item \emph{Adjustment.} The search considers only sequences that trigger the adjustment. At this step, it marks one vertex in $T$ as $w$, and forbids edges between $w$ and the remaining vertices of $S$. It tries all partners of $v$, including $w$. Before the choice of $w$, the four vertices of $T$ are interchangeable, so this covers every tie-breaking rule.
\end{itemize}
The only symmetry that the search uses is to interchange vertices with the same remaining capacity, status in the matching, and role with respect to $S$ and $T$. The relaxation does not distinguish between such vertices. Capacities are stored in units of $1/(6000\cdot60^6)$ and rounded down after divisions, which is valid by \Cref{lem:wf-monotone}. All steps up to an adjustment are exact, since their denominators divide this number.

The first search visits $190$ states, including $135$ in which $k=0$, and the second visits $20$ states. All branches end with a lower bound of at least $\Omega$. Therefore, $F_N\ge487/720$ for $N\in\{12,13\}$. Since $I_N\le2921/4320$ by \Cref{sec:small-upper}, we get $F_N-I_N\ge1/4320$, which completes the proof of \Cref{thm:small}. \hfill$\square$

\subsection{The Limit}\label{sec:small-limit}

Both $I_N$ and $F_N$ are nonincreasing in $N$. As $N\to\infty$, they converge to the optimal ratios for bipartite graphs without a bound on $N$. In particular, $F_N\to\rho$. To see this, consider algorithms that only match at deadlines, which is without loss of generality, since an algorithm can defer the decision about each edge until the first deadline of an endpoint. Represent a fractional algorithm by the weights that it assigns after each possible sequence of events, and an integral algorithm by the probability of each action given the events and its actions so far. The space of these functions is compact in the product topology, and each input imposes closed constraints on finitely many coordinates. Any finite set of inputs can be handled with a ratio of at least the infimum of the finite ratios, and compactness yields a single algorithm for all inputs. Since all ratios in \Cref{tab:small} exceed $\rho$, \Cref{thm:small} does not imply a strict gap in the limit.

\section{Open Question}\label{sec:open}

For fractional matching, the optimal ratio is the same on bipartite and general graphs. For integral matching, we do not know whether the two graph classes have the same optimal ratio, or whether either admits an online rounding of the fractional guarantee without loss.

\begin{open}
Let $I_\br$ and $I_\gen$ be the optimal competitive ratios for randomized integral matching on bipartite and general graphs, respectively. Is either inequality in $I_\gen\le I_\br\le\rho$ strict?
\end{open}

The double cover in \Cref{sec:model} can split the weight assigned to a vertex among several neighbors, so it does not give an integral algorithm. For the second inequality, \Cref{thm:small} gives a strict gap on small inputs. As \Cref{sec:small-limit} shows, that gap could vanish in the limit.

\bibliography{fully-online-matching}
\clearpage
\appendix

\section{Numerical Certificate for the Optimal Ratio}\label{app:digits}

We prove \eqref{eq:digits} using three prescribed budgets. We specify the profiles by two differential systems and verify their properties with interval arithmetic. The comparison argument in \Cref{sec:cert} applies with exact cap, line and tight pieces. We use the actual budget spacings and residuals to obtain a sharper bound than the general $2h$ estimate.

\subsection{The Three Profiles}

We retain the notation $d=P'$, $C$, $J$, $B$, $I$ and $E$ of \Cref{sec:structure}. In particular, for a continuously differentiable profile with $\lambda+P(b)>b$ and positive slope for $b>0$, \eqref{eq:cost-form} and \eqref{eq:dif} give, on its smooth pieces,
\begin{equation}\label{eq:deriv}
 E'=dI-B,\qquad E''=d'I-d^2J(P).
\end{equation}
Write $P_{\max}(b)=b+(1-b)\log(1-b)$ and $N_P(b)=P(b)+(1-b)d(b)$. We follow the cap from $0$ to $b_1$, a line to $b_2$, the tight equation to $T$, and the cap again from $T$ to $H$.

\paragraph{The initial cap and line.}
Use a parameter $\alpha$ for the slope of the affine segment. Start with $P=P_{\max}$ on $[0,b_1]$ where $b_1=1-e^{-\alpha}$, and then set $P(b)=\alpha b-\kappa$ with $\kappa=\alpha-b_1$. On the first segment, with $u=-\log(1-b)$,
\[
 C(b)=C_0(u)=\frac{1-e^{-u}-(1-\lambda)u}{1-u},\qquad
 C_0'(u)=\frac{\lambda-u e^{-u}}{(1-u)^2}.
\]
On the line $C$ is the constant $c=C_0(\alpha)$. We determine $r$ and $\beta$ by the following equations, where $p_2=C_0(r)$, $b_2=(p_2+\kappa)/\alpha$ and $a=\beta-\log\lambda$.
\begin{equation}\label{eq:init}
 \int_{p_2}^{c}(v+\kappa)J(v)\dd v=c,\qquad
 \beta=\alpha\int_{p_2}^{c}J(v)\dd v-\log(1+c/\lambda).
\end{equation}
Only the first segment determines $J$ in these integrals. The left side of the first equation is strictly decreasing in $r$. The line ends at $b_2$, where \eqref{eq:cost-form} and \eqref{eq:deriv} now give $E(b_2)=E'(b_2)=0$. At fixed $\Gamma$,
\begin{equation}\label{eq:monotone}
 \frac{\partial a}{\partial\alpha}
 =\frac{b_2-b_1}{b_2}I(b_2).
\end{equation}
To see this, differentiate $E(b_2)=0$. The terms in $b_2'$ and $c'$ vanish, $J$ at fixed $v<c$ is independent of $\alpha$, and $\partial_\alpha(\alpha b-\kappa)=b-b_1$.

Starting at $b_2$, continue by
\begin{equation}\label{eq:tight}
 P'=d,\qquad d'=\frac{d^3J(P)}{B}.
\end{equation}
Here and below, $B=a+\log(\lambda+C)$. Stop at the first $T>b_2$ with $N_P(T)=T$. On $[T,H]$ impose $N_P(b)=b$, giving
\begin{equation}\label{eq:tail}
 d(b)=d(T)+\log\frac{1-T}{1-b},\qquad P(b)=b-(1-b)d(b).
\end{equation}
The number to evaluate is
\begin{equation}\label{eq:R}
 R(\Gamma,\alpha)=a-\theta_T(P)=\beta-1+\log\frac{1-T}{\lambda}+d(T).
\end{equation}

\paragraph{Two differential systems.}

In \eqref{eq:tight}, $J(P)$ appears to require access to the entire earlier solution. We describe the required earlier part of the solution by a change of variables. First let $P(b)=p=C_0(u)$ and $w=1/d(b)$. Write $k=C_0'(u)$, $m=\lambda+p$, and $L=m+(m-b)/(w-1)=\lambda+C(b)$. For $r\le u\le\alpha$ solve
\begin{equation}\label{eq:ode1}
 b'=wk,\qquad w'=-\frac{k}{u m(\beta+\log(L/\lambda))},
 \qquad (b,w)(r)=(b_2,1/\alpha),
\end{equation}
where primes now refer to $u$. This uses $J(p)=1/(um)$. Save the pair $(b,w)(\alpha)$.

For the second system restart \eqref{eq:ode1} at $r$ and simultaneously solve for $(x,y)$ starting at that saved pair. Here $P(x)=L-\lambda=C(b)$ and $y=1/d(x)$. The initial values agree since $C(b_2)=c=C_0(\alpha)$. We have
\[
 \ell=L'=-\frac{(m-b)w'}{(w-1)^2},\qquad
 L_2=L+\frac{L-x}{y-1}.
\]
Because $J(L-\lambda)=w/L$, the two additional equations are
\begin{equation}\label{eq:ode2}
 x'=y\ell,\qquad y'=-\frac{\ell w}{L(\beta+\log(L_2/\lambda))}.
\end{equation}
Stop at the first zero of
\begin{equation}\label{eq:hit}
 D(u)=L-\lambda+(1-x)/y-x.
\end{equation}
Then $T=x$ and $d(T)=1/y$. The finite checks below show that the zero occurs before $\alpha$, so these two systems suffice.

\subsection{The Certificate}

Set
\begin{align*}
 \Gamma_0&=0.60638917768383928327775555082159851626633231816,\\
 \alpha_0&=0.02571781979615906659706290411,\quad h=10^{-21},\quad \eta=h^2 .
\end{align*}
Let $\mathcal B=[\Gamma_0,\Gamma_0+100\eta]\times[\alpha_0-2h,\alpha_0+2h]$.
Denote by $a_-,a_0,a_+$ the budgets at $\Gamma_0$ for $\alpha_0-h,\alpha_0,\alpha_0+h$, respectively. We check the following inequalities by interval arithmetic in \Cref{sec:verification}.

\begin{lemma}[Fixed inequalities]\label{lem:fixed}
Throughout $\mathcal B$ the following hold.
\begin{enumerate}
\item Equation~\eqref{eq:init} has its root in $(0.00175,0.0018)$, $0<b_1<b_2<0.05$, $0.0423<\beta<0.0426$, $0.97<a<0.98$, and $1/2<\partial_\alpha a<2$.
\item On the first and second systems, respectively, $w,y>1$, $b',x'>0$, $w',y'<0$, $m>b$, $L>x$ on the second system, and $L,L_2<1$ where used. The factors $\beta+\log(L/\lambda)$ and $\beta+\log(L_2/\lambda)$ are positive. The cap is strict throughout the first system and up to $u=0.024$ in the second. On $[0.024,0.0245]$, $D'>1$ and $D$ changes sign from negative to positive. Moreover,
\[
 0.3086<T<0.3087,\qquad 0.3942<d(T)<0.3944 .
\]
\item On the final segment $0<d<1$, $\lambda+P>b$, $C<\Gamma$, and
\begin{equation}\label{eq:tailineq}
 (1-b)d(b)^3\ge B(b)(\lambda+P(b))d(q),\qquad C(q)=P(b).
\end{equation}
\item For every $\Gamma$ in the box, the range of $a(\Gamma,\alpha)$ for $|\alpha-\alpha_0|\le 3h/2$ contains $[a_-,a_+]$. At $\Gamma_0$ the two consecutive budget spacings are positive and within a factor of two of each other. In units of $\eta$, the residuals at the three sample points lie in the following intervals.
\[
\begin{array}{c|ccc}
 \alpha&\alpha_0-h&\alpha_0&\alpha_0+h\\\hline
 R(\Gamma_0,\alpha)/\eta &(8,13)&(-4,-1)&(8,13)
\end{array}
\]
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:extreme}
At each point of $\mathcal B$ the constructed profile belongs to $\mathcal P_\Gamma(a)$ and dominates every member pointwise. In particular,
\[
 F_\Gamma(a(\Gamma,\alpha))=-R(\Gamma,\alpha).
\]
\end{lemma}
\begin{proof}
The first segment satisfies the cap with equality. On the line $N_P(b)=b_1$, so the cap is strict after $b_1$ until the next contact at $T$. The construction and \Cref{lem:fixed} give a continuous nondecreasing slope, with $d<1$ and $\lambda+P>b$ on the whole domain. In particular the formulae for $E$ apply.

We first prove $E\le0$. On the line $E''=-\alpha^2J(P)<0$, and the right endpoint has $E=E'=0$. Thus $E(b_1)<0$. On the first segment $E$ is convex. Indeed, with $0<u\le\alpha<0.026$,
\[
 C_0(u)\ge0.37u,\qquad
 P_{\max}(1-e^{-u})=\int_0^u t e^{-t}\dd t\in[e^{-u}u^2/2,u^2/2].
\]
The first inequality follows from $1-e^{-u}\ge u-u^2/2$. For $v=C_0(t)$, $q=1-e^{-t}$,
\[
 v\le J(v)^{-1}=v+qt-P(q)\le v+t^2\le1.1v.
\]
Consequently $C/P\ge28$, $I\ge(\log 28)/1.1>2.1$, and $d^2J(P)\le2e^{0.026}<2.1$. Since $d'\ge1$, \eqref{eq:deriv} gives convexity. Together with $E(0)=0$ and $E(b_1)<0$ this proves the assertion on the first segment.

On $[b_2,T]$, equations \eqref{eq:deriv} and \eqref{eq:tight} give $E''=(d'/d)E'$. Thus $E=E'=0$ throughout. On the last segment $d'=1/(1-b)$, and \eqref{eq:tailineq} says $d^3J(P)\ge d'B$. Hence $(E'/d)'\le0$ and $E\le0$ there as well.

The pointwise comparison now follows from the argument of \Cref{lem:comparison}. Indeed, for $Q\in\mathcal P_\Gamma(a)$ and $0<s<1$, the cost of $(1-s)Q$ at $b>0$ is at most $ba-sb\beta<ba$. If $(1-s)Q-P$ had positive maximum, it would attain it at some $b\in[b_2,T]$, since a positive maximum on a cap is attained at its left endpoint and a maximum on a line is attained at an endpoint. At this $b$ the CDF comparison with zero error gives $\cost_\Gamma((1-s)Q,b)\ge\cost_\Gamma(P,b)=ba$, a contradiction. Letting $s$ tend to zero proves $Q\le P$.
\end{proof}

\paragraph{Bounding the optimum.}
At $\Gamma_0$, \Cref{lem:fixed,lem:extreme} give $F_{\Gamma_0}(a_0)\in(\eta,4\eta)$ and $F_{\Gamma_0}(a_\pm)\in(-13\eta,-8\eta)$. Concavity implies that $F_{\Gamma_0}$ is negative everywhere outside $(a_-,a_+)$. For $a\in[a_-,a_0]$ the secant on the opposite side gives
\[
 F_{\Gamma_0}(a)\le F_{\Gamma_0}(a_0)+
 \frac{a_0-a}{a_+-a_0}\big(F_{\Gamma_0}(a_0)-F_{\Gamma_0}(a_+)\big)<38\eta .
\]
The symmetric argument works on $[a_0,a_+]$. This bounds the global supremum, even over budgets for which we have constructed no profile.

The middle profile has $\theta(P)>a_0+\eta$, so \eqref{eq:shift} makes it feasible at $\Gamma_0+\eta/4$ as well. The condition involving $\sigma$ follows immediately from $\beta>0.0423$ and the size of $\eta$. Take a feasible $Q$ at $\rho$. Write $\Delta=\rho-\Gamma_0>0$. By \eqref{eq:shift}, $Q\in\mathcal P_{\Gamma_0}(\theta(Q)-\Delta)$. Therefore $F_{\Gamma_0}(\theta(Q)-\Delta)\ge\Delta$, proving $\Delta<38\eta$. Since $38\eta<100\eta=10^{-40}$, this proves \eqref{eq:digits}.

\subsection{Interval Verification}\label{sec:verification}

We describe the reproducible computer-assisted part of the proof. Compile \texttt{solver.cpp} with C++17 and GMP, linking \texttt{gmpxx} and \texttt{gmp}, and run with no arguments. Failure of any required inequality raises an exception, independently of compiler assertion settings. All decimal inputs denote rationals. The default computation uses integer endpoints in units of $2^{-320}$. Endpoints are rounded outwards after multiplication and division. No binary floating-point estimates enter any test.

\paragraph{Elementary operations and initialization.}
For $|x|<0.11$ we enclose the exponential by its Taylor sum plus or minus the magnitude of the last included term, an upper bound on the remaining geometric tail. For the logarithm, reduce each positive endpoint by powers of two and use
\[
 \log x=2\sum_{j\ge0}\frac{w^{2j+1}}{2j+1},\qquad w=(x-1)/(x+1).
\]
The code checks $|w|<0.35$, so four times the last power in absolute value covers the tail. The same rule with $w=1/3$ gives $\log 2$. To enclose the integrals in \eqref{eq:init}, substitute $v=C_0(u)$. The two integrands become $(C_0(u)+\kappa)A(u)/u$ and $A(u)/u$, where
\[
 A(u)=\frac{\lambda-u e^{-u}}{(1-u)(\lambda+1-e^{-u}-u)}.
\]
On $|u|\le1/5$ in the complex plane, $|A|<4$ and $|C_0+\kappa|<1$, using $|1-e^{-u}-u|\le e^{1/5}-1-1/5<0.022$. We expand each numerator through degree $110$, divide by $u$ and integrate term by term, using a logarithm for the constant coefficient. By Cauchy's estimate, $5\alpha<0.13$ and $\log(\alpha/r)<3$, each error is at most $32(5\alpha)^{111}$ throughout $0.0017\le r\le0.0019$. The verifier checks opposite signs at $0.0017$ and $0.0019$, then intersects the root interval with interval Newton enclosures using the derivative of the exact integral. This works also for interval parameters by applying the mean value theorem separately to each parameter pair. The code checks the resulting range of $r$ and evaluates the other quantities in \eqref{eq:init} and \eqref{eq:monotone} by interval arithmetic.

\paragraph{Trajectories and contact.}
The mesh starts with a step from $r$ to $0.0018$. Each subsequent step increases the independent variable by a factor of $33/32$, shortened at the required endpoints $0.015$, $\alpha$ in the first integration, and $0.015$, $0.024$, $0.0245$ in the second. For a step from $t$ to $t+s$ with initial interval vector $Y$, the code tests a rectangular enclosure $U$ by the strict inclusion
\[
 Y+[0,s]\,V([t,t+s],U)\ \subset\ \operatorname{int}(U),
\]
where $V$ is the indicated right side. A first exit is impossible by integration, and the verified strict domain bounds guarantee continuation. All required sign and branch tests use these enclosures.

We then use an interval Taylor series method, as surveyed by \citet{NJ01}. With normalized time in $[0,1]$, we use the Taylor recurrence \eqref{eq:taylor} with vector field $sV$, carrying the time as an extra coordinate. We evaluate the right side by power series arithmetic, using $(\exp v)'=v'\exp v$ and $v(\log v)'=v'$ for the elementary functions. Coefficients through degree $49$ are enclosed at the initial point. For the degree-$50$ coefficient the same recurrence is evaluated with arbitrary starting time and state in the step enclosure. Taylor's theorem with remainder therefore encloses the entire solution when the polynomial with this last coefficient is evaluated on any subinterval of normalized time. This argument works componentwise. It requires no assumption about the convergence rate of the specific mesh used by the verifier.

On the first system the code checks $p+(1-b)/w<b$ on every step. On the second it checks $D<0$ on each step before $0.024$, either directly or by checking $D'>0$ on that step and $D<0$ at the right endpoint. Here
\[
 D'=-(1-x)y'/y^2-x'.
\]
On the last step it checks $D'>1$, $|x'|,|y'|<1000$, and opposite endpoint signs. Bisection uses the same Taylor enclosure, with the derivative bound to enclose the root if the sign is ambiguous. In normalized time the derivative lower bound is the step length. For the entire parameter box the resulting enclosures are contained in
\[
 T\in[0.30866413826694,0.30866413826695],\qquad d(T)\in[0.39430857409496,0.39430857409498].
\]

\paragraph{Final segment and sample comparisons.}
At $u=0.015$ on the second system, the verifier checks $d(x)<0.31$ and $C(x)>0.065>P(0.36)$. It also checks $C(T)>P(0.45)$ and $C(0.36)>P(0.48)$ with $d(0.36)<0.49$. By monotonicity, the delayed slope $d(q)$ in \eqref{eq:tailineq} is at most $0.31$, $0.40$, $0.49$ on $[T,0.36]$, $[0.36,0.45]$, $[0.45,0.48]$, respectively. The verifier substitutes these upper bounds and checks \eqref{eq:tail} and \eqref{eq:tailineq} on intervals $[i/2000,(i+1)/2000]$ for $617\le i<960$, extending the formula slightly to the left of $T$ for containment. Finally it repeats the integrations at the three points and checks the budget coverage by evaluating \eqref{eq:init} at both endpoints of the smaller parameter interval with the full range of $\Gamma$. Outward rounded enclosures for the three scaled residuals are
\[
 [10.37143,10.37155],\quad [-2.22589,-2.22583],\quad [10.37146,10.37152].
\]
These tests establish \Cref{lem:fixed}.

\section{Certificate for Bipartite Integral Matching}\label{app:bip}

In this appendix, we prove \Cref{lem:bip-cert}. We use the notation of \Cref{sec:bip}. The certificate consists of the profiles and, for each profile, a family of functions $U$, $W$, and $k$ indexed by the discount $w$. We first reduce the claim for all discounts to three checks for each of finitely many intervals of discounts. We then reduce \eqref{eq:bid-score} for all $t$, $s$, and $h$ to a grid.

\paragraph{The certificate.} The file \texttt{bipartite.txt} starts with the number of profiles, $450$, and the number of records, $4{,}266$. For each profile, it lists the values of $p_i$ at the \emph{knots} $j/12$ for $0\le j\le12$, followed by $a_i$, in units of $10^{-11}$. The profiles are interpolated linearly. The verifier \texttt{verify\_bipartite.cpp} checks that they are strictly increasing with values in $[0,1]$ and slopes at most $2$, and that $\max_ia_i=0$.

Each record belongs to a profile $i$ and an interval $[l,r]$ of discounts. For each $i$, these intervals cover $[0,1]$ and only share endpoints. A record contains $i$, numbered from zero, and $l$ and $r$ in units of $10^{-6}$. For each of the two endpoints, it contains the coefficients of the convex combination $U$, the coefficients $d_j$ that define $W$, and the values of $k$ at the knots. The coefficients are given as lists of pairs of an index and a weight, preceded by the length of the list, where the weights are in units of $10^{-10}$. The values of $k$ are in units of $10^{-11}$, and are interpolated linearly. The verifier checks that the intervals cover $[0,1]$, that all coefficients and all values of $k$ are nonnegative, and that the coefficients of each $U$ sum to one. If two intervals share an endpoint, we can use either record there.

\paragraph{Reduction to finitely many discounts.} Fix a record. For $w\in[l,r]$, we interpolate the coefficients of $U$, the coefficients $d_j$, and the function $k$ linearly between the endpoints. Then, $U$, $W$, and $k$ are affine in $w$, and $q=(1-w)\,p_i+wk$ is a polynomial of degree at most two in $w$. Let $x=(w-l)/(r-l)$, and write each such polynomial in the Bernstein basis
\[
 (1-x)^2,\qquad2x(1-x),\qquad x^2 .
\]
For $x\in[0,1]$, the value of the polynomial is a convex combination of its three coefficients. The product of two affine functions with the values $a_0$ and $b_0$ at $x=0$ and $a_1$ and $b_1$ at $x=1$ has the coefficients $a_0b_0$, $(a_0b_1+a_1b_0)/2$, and $a_1b_1$. For example, the middle coefficient of $q$ is
\[
 \frac{(2-l-r)\,p_i+l\,k_r+r\,k_l}2,
\]
where $k_l$ and $k_r$ are the functions $k$ at the two endpoints. To verify $w\sum_jd_j\le1$, we check the three coefficients of the left-hand side on each of four equal subintervals of $[l,r]$.

For all other conditions, we use the three coefficients on the entire interval $[l,r]$. In the following, fix one of them, and let $U$, $W$, $k$, and $q$ be the corresponding functions of the rank. The verifier checks that $W'\ge0$, $0\le q\le1$, $k\ge0$, and that between any two consecutive knots,
\begin{equation}\label{eq:bid-slopes}
 W''\le11,\qquad0\le q'\le11,\qquad-11\le k'\le11 .
\end{equation}
We also have $U''\le2$, since $U$ is a convex combination of $P_1,\ldots,P_m$ and the slopes of the profiles are at most $2$. For fixed $t$, $s$, and $h$, the left-hand side of \eqref{eq:bid-score} is affine in $(U,W,k,q)$. Hence, it suffices to verify \eqref{eq:bid-score} for each of the three coefficients.

\paragraph{Reduction to a grid.} Let $Z(x)=\int_0^x(k(y)-q(y))\dd y$. For $h<1$, the left-hand side of \eqref{eq:bid-score} is
\begin{equation}\label{eq:bid-grid}
 U(t)+W(s)+(1-t)\bigl[1-(1-h+s)\,q(h)+Z(h)-Z(s)\bigr].
\end{equation}
For $h=1$, the same holds if we replace the factor $q(h)$ by $1$, since $C(1)=0$. The values of $q$ in the definition of $Z$ do not change.

Let $K$ be a multiple of $12$, and consider the grid with mesh $1/K$. We claim that if \eqref{eq:bid-grid} is at least $\gamma$ for all $t$, $s$, and $h$ on the grid with $s\le h$, then it is at least
\begin{equation}\label{eq:bid-rounding}
 \gamma-\frac{2+33+22}{8K^2}=\gamma-\frac{57}{8K^2}
\end{equation}
for all $0\le t\le1$ and $0\le s\le h\le1$. We round each of $t$, $s$, and $h$ randomly to one of the endpoints of its grid cell such that its expectation does not change. We round $t$ independently, and $s$ and $h$ using a common uniform random number: we round each of them up if the random number is below its relative position in its cell. This ensures that $s\le h$ after rounding. It suffices to show that the expectation of \eqref{eq:bid-grid} increases by at most $57/(8K^2)$.

If the second derivative of a function is at most $a\ge0$ inside a cell, then rounding its argument in this way increases its expected value by at most $a/(8K^2)$, since the variance of the rounded argument is at most $1/(4K^2)$. All functions are smooth inside the cells, since the knots are on the grid. The second derivative of \eqref{eq:bid-grid} in $t$ is at most $2$. By \eqref{eq:bid-slopes}, the second derivative in $s$ is at most $W''-(1-t)Z''\le11+22=33$, and the second derivative in $h$ is $(1-t)(2q'+Z'')=(1-t)(q'+k')\le22$. The only term that depends on both $s$ and $h$ is $-(1-t)\,s\,q(h)$. Since $q$ is nondecreasing and we use a common random number, the rounded value of $s$ and the value of $q$ at the rounded $h$ are nonnegatively correlated, so this term does not increase the expectation compared to independent rounding. If $h<1$ is rounded up to $1$, replacing $q(1)$ by $1$ only decreases \eqref{eq:bid-grid}. If $h=1$, it does not change, and the same bounds apply to $t$ and $s$. This proves the claim.

\paragraph{Evaluation.} For each record, the verifier tries $K=384$, $768$, $1536$, and $3072$, and stops at the first grid that suffices for all three coefficients. For each $s$ on the grid, it computes the minimum $r_s$ of $R(s,h)$ over all $h\ge s$ on the grid. The minimizer does not depend on $t$, since $1-t\ge0$. The function $U(t)+(1-t)\,r_s$ is convex, since $U'$ is nondecreasing, so binary search on its differences finds its minimum over the grid. The verifier checks that this minimum plus $W(s)$ is at least $0.58225+57/(8K^2)$.

All $4{,}266$ records pass: $4{,}259$ with the first grid, five with the second, and one each with the third and the fourth. After subtracting the rounding error, the smallest value is $0.582251357268\ldots$. By \eqref{eq:bid-rounding}, this proves \Cref{lem:bip-cert}. \hfill$\square$

\paragraph{Exact arithmetic.} All tests of the verifier use exact integer arithmetic. It only uses floating-point numbers to print the smallest value. The values of $p_i$, $U'$, $W'$, $k$, and $q$ at the knots and all intercepts have the common denominator $D=2\cdot10^{21}$. In particular, after scaling by $D$, the values of $p_i$, $k_l$, and $k_r$ are multiples of $2\cdot10^{10}$, so the divisions by $10^6$ and $2\cdot10^6$ in the coefficients of $q$ are exact. Let $G=K/12$. The interpolated values have the denominator $GD$, and the integrals, which are given exactly by trapezoidal sums, have the denominator $2KGD$. Hence, \eqref{eq:bid-grid} has the denominator $2K^2GD<10^{31}$. The verifier checks that the sum of the $d_j$ at each endpoint is at most $10^4$, and that the intercept of $W$ and the values of $W'$ at the knots are at most $100$ in absolute value. It follows that \eqref{eq:bid-grid} is less than $220$ in absolute value, and that all intermediate integers are less than $10^{37}$ in absolute value, so they fit into signed $128$-bit integers.

\section{Certificate for General Integral Matching}\label{app:general}

In this appendix, we prove \Cref{lem:gen-cert}. We use the notation of \Cref{sec:general}.

\paragraph{The certificate.} Let $K=400$. The file \texttt{general.txt} lists values $g_i$ and $h_i$ in units of $10^{-9}$ for $0\le i<K$. The functions $g$ and $h$ take these values on the cells $I_i=(i/K,(i+1)/K]$, with $h(0)=0$ and $g(0)=g_0$. Let $\ell_i=1-g_i-h_i$. The verifier checks the conditions on $g$ and $h$ from \Cref{sec:gen-known}.

\subsection{Reduction to Finitely Many Cases}

\paragraph{The function $\Pi$.} In the definition of $\Pi(x)$, if $b\in I_j$, replace $b$ by $j/K$ in $(b-r)_+$ but keep $\ell(b)=\ell_j$. This can only decrease the value. Then, it suffices to take the infimum over grid points $r$: within each cell, the expression is affine in $r$, and at the left endpoint, using the actual value of $h$ there gives a value that is no larger than the right limit, since the coefficient of $h(r)$ is nonnegative. The result is constant on each cell of $x$.

\paragraph{Parameters of $\Theta$.} We apply similar reductions to \eqref{eq:E1}, each of which can only decrease the value. With a backup and $b\in I_j$, replace $b$ by $j/K$ in $(b-k)_+$, but keep $\ell(b)=\ell_j$ and the endpoint $b$ of the integral in \eqref{eq:E3}. Without a backup, let $j=K$. By the same argument as above, it suffices to take the infimum in \eqref{eq:E1} over $r=s$ and grid points $r\le s$.

\paragraph{Cells of $z$.} Fix the cell $I_m$ that contains $s$, where $s=0$ belongs to the first cell. For $z\in I_i$, use the values $g_i$ and $h_i$, also in limits at the endpoints. The bound for $\Theta$ is constant in $z$ for $z\le s$. For $z\ge s$, it is nondecreasing, since the slope of each term in the infimum, including the terms in front of it, is at least $1-h_i-\ell_i-h(1)=g_i-h(1)\ge0$. The two formulas agree at $z=s$. If $i=m$ or $i=j$, use the limit from the right at the left endpoint of the cell as a constant lower bound. In all other cells, neither $s$ nor $j/K$ is in the interior, so the bound is an infimum of affine functions of $z$, and hence concave. There, we replace it by the chord between its one-sided limits at the endpoints. The chord is nondecreasing, and its average over the cell is the mean of the two limits.

\paragraph{The interval of $z$.} The interval $(z_0,b)$ may contain only a part of its first and its last cell. In the first cell, the included part is a suffix, on which the average is at least the average over the entire cell. In the last cell, the included part is a prefix, but if it is a proper part of the cell, then this is the cell $i=j$, where the bound is constant. The average over $(z_0,b)$ is therefore a weighted average that is at least the value for one of the cases in which each partial cell is either included entirely or omitted. If the interval is contained in a single cell, the bound for the entire cell is sufficient. It thus suffices to consider all nonempty ranges of consecutive cells that start at some $i_0$ and end at $j-1$ or $j$ with a backup, or at $K-1$ without a backup.

\paragraph{The parameters $s$ and $t$.} For fixed cells and the endpoint evaluations above, the bound is concave in $s$ on $[m/K,(m+1)/K]$, since $k$ is affine in $s$ there and each candidate for $r$ yields an affine function. At the lower endpoint, using the smaller value $h(s)$ can only decrease the bound. Hence, it suffices to consider both endpoints, keeping the cell index $m$. The bound is affine in $t$ within each cell, since $x$ appears only through $g(x)$, so it suffices to consider grid points $t$.

\paragraph{The function $\Xi$.} For $s\in I_m$, replace $s$ by $(m+1)/K$ in the definition of $\Xi$, which can only decrease it. For $x\in I_i$, let $\zeta$ be the number of indices $0\le a\le m$ with $g_a+f<g_i$. Since $g$ is nondecreasing, these are the first $\zeta$ indices, and the resulting value is
\[
 \bar G(\zeta/K)+\frac\zeta Kf+\left(1-\frac\zeta K\right)g_i .
\]
We take the maximum of this value and the bound for $\Pi$, and sum over the cells of $x$. The result is constant in $z$ within each cell, since it depends on $z$ at most through $h(z)$. Hence, all reductions above remain valid for \eqref{eq:E3}, where we use the original value $(m+1)/K$ at both endpoints of the cell of $s$.

\subsection{Evaluation}

For a grid point $s$, the part of \eqref{eq:E1} that depends on $r$ is
\[
 (j/K-k)_+h(r)-r(\sigma-\sigma')\qquad\text{for grid points }0\le r\le s .
\]
The coefficient of $h(r)$ is nonnegative, so only the points $(r,h(r))$ on the lower convex hull are relevant. For fixed $z$ and $b$, the difference $\sigma-\sigma'$ is nondecreasing in $x$, with or without a backup, so the minimizer advances monotonically along the hull. Suffix sums over $x$ and then over $z$ evaluate all choices of $t$ and all ranges of cells.

The verifier \texttt{verify\_general.cpp} uses integer arithmetic throughout and compares fractions with sufficiently wide products. It checks the conditions on $g$ and $h$, the bound \eqref{eq:no-choice}, which also covers $t=1$, and the bound \eqref{eq:E3}. The minimum is
\[
 \frac{220116186113}{400000000000}>0.55029046 .
\]
It is attained at $Kt=130$, $j=m=Ks=0$, and the single cell $i_0=0$. This proves \Cref{lem:gen-cert}. \hfill$\square$

\section{Verifying the Certificates}\label{app:code}

The directory \texttt{code} contains the programs and data files. Running \texttt{python3 verify.py} from that directory checks all certificates and compares the outputs to the stored results. It requires Python 3.9 or later, a C++17 compiler supporting signed $128$-bit integers, and GMP with its C++ bindings. The file \texttt{README.md} gives instructions for individual checks and the searches for the integral certificates.

\begin{table}[ht]
\centering
\caption{Programs that verify the certificates.}\label{tab:code}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Program & Data\\
\midrule
Bounds on $\rho$ (\Cref{app:digits}) & \texttt{fractional/solver.cpp} & built in\\
\Cref{lem:bip-cert} (\Cref{app:bip}) & \texttt{integral/verify\_bipartite.cpp} & \texttt{bipartite.txt}\\
\Cref{lem:gen-cert} (\Cref{app:general}) & \texttt{integral/verify\_general.cpp} & \texttt{general.txt}\\
\Cref{thm:small}, $N\le9$ & \texttt{horizons/check\_horizons.cpp} & none\\
\Cref{thm:small}, $N\le13$ & \texttt{horizons/check\_thirteen.cpp} & none\\
\bottomrule
\end{tabular}
\end{table}

The program \texttt{fractional/encode.py} generates the linear programs of \Cref{sec:lp} and their compact formulation in \Cref{lem:compact}. The optional driver \texttt{fractional/approximate.py} uses interval arithmetic to refine the numerical bounds in \Cref{app:digits}. The general search over real polynomial inequalities in \Cref{sec:algorithm} and the online algorithm in \Cref{sec:final} are not implemented.

\end{document}